\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[letterpaper,margin=1.15in,headheight=14pt,headsep=17pt]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathmorphing,cd}
\usepackage{enumitem}
\usepackage{xurl,array}
\definecolor{navy}{RGB}{27,55,85}
\definecolor{teal}{RGB}{0,100,98}
\definecolor{rust}{RGB}{159,63,27}
\usepackage[colorlinks=true,citecolor=teal,linkcolor=navy,urlcolor=teal,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Circle midsets, a top cohomology class, and the two-sphere},pdfauthor={Lucas Alves de Almeida}}

\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{interface}{}

\newtheorem{inputthm}{}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newtheorem{fremark}{Remark}[section]

\newcommand{\F}{\mathbb F_2}
\newcommand{\R}{\mathbb R}
\newcommand{\Hh}{\check H}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\dom}{\operatorname{dom}}
\newcommand{\Det}{\operatorname{Det}}
\newcommand{\ext}{\operatorname{ext}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\Basis}{\mathcal B}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[Circle midsets and the two-sphere]{Circle midsets, a top cohomology class,\\and the two-sphere}
\author{Lucas Alves de Almeida}
\address{S\~ao Paulo, Brazil}
\email{lucasderiva8x@gmail.com}
\date{December 23, 2026. Revised after the dependency audit}
\subjclass[2020]{Primary 54F15, 54F65; Secondary 54E35, 55N05, 57K20}
\keywords{Midset, bisector, equidistant set, metric continuum, sphere characterization, \v Cech cohomology}

\begin{document}

\begin{abstract}
The midset of two points $a,b$ of a metric space is the set of points
equidistant from $a$ and $b$. We prove that a nondegenerate compact
metric space in which the midset of every pair of distinct points is a
simple closed curve is homeomorphic to the two-sphere, answering a question of Loveland
(1977). The heart of the proof is
that such a space has nonzero second \v Cech cohomology with
coefficients in $\F$. To prove this we construct, without any chart or
orientation, compatible nonzero local classes on one open region, and
show that if the top group vanished these classes would define a mod-two
index that is unchanged when two sites are exchanged while the
sign of their comparison is reversed. We derive local separation bounds from the top class and
construct a homeomorphism by matching finite subdivisions of Jordan
regions. The Lean~4 proof constructs cohomology from ordered nerves
of ball covers and proves the homeomorphism theorem directly from
the metric hypotheses. We also prove Bing's characterization under the Kline hypotheses.
In a nondegenerate locally connected metric continuum with no
separating pair, a nonsplit locally constant mod-two transition
on two open sets whose union has connected or empty complement
persists on a nonseparating circle. This is where the hypothesis
that every circle separates yields a contradiction. Both recognition arguments
use the same subdivision theorem.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The problem}
Two points $a,b$ of a metric space $(X,d)$ determine their
\emph{midset}, or bisector,
\[
  K(a,b)=\{x\in X:\ d(x,a)=d(x,b)\}.
\]
On the round two-sphere with the chordal or the great-circle metric
every midset of two distinct points is a great circle. Loveland asked
in 1977 whether this property characterizes the sphere
\cite[p.~495]{Loveland}: \emph{if every midset of a nondegenerate compact metric space
is a simple closed curve, must the space be homeomorphic to $S^2$?} Hattori \cite[\S2]{Hattori} surveys the
$(n-1)$-sphere midset conjecture. The case of midsets homeomorphic
to $S^{n-1}$ for $n>2$ lies outside our result. Geometric characterizations
of spheres by midsets were obtained earlier under additional hypotheses,
for instance by Loveland and Valentine \cite{LV}. Loveland
\cite[Theorems~3.1 and~3.2]{Loveland} showed that a metric space with
circle midsets containing a $2$-sphere is a $2$-sphere. He also proved
the conclusion for a nondegenerate compact metric space with circle
midsets in which every simple closed curve separates (see Remark~\ref{rem:loveland});
D\k{e}bski, Kawamura and Yamada \cite{DKY} treated compact subsets of
$\R^n$ whose midsets are boundaries of convex sets (see also
\cite[Theorem~8]{Hattori}).
The metric here is arbitrary: it need not be geodesic, and nothing is
assumed about how two midsets intersect or how a midset sits in the
space.

The author's earlier paper \cite{SR} proves the conclusion when the
space is a finite polyhedron or embeds in a closed surface, and proves
recognition among closed manifolds in all dimensions. The difficulty in
general is that one does not know in advance that the space has even one
Euclidean chart. In this paper we remove that difficulty in dimension
two.

\subsection{Results}
Throughout, $(X,d)$ is a compact metric space with at least two points,
$\F$ is the field with two elements, and $\Hh$ denotes \v Cech
cohomology with coefficients in $\F$. The standing hypothesis is
\begin{equation*}\tag{H}\label{C}
  K(a,b)\ \text{is homeomorphic to the circle } S^1\quad
  \text{for all } a,b\in X,\ a\ne b .
\end{equation*}

\begin{mainthm}\label{thm:A}
Under \eqref{C}, $X$ is homeomorphic to $S^2$.
\end{mainthm}

\begin{mainthm}\label{thm:B}
Under \eqref{C}, $\Hh^2(X;\F)\ne0$.
\end{mainthm}

Theorem~\ref{thm:B} is the main point. We call degree two the top
degree in view of Lemma~\ref{lem:carrier}(b), which proves the higher
vanishing without assuming the conclusion. Once a nonzero top class is
available, Section~\ref{sec:A} shows that every simple closed curve in
$X$ separates $X$ and that no pair of points separates $X$.
Bing's solution of the Kline sphere characterization problem
\cite{Bing} then gives Theorem~\ref{thm:A}. Section~\ref{sec:direct}
gives our direct proof without invoking Bing. It uses the region isomorphism in
Proposition~\ref{prop:separate}(a) to control both sides of a circle
and proves a recognition criterion from two local separation
bounds. Its subdivision argument applies even when no metric midsets
are specified. Lean checks the direct proof and the application of
Bing separately. In our proof of Bing the same subdivision argument
compares the given space with the round sphere. Only the latter
requires the metric calculation in that application.
Section~\ref{sec:carrierrecognition} gives another criterion. Assuming
only local connectedness and separation by circles on a nondegenerate
compact metric space, the entire space must be a minimal carrier of
some degree-two class for it to be a two-sphere, and this suffices.

\subsection{Outline of the proof of Theorem~\ref{thm:B}}
For a pair of \emph{sites} $t=(a,b)$ write $f_t=d(\cdot,a)-d(\cdot,b)$,
so that $K_t=f_t^{-1}(0)$ is the midset, which we call the \emph{wall}
of $t$, and $A_t=\{f_t\le0\}$, $B_t=\{f_t\ge0\}$ are its two closed
sides. For an open set $D$ and a point $x$ of $K_t\cap D$, the
Mayer--Vietoris boundary of the cover of $D$ by its two sides sends the
generator of the component of $K_t\cap D$ through $x$ to a \emph{wall class}
$e_D(t,x)\in H^2_c(D)$. On the round sphere a wall class is the extension to $D$ of the
mod-two generator on the component of $D$ containing $x$. At this stage we have no
nonvanishing result for general wall classes. The proof proceeds in four steps.

\begin{enumerate}[leftmargin=2em,label=(\arabic*)]
\item \emph{The sweep} (Section~\ref{sec:sweep}). There are an open set
$U$, a region $\Omega\subset U$, a nonzero class $v\in H^2_c(U)$ and a
path of site pairs whose walls sweep across $\Omega$ from one side to
the other, all with wall class $v$ in $U$. The proof is by
contradiction: otherwise a finite sequence of cuts that all share one
site $a$ kills a nonzero relative class, because every point $x$ it marks
sees $a$ on a ``plateau'' ($d(x,\cdot)$ is constant near $a$), and the
distance to $a$ is injective on such points, so they embed in the line.
\item \emph{Coherence} (Section~\ref{sec:transport}). Two nonzero wall
classes at nearby points of nearby walls are equal, even if nearby
circles develop extra strands (\emph{transport}). Combined with the sweep, this gives,
for every region $D\subset\Omega$, a single nonzero class
$c_D\in H^2_c(D)$ such that every wall class in $D$ is $0$ or $c_D$.
These classes are compatible under inclusion of regions; they play the
role of a local orientation before any global one is known.
\item \emph{An index} (Section~\ref{sec:B}). Suppose $\Hh^2(X)=0$.
Then each $c_D$ lifts to a class on the complement $X\setminus D$, and
once a lift on $X\setminus\Omega$ is fixed, the sweeping path makes
the lifts unique and compatible. Evaluating the lift on a
wall $L$ disjoint from $D$ gives a mod-two index $I_L(z)$ of an
observer $z\in D$ with respect to $L$. A local computation shows that
$I_L(z)+I_L(w)$ equals $1$ exactly when $z$ and $w$ lie on opposite
strict sides of the comparison defining $L$, for $z,w$ in a common
component of the complement of an exceptional set on which the distance
to one site is injective.
\item \emph{Exchange} (Section~\ref{sec:B}). The index does not depend
on the order of the two sites of a wall, whereas the sign of a
comparison does. Since the exceptional set embeds in the line, it does
not disconnect small regions, and coherence then makes the identity hold
on a whole region; moving two observers past each other inside a triod
gives a contradiction. Hence $\Hh^2(X)\ne0$.
\end{enumerate}

\subsection{A sanity check}
On the round sphere every midset is a great circle, for every region $D$
every wall class $e_D(t,x)$ is the nonzero element of $H^2_c(D)\cong\F$, no point sees a site on a plateau
($\Lambda_a=\varnothing$), a sweep is a rotating family of great
circles, and $\Hh^1=0$. Theorem~\ref{thm:B} holds there, and the
assumption $\Hh^2(X)=0$ of Section~\ref{sec:B} is exactly what fails:
the lifts $u_D$ of Lemma~\ref{lem:lifts} do not exist. For contrast, take the closed unit disc in the plane with the
Euclidean metric. The midset of $(1,0)$ and $(-1,0)$ is a closed
diameter. Its first cohomology vanishes, so the circle generator
required by the wall argument is absent.

\subsection{What is assumed}
Section~\ref{sec:inputs} recalls the point-set results we use.
Loveland \cite[Theorems~2.1 and~2.3]{Loveland} proved that a
nondegenerate compact metric space with circle midsets is a locally
connected continuum. In \cite{SR} connectedness follows from
Lemma~4.1 and local connectedness then follows from Proposition~2.4. We use arcwise connectedness of connected
open subsets of Peano continua, the Baire category and Kuratowski--Ulam
theorems, and compactness of the hyperspace of a compact metric space.
Only the shorter of the two proofs of recognition appeals to Bing
\cite{Bing}. On the
cohomological side we use \v Cech cohomology of compact metric pairs
with coefficients in $\F$, and Section~\ref{sec:cohomology} lists, as
items \ref{c:fun}--\ref{c:zero}, the cohomological laws used in the
argument. Appendix~\ref{app:balls} proves the required versions on a
fixed space.
We retain the labels \ref{c:line}--\ref{c:twocut} for four consequences
proved below.

\subsection{Formal verification}\label{sec:formal}
The proof of the midset theorem has three parts. The first proves
Theorem~\ref{thm:B} and the separation assertions for any cohomology
data satisfying the local form of \ref{c:fun}--\ref{c:zero} in
Remark~\ref{rem:leaninterface}. The second constructs such data for
every compact metric space, independently of midsets. The construction
uses ordered tuples of centers of balls, with the radius tending to
zero. Its direct-limit property is proved in Lean. The development also
proves Input~\ref{in:ku} and \ref{c:line}--\ref{c:twocut}.
The third part constructs the homeomorphism in
Section~\ref{sec:direct}. Thus the formal proof uses no external
recognition premise. In Section~\ref{sec:spokes} the Kline hypotheses
supply the local bounds on the source. The comparison sphere is
handled as in Section~\ref{sec:direct}.
Appendix~\ref{app:blueprint} describes the verification.

\subsection{Origins}
The use of strict comparisons, carriers and side splittings follows
\cite[\S\S3--4, 8]{SR}; the grid argument of Lemma~\ref{lem:grid}
develops \cite[Lemma~2.9]{Double} and \cite[Lemma~7.3]{SR}. The author hopes
to return to midsets homeomorphic to $S^{n-1}$, $n\ge3$, in later work;
the present paper treats only the circle case. The use of AI systems in the preparation
of this paper and of its formalization is described in the section
\emph{AI disclosure} at the end.

\section{Conventions and inputs}\label{sec:inputs}

\subsection{Comparisons and walls}\label{sec:notation}
Put $T=(X\times X)\setminus\{(x,x):x\in X\}$, an open subset of the
compact space $X\times X$, and let $\tau(a,b)=(b,a)$. For
$t=(a,b)\in T$ define
\[
  f_t(x)=d(x,a)-d(x,b),\qquad K_t=f_t^{-1}(0),\qquad
  A_t=\{f_t\le0\},\qquad B_t=\{f_t\ge0\}.
\]
We call $t$ (or $f_t$) a \emph{comparison}, $a$ and $b$ its
\emph{sites}, $K_t=K(a,b)$ its \emph{wall}, and $A_t,B_t$ its
\emph{closed sides}; points of $X$ at which we evaluate $f_t$ are called
\emph{observers}. Note that $K_{\tau t}=K_t$, $A_{\tau t}=B_t$, and
$f_t(a)=-d(a,b)<0<f_t(b)$, so \emph{no site lies on its own wall}. The
\emph{sign} of $f_t$ at $x$ is strict unless we say ``weak''. The
function $\sigma_t:X\setminus K_t\to\F$ is $1$ where $f_t>0$ and $0$
where $f_t<0$. For $N\subset X$, the set $K_t\cap N$ is the
\emph{trace} of the wall on $N$.

A \emph{region} is a nonempty connected open subset of $X$. A
\emph{rectangle} is a set $R_1\times R_2\subset T$ with $R_1,R_2$
nonempty open subsets of $X$ (necessarily disjoint); its \emph{factors}
are $R_1,R_2$. We write $B(x,\rho)$ and $\cl B(x,\rho)$ for open and
closed metric balls. An \emph{arc} is a space homeomorphic to $[0,1]$,
an \emph{open arc} one homeomorphic to $\R$, and a \emph{triod} is a
union of three arcs that meet only in a common endpoint.

We fix once and for all a countable basis $\Basis$ of the topology of
$X$ consisting of regions; it exists because $X$ is a separable locally
connected metric space (Input~\ref{in:lc} below), so the components of
the members of any countable basis form such a basis.

\subsection{Point-set inputs}\label{sec:pointset}
The Lean proofs of Inputs~\ref{in:lc} and~\ref{in:arc} reuse the
\href{https://github.com/LucasAlves8Sp/Sphere-Recognition-from-Spherical-Midsets-Manifolds-Polyhedra-and-subcontinua-of-surfaces}{project accompanying \cite{SR}}.
For Input~\ref{in:lc}, first obtain connectedness by
\cite[Lemma~4.1]{SR}. Each midset is connected and contains a circle.
Now \cite[Proposition~2.4]{SR} applies to the resulting continuum,
since the midsets are locally connected. The corresponding declaration
in this project is \texttt{connectedSpace\_and\_locallyConnected}
in \texttt{PointSet.lean}. Inputs~\ref{in:baire} and~\ref{in:hyp} are
theorems of Mathlib. Input~\ref{in:ku} is proved in
\texttt{ResidualSections.lean}. For Input~\ref{in:bing} see
Section~\ref{sec:spokes}.
\begin{inputthm}[{\cite[Lemma~4.1 and Proposition~2.4]{SR}}, cf.\ {\cite[Theorem~2.3]{Loveland}}]\label{in:lc}
Let $X$ be a compact metric space with at least two points in which
every midset $K(a,b)$, $a\ne b$, is homeomorphic to $S^1$. Then $X$ is a
locally connected continuum.
\end{inputthm}
Some hypothesis beyond connectedness of midsets is needed here: in the
three-point space with all distances equal to $1$ every midset is a
single point, but the space is not connected.

\begin{inputthm}[{\cite[Theorems~8.23 and~8.26]{Nadler}}]\label{in:arc}
Every connected open subset of a locally connected metric continuum is
arcwise connected: any two distinct points of it are the endpoints of
an arc contained in it.
\end{inputthm}

\begin{inputthm}[Baire; {\cite[3.9.3]{EngGT}}]\label{in:baire}
In a locally compact Hausdorff space a countable union of closed sets with empty interior has empty interior.
\end{inputthm}

\begin{inputthm}[Kuratowski--Ulam; {\cite[Theorem~15.1 and the remarks after Theorem~15.4]{Oxtoby}}]\label{in:ku}
Let $X$ be a compact metric space. If $G$ is a comeager subset of
$X\times X$, then for a comeager set of
$a\in X$ the section $\{b:(a,b)\in G\}$ is comeager in $X$.
\end{inputthm}

\begin{proof}[Proof of \ref{in:ku}]
For a dense open $U\subset X\times X$ and each nonempty member $V$
of a countable basis, the first projection of $U\cap(X\times V)$ is
open and dense. For $a$ in the intersection of these projections, the
section $U_a$ is dense and open. Apply this to each of countably many
dense open sets whose intersection lies in $G$, and intersect the
resulting comeager sets of first coordinates.
\end{proof}

\begin{inputthm}[{\cite[Theorem~4.13]{Nadler}}]\label{in:hyp}
The nonempty compact subsets of a compact metric space form a compact
metric space in the Hausdorff metric.
\end{inputthm}

\begin{inputthm}[Bing {\cite{Bing}}]\label{in:bing}
A nondegenerate locally connected metric continuum that is separated by
each of its simple closed curves but by no pair of its points is
homeomorphic to $S^2$.
\end{inputthm}
Here separation means that the complement is disconnected, so both
parts of a separation must be nonempty. We give a proof in
Section~\ref{sec:spokes}. The construction in Section~\ref{sec:direct}
is independent of this input.

We also use the following elementary facts without further comment.
They are lemmas of general topology, independent of the rest of the
paper; in the formalization they are proved where they are used.
\begin{enumerate}[leftmargin=2em,label=\textup{(E\arabic*)}]
\item A nonempty compact connected subset of $\R$ is a point or a compact
interval; a subset of $\R$ homeomorphic to $\R$ is an open interval; a
continuous injection of a compact space into a Hausdorff space is an
embedding; the Tietze extension theorem.
\item Components of an open subset of a locally
connected space are open, and in a separable space there are countably
many of them. Second countable spaces are Lindel\"of, and every point of
an open subset of $X\times X$ has a product neighborhood contained in it.
\item Topology of the circle $S^1$: removing one point leaves a space
homeomorphic to $\R$; the components of an open subset are open arcs or
the whole circle; a nonempty connected open proper subset is an open arc,
and its complement is a point or an arc; two distinct points are the
endpoints of exactly two arcs, which cover the circle; a subset
homeomorphic to $\R$ is open; two open arcs about a point contain a
common open arc about it. A triod minus its branch point has three
components.
\item Baire-category bookkeeping: a relatively closed subset with empty
interior of an open set $W\subset T$ has nowhere dense closure in $T$; a
comeager subset of the open dense set $T$ is comeager in $X\times X$, and
conversely; comeager subsets of $X$ are dense.
\item Hausdorff convergence: if compact sets $Y_j$ converge to $Y$, then
$Y$ is the set of limits of convergent sequences $z_j\in Y_j$, and
contains every limit of a convergent subsequence of such a sequence.
\end{enumerate}

\subsection{Cohomology}\label{sec:cohomology}
A \emph{compact pair} is a pair $(Y,P)$ of compact metric spaces with
$P\subset Y$; a \emph{compact triple} $(Y,P,R)$ has $R\subset P\subset
Y$. We use \v Cech cohomology $\Hh^i(Y,P)=\Hh^i(Y,P;\F)$ and write
$\Hh^i(Y)=\Hh^i(Y,\varnothing)$. Inclusions allow equality.
For the classical theory used in \ref{c:fun}--\ref{c:zero} see
\cite[\S\S6.4--6.6]{Spanier} and \cite[Chapters~IX--X]{ES}.
After these six items we state four consequences. We prove the first
three directly in this section and the last in
Appendix~\ref{app:cochain}.

\begin{interface}[Functoriality]\label{c:fun}
$\Hh^i$ is a contravariant functor from compact pairs and continuous
maps of pairs to $\F$-vector spaces, with $\Hh^i=0$ for $i<0$. In
particular homeomorphic pairs have isomorphic groups. For the
arguments on a fixed $X$ in Sections~2--9 and Appendix~\ref{app:cochain}
we need only restrictions for inclusions and their identity and
composition laws. In the converse of Theorem~\ref{thm:carriercriterion}
we transport a class along a homeomorphism. Lean also verifies
functoriality for continuous maps of metric pairs in all nonnegative
degrees.
\end{interface}

\begin{interface}[Exact sequence of a triple]\label{c:les}
For every compact triple $(Y,P,R)$ there is an exact sequence
\[
 \cdots\to\Hh^{i}(Y,P)\to\Hh^i(Y,R)\to\Hh^i(P,R)
 \xrightarrow{\ \delta\ }\Hh^{i+1}(Y,P)\to\cdots
\]
whose unlabelled maps are restrictions. It is natural for inclusions of
triples $(Y',P',R')\subset(Y,P,R)$, that is, $Y'\subset Y$, $P'\subset
P$, $R'\subset R$.
\end{interface}

\begin{interface}[Excision]\label{c:exc}
If $Y=Y_1\cup Y_2$ with $Y_1,Y_2$ compact (an arbitrary closed cover),
the restriction
$\Hh^i(Y,Y_2)\to\Hh^i(Y_1,Y_1\cap Y_2)$ is an isomorphism.
\end{interface}

\begin{interface}[Mayer--Vietoris]\label{c:mv}
Let $Y=Y^-\cup Y^+$ with $Y^\pm$ compact, $Y^0=Y^-\cap Y^+$, and let
$P\subset Y$ be compact, $P^\pm=P\cap Y^\pm$, $P^0=P\cap Y^0$. There is
a natural exact sequence
\[
 \cdots\to\Hh^i(Y,P)\to\Hh^i(Y^-,P^-)\oplus\Hh^i(Y^+,P^+)
 \to\Hh^i(Y^0,P^0)\xrightarrow{\ \Delta\ }\Hh^{i+1}(Y,P)\to\cdots
\]
in which the middle maps are $(\res,\res)$ and the difference of
restrictions. Its boundary $\Delta$ is the composite
\[
 \Hh^i(Y^0,P^0)\cong\Hh^i(Y^0\cup P^+,P^+)\xrightarrow{\ \delta\ }
 \Hh^{i+1}(Y^+,Y^0\cup P^+)\cong\Hh^{i+1}(Y,Y^-\cup P)
 \to\Hh^{i+1}(Y,P)
\]
of excisions, the boundary of the triple $(Y^+,Y^0\cup P^+,P^+)$, and
restriction. Naturality refers to inclusions $(Y';Y'^-,Y'^+;P')\subset
(Y;Y^-,Y^+;P)$ with $Y'^\pm\subset Y^\pm$ and $P'\subset P$.
\end{interface}

\begin{interface}[Continuity]\label{c:cont}
If $(Y_k,P_k)_{k\in I}$ is a nonempty family of compact pairs in a fixed compact
metric space, directed downward as pairs (for $k,l\in I$ there is $m$
with $Y_m\subset Y_k\cap Y_l$ and $P_m\subset P_k\cap P_l$), with $Y=\bigcap_kY_k$ and
$P=\bigcap_kP_k$, then the restrictions induce an isomorphism
$\varinjlim_k\Hh^i(Y_k,P_k)\cong\Hh^i(Y,P)$.
\end{interface}

\begin{interface}[Degree zero]\label{c:zero}
$\Hh^0(Y)$ is naturally isomorphic to the space of continuous functions
$Y\to\F$; a point has $\Hh^i=0$ for $i\ge1$.
\end{interface}

\smallskip
\noindent\textbf{Derived statements.} The next four items are theorems.

\begin{interface}[The line]\label{c:line}
Every compact metric space $Y$ admitting a continuous injection into $\R$ has $\Hh^i(Y)=0$ for all $i\ge1$.
\end{interface}

\begin{interface}[The circle]\label{c:circle}
If $K$ is homeomorphic to $S^1$, then $\Hh^1(K)\cong\F$.
\end{interface}

\begin{interface}[Countability]\label{c:count}
Each group $\Hh^i(Y,P)$ of a compact metric pair is countable.
\end{interface}

\begin{interface}[Two cuts]\label{c:twocut}
Let $Z$ be a compact metric space, $S\subset Z$ locally closed, and let
$S=S_1^-\cup S_1^+=S_2^-\cup S_2^+$ be two covers by relatively closed
subsets, with $S_k^0=S_k^-\cap S_k^+$. Let $\Delta_k:H^i_c(S_k^0)\to
H^{i+1}_c(S)$ be the boundary of Lemma~\ref{lem:supports}(b) for the
$k$-th cover, and for $\{k,l\}=\{1,2\}$ let
$\Delta_k^{(l)}:H^i_c(S_1^0\cap S_2^0)\to H^{i+1}_c(S_l^0)$ be the
boundary for the cover of $S_l^0$ by $S_l^0\cap S_k^-$ and $S_l^0\cap
S_k^+$. Then $\Delta_1\circ\Delta_2^{(1)}=\Delta_2\circ\Delta_1^{(2)}$ as maps
$H^i_c(S_1^0\cap S_2^0)\to H^{i+2}_c(S)$, for every $i$.
\end{interface}

Item~\ref{c:twocut} uses the groups $H^i_c$ and the boundaries of
Section~\ref{sec:supports} below, which are defined from~\ref{c:fun}--\ref{c:mv}
alone (for locally closed subsets of any compact metric space), so the
list is not circular. It is used once, in Lemma~\ref{lem:twocut},
and proved by exactness and excision in Appendix~\ref{app:cochain}.
We keep exactness in \ref{c:mv} among the hypotheses. The boundary
itself is defined by the displayed composite, and its naturality for
inclusions follows by naturality in \ref{c:les} and the commutative
squares of excision maps. Exactness for the triple $(Y,Y,Y)$ gives
$\Hh^i(Y,Y)=0$, in particular $\Hh^i(\varnothing)=0$.

\begin{fremark}[The interface in the formalization]\label{rem:leaninterface}
Fix $X$. The structure \texttt{CohomologyData} uses nonnegative
degrees. Its operations are groups with an $\F$-vector space structure,
restrictions and triple boundaries. For \ref{c:fun} only identities and
composition for inclusions are required, on all ordered pairs of subsets.
For \ref{c:les}--\ref{c:zero} the laws apply to genuine closed pairs
and the corresponding triples and covers. Continuity is stated as
extension to some member and detection of zero at some smaller member.
The maps of Section~\ref{sec:supports} are defined from the operations.

The model in Appendix~\ref{app:balls} uses the same cochain formulas
for all ordered pairs of subsets. We give them a topological
interpretation only on compact pairs. If a countability assertion on
arbitrary inputs is desired, apply \ref{c:count} to the normalized pair
$(\cl Y,\cl P\cap\cl Y)$. This does not assert countability for an
unconstrained value of the abstract data when $P\not\subseteq Y$.
Only genuine closed pairs enter the geometric argument.
\end{fremark}

\subsection*{Three consequences of the closed-pair axioms}
We give the proofs inside a fixed compact metric space $X$. All subsets
carrying a group in this subsection are closed. The only maps between
spaces used to induce homomorphisms are inclusions. In particular, no
computation of the cohomology of a standard interval or circle is needed.

\begin{proof}[Proof of \ref{c:line}]
Suppose $f:Y\to\R$ is a continuous injection and $0\ne u\in\Hh^m(Y)$,
where $m\ge1$. Choose a minimal closed $Z\subset Y$ with $u|_Z\ne0$.
Indeed, the intersection of any nonempty chain of such sets is again
one of them. If the restriction there vanished, the injectivity part of
\ref{c:cont} would give vanishing on a chain member. Now apply Zorn's
lemma. This argument uses only the existence part of the carrier
construction. It requires no assertion about the shape of a carrier.

The set $Z$ is neither empty nor a singleton by exactness and
\ref{c:zero}. Choose $r$ strictly between two values of $f$ on $Z$.
The sets
\[
 A=Z\cap\{f\le r\},\qquad B=Z\cap\{f\ge r\}
\]
are proper closed subsets covering $Z$, and $I=A\cap B$ has at most
one point. Both restrictions of $u|_Z$ vanish. By \ref{c:les} lift
$u|_Z$ to $v\in\Hh^m(Z,A)$. By \ref{c:exc} its image in $\Hh^m(B,I)$
determines $v$, and its further image in $\Hh^m(B)$ is zero.
The map $\Hh^m(B,I)\to\Hh^m(B)$ is injective since
$\Hh^{m-1}(B)\to\Hh^{m-1}(I)$ is onto. For $m=1$ extend a constant,
and for $m>1$ the target vanishes. Thus $v=0$, a contradiction.
\end{proof}

\begin{proof}[Proof of \ref{c:circle}]
Let $K\cong S^1$. Choose $p\in K$ and a homeomorphism from
$K\setminus\{p\}$ onto $\R$, and let $q$ correspond to $0$.
Take $A,B$ to be the complements in $K$ of the inverse images of
the two open rays at $0$. They are connected proper closed subsets
covering $K$, with $I=A\cap B=\{p,q\}$. Each embeds in the line by
deleting a point of $K$ outside it. Hence $\Hh^1(A)=\Hh^1(B)=0$ by
\ref{c:line}. Since constants on $A$ extend to $K$, exactness and
excision give
\[
 \Hh^1(K)\ \xleftarrow{\ \cong\ }\ \Hh^1(K,A)
 \ \xrightarrow{\ \cong\ }\ \Hh^1(B,I).
\]
The boundary $\Hh^0(I)\to\Hh^1(B,I)$ is onto. Its kernel consists
of the constants, by connectedness of $B$ and \ref{c:zero}. Thus
$\delta g\mapsto g(p)-g(q)$ is a well-defined linear isomorphism
onto $\F$. In particular the function with values $(1,0)$ gives a
nonzero class.
\end{proof}

\begin{proof}[Proof of \ref{c:count}]
For a compact metric space choose a countable basis. Closures of finite
unions of basis members form a countable family $\mathcal M$ of closed
sets. Whenever a compact $L$ lies in an open $U$, one can arrange
$L\subset\Int M\subset M\subset U$ with $M\in\mathcal M$, by a finite
subcover with closures in $U$. Taking $L=U$ shows that this family
contains every clopen set. Applied in $Y$, this proves countability of
$\Hh^0(Y)$ since a continuous map $Y\to\F$ is determined by its zero set.

Assume all absolute groups in degree $m-1$ are countable, where $m\ge1$.
For a fixed finite closed cover $Y=A_1\cup\cdots\cup A_k$, let
\[
 N(A_1,\ldots,A_k)=
 \{u\in\Hh^m(Y):u|_{A_j}=0\text{ for every }j\}.
\]
This subgroup is countable by induction on $k$. An empty cover has
empty union and the one-set case is immediate. Write $A=A_1$ and
$B=A_2\cup\cdots\cup A_k$. Restriction to $B$ takes the subgroup
into the countable $N(A_2,\ldots,A_k)$ computed in $B$. Two elements
in the same fiber differ by a class vanishing on both $A$ and $B$.
By \ref{c:mv} such classes form the image of $\Hh^{m-1}(A\cap B)$,
which is countable by the degree induction. Every nonempty fiber is
therefore contained in a translate of a countable group.

For each $u\in\Hh^m(Y)$ and $y\in Y$, $u|_{\{y\}}=0$. Apply
\ref{c:cont} to the downward directed closed neighborhoods of $y$
in $Y$, whose intersection is $\{y\}$. Some such neighborhood kills
$u$. Shrink it to a member of the countable family above with $y$ in
its interior. Compactness now puts $u$ in one of the subgroups $N$
for a finite cover drawn from this family. There are only countably
many such covers. This finishes the absolute induction.

For $P\subset Y$, $\Hh^0(Y,P)$ injects into $\Hh^0(Y)$. For $m\ge1$,
the kernel of $\Hh^m(Y,P)\to\Hh^m(Y)$ is an image of
$\Hh^{m-1}(P)$ by \ref{c:les}. Both the image and kernel are thus
countable, which proves the relative assertion.
\end{proof}

Since $\F$ has two elements, \ref{c:circle} gives exactly one nonzero
element in $\Hh^1(K)$ for every circle $K$. We use the resulting
canonical identification with $\F$ throughout.

\subsection{Compact supports}\label{sec:supports}
All the spaces below are subsets of a fixed compact metric space $Z$;
from Section~\ref{sec:basic} on, $Z=X$. A
subset $S\subset Z$ is \emph{locally closed} if $S=Y\setminus P$ for
compact $P\subset Y\subset Z$. For such $S$ we put
\[
  H^i_c(S)=\Hh^i(\cl S,\cl S\setminus S).
\]
If $S=Y\setminus P$ as above, then $Y=\cl S\cup P$ and $\cl S\cap
P=\cl S\setminus S$, so by excision~\ref{c:exc} restriction gives a
canonical isomorphism $\Hh^i(Y,P)\cong H^i_c(S)$. We use these
identifications tacitly. In particular $H^i_c(D)=\Hh^i(Z,Z\setminus D)$
for open $D\subset Z$, and $H^i_c(Y)=\Hh^i(Y)$ for compact $Y$.

\emph{Every homomorphism between compactly supported groups used below,
other than a connecting homomorphism, is induced by an inclusion of
compact pairs.} Two kinds occur.
\begin{itemize}[leftmargin=1.5em]
\item \emph{Extension} $\ext:H^i_c(S')\to H^i_c(S)$ for $S'\subset S$
relatively open: write $S=Y\setminus P$ and $S'=Y\setminus P'$ with
$P\subset P'$; it is the restriction $\Hh^i(Y,P')\to\Hh^i(Y,P)$.
\item \emph{Restriction} $\res:H^i_c(S)\to H^i_c(S')$ for $S'\subset S$
relatively closed: write $S'=Y'\setminus(P\cap Y')$ with $Y'\subset Y$
compact; it is the restriction $\Hh^i(Y,P)\to\Hh^i(Y',P\cap Y')$.
\end{itemize}
Both are independent of the choices, by naturality and excision.
Because both are restrictions of pairs, any two composites of such maps
between the same two groups agree whenever they are induced by the same
inclusion of pairs. In particular, if $S'\subset S$ is relatively open,
$S''\subset S$ relatively closed, then
\begin{equation}\label{eq:basechange}
 \res_{S''}\circ\ext_{S'\to S}=\ext_{S'\cap S''\to S''}\circ
 \res_{S'\cap S''},
\end{equation}
and if $S'\cap S''=\varnothing$ this composite is zero. For $S$
relatively open in a compact $Y$, \emph{forgetting supports} is the
extension $\ext_{S\to Y}:H^i_c(S)\to\Hh^i(Y)$, that is, the
restriction $\Hh^i(Y,Y\setminus S)\to\Hh^i(Y)$; it commutes with
restriction to compact subsets of $Y$ by~\eqref{eq:basechange}.

\begin{lemma}[Exact sequences with supports]\label{lem:supports}
Let $S$ be locally closed.
\begin{enumerate}[leftmargin=2em,label=\textup{(\alph*)}]
\item If $S'\subset S$ is relatively open and $S''=S\setminus S'$, there
is an exact sequence
\[
 \cdots\to H^i_c(S')\xrightarrow{\ext}H^i_c(S)\xrightarrow{\res}
 H^i_c(S'')\to H^{i+1}_c(S')\to\cdots .
\]
\item If $S=S^-\cup S^+$ with $S^\pm$ relatively closed and
$S^0=S^-\cap S^+$, there is an exact Mayer--Vietoris sequence
\[
 \cdots\to H^i_c(S)\to H^i_c(S^-)\oplus H^i_c(S^+)\to H^i_c(S^0)
 \xrightarrow{\Delta}H^{i+1}_c(S)\to\cdots,
\]
natural for extension along relatively open subsets and for restriction
to relatively closed subsets, with the induced covers.
\item If $S=S_1\cup S_2$ with $S_1,S_2$ relatively open in $S$ and
disjoint, then $(\res,\res):H^i_c(S)\to H^i_c(S_1)\oplus H^i_c(S_2)$ is
injective, and every class of $H^i_c(S)$ is the sum of an extension
from $S_1$ and an extension from $S_2$. Hence $(\res,\res)$ is an
isomorphism, inverse to the sum of the extensions.
\item If $D_1,D_2$ are open in $Z$ and $H^{i+1}_c(D_1\cap D_2)=0$, then
the sum of the extensions $H^i_c(D_1)\oplus H^i_c(D_2)\to
H^i_c(D_1\cup D_2)$ is onto.
\end{enumerate}
The boundary $\Delta$ in (b) may be computed from any compact triad
$(Y;Y^-,Y^+;P)$ with $Y\setminus P=S$ and $Y^\pm\setminus P=S^\pm$ by
the composite of~\ref{c:mv}, under the canonical identifications. For
instance, when $Z=X$, for $D$ open and $t\in T$, the boundary for the cover of $D$
by $D\cap A_t$, $D\cap B_t$ is that of $(X;A_t\cup P,B_t\cup P;P)$,
$P=X\setminus D$, and also that of $(X;A_t,B_t;P)$.
\end{lemma}

\begin{proof}
Write $S=Y\setminus P$. For (a), $S''=Y''\setminus P$ with
$Y''=\cl{S''}\cup P$ compact and $S'=Y\setminus(Y''\cup P)$; the
sequence is that of the triple $(Y,Y''\cup P,P)$ after excision. For
(b), put $Y^\pm=\cl{S^\pm}\cup P$ and apply~\ref{c:mv} to
$(Y;Y^-,Y^+;P)$. Naturality follows from that of~\ref{c:mv} and the last
statement of the lemma (proved below from~\ref{c:exc} and~\ref{c:mv}
only): for $S'\subset S$ relatively open, $S'=Y\setminus P'$, use the
triad $(Y;Y^-\cup P',Y^+\cup P';P')\supset(Y;Y^-,Y^+;P)$; for $S''\subset
S$ relatively closed, $S''=Y''\setminus P$ with $Y''=\cl{S''}\cup P$, use
$(Y'';Y''\cap Y^-,Y''\cap Y^+;P)\subset(Y;Y^-,Y^+;P)$.

For (c) we work in the pair form. Put $K=\cl S$, $A'=K\setminus S_1$
and $B'=K\setminus S_2$; these are compact, $K=A'\cup B'$, $A'\cap
B'=K\setminus S$, and $H^i_c(S)=\Hh^i(K,A'\cap B')$,
$H^i_c(S_1)=\Hh^i(B',A'\cap B')$, $H^i_c(S_2)=\Hh^i(A',A'\cap B')$,
with $\res$ the restrictions of pairs. Apply~\ref{c:mv} to the triad
$(K;A',B';A'\cap B')$, for which $Y^0=P^0=A'\cap B'$, so that
$\Hh^{i-1}(Y^0,P^0)=0$: the restriction $\Hh^i(K,A'\cap
B')\to\Hh^i(A',A'\cap B')\oplus\Hh^i(B',A'\cap B')$ is injective. For
the second statement, let $\alpha\in\Hh^i(K,A'\cap B')$. By the
excision $\Hh^i(K,B')\cong\Hh^i(A',A'\cap B')$ there is
$\gamma\in\Hh^i(K,B')$ with the same restriction to $(A',A'\cap B')$
as $\alpha$, and likewise $\beta\in\Hh^i(K,A')$ with the same
restriction to $(B',A'\cap B')$. The restriction of $\beta$ to
$(A',A'\cap B')$ factors through $\Hh^i(A',A')=0$, and similarly for
$\gamma$ on $B'$. So $\alpha-\beta|_{(K,A'\cap B')}-\gamma|_{(K,A'\cap
B')}$ restricts to zero on both pieces and vanishes by the injectivity
just proved; and $\beta|_{(K,A'\cap B')}$, $\gamma|_{(K,A'\cap B')}$ are
the extensions of $\beta\in H^i_c(S_1)$ and $\gamma\in H^i_c(S_2)$.

For (d) we also use the pair form: put $Z_k=Z\setminus D_k$, so that
$H^i_c(D_k)=\Hh^i(Z,Z_k)$, $H^i_c(D_1\cup D_2)=\Hh^i(Z,Z_1\cap Z_2)$,
$H^{i+1}_c(D_1\cap D_2)=\Hh^{i+1}(Z,Z_1\cup Z_2)$, and the extensions
are restrictions of pairs. Let $\alpha\in\Hh^i(Z,Z_1\cap Z_2)$. By the
excision $\Hh^i(Z_1\cup Z_2,Z_2)\cong\Hh^i(Z_1,Z_1\cap Z_2)$, the
restriction of $\alpha$ to $(Z_1,Z_1\cap Z_2)$ is the image of some
$b\in\Hh^i(Z_1\cup Z_2,Z_2)$. In the sequence of the triple
$(Z,Z_1\cup Z_2,Z_2)$ the term after $\Hh^i(Z_1\cup Z_2,Z_2)$ is
$\Hh^{i+1}(Z,Z_1\cup Z_2)=0$, so $b$ is the restriction of some
$\beta_2\in\Hh^i(Z,Z_2)$. Then $\alpha-\beta_2|_{(Z,Z_1\cap Z_2)}$
restricts to zero on $(Z_1,Z_1\cap Z_2)$, and by the sequence of the
triple $(Z,Z_1,Z_1\cap Z_2)$ it is the restriction of some
$\beta_1\in\Hh^i(Z,Z_1)$.

For the last statement, let $(Y;Y^-,Y^+;P)$ be such a triad. Then
$\cl S\subset Y$, $\cl{S^\pm}\subset Y^\pm$ and $\cl S\setminus S\subset
P$, so the triad contains $(\cl S;\cl{S^-},\cl{S^+};\cl S\setminus S)$,
and the restrictions between corresponding pairs are excision
isomorphisms by~\ref{c:exc}: for instance $Y^\pm=\cl{S^\pm}\cup P^\pm$
with $\cl{S^\pm}\cap P=\cl{S^\pm}\setminus S$; similarly $Y=\cl S\cup P$
with $\cl S\cap P=\cl S\setminus S$; and since $Y^0\setminus
P=S^0\subset\cl{S^-}\cap\cl{S^+}$, we have $Y^0=(\cl{S^-}\cap\cl{S^+})\cup
P^0$ with $(\cl{S^-}\cap\cl{S^+})\cap P^0=(\cl{S^-}\cap\cl{S^+})\setminus
S$ (note that $\cl{S^-}\cap\cl{S^+}$ may be larger than $\cl{S^0}$). Naturality in~\ref{c:mv} for this inclusion identifies the two
sequences. Both triads named in the example satisfy the hypothesis.
\end{proof}

\begin{lemma}[Symmetry of the boundary]\label{lem:mvsym}
In~\ref{c:mv}, interchanging $Y^-$ and $Y^+$ does not change $\Delta$.
Consequently the boundary of Lemma~\ref{lem:supports}(b) does not
depend on the order of $S^-$ and $S^+$.
\end{lemma}

\begin{proof}
Write $\Delta_\pm$ for the composite of~\ref{c:mv} through $Y^\pm$ (so
$\Delta=\Delta_+$), and put $Q=Y^0\cup P$. Applying~\ref{c:mv} to
$(Y;Y^-,Y^+;Q)$, for which $Q^\pm=Y^0\cup P^\pm$ and $Q^0=Y^0$, and using
$\Hh^*(Y^0,Y^0)=0$, the restriction
$r=(r_-,r_+):\Hh^{i+1}(Y,Q)\to\bigoplus_\pm\Hh^{i+1}(Y^\pm,Y^0\cup
P^\pm)$ is an isomorphism. Let $e_\pm$ be the inverse of the excision
$\Hh(Y,Y^\mp\cup P)\to\Hh(Y^\pm,Y^0\cup P^\pm)$ (note
$Y^\pm\cap(Y^\mp\cup P)=Y^0\cup P^\pm$) followed by restriction to
$(Y,Q)$. Then $r_\pm e_\pm=\mathrm{id}$, and $r_\mp e_\pm=0$ because it
factors through $\Hh(Y^\mp,Y^\mp)=0$. Hence $e_-r_-+e_+r_+=\mathrm{id}$
on $\Hh^{i+1}(Y,Q)$. Let $\delta_Q$ be the boundary of the triple
$(Y,Q,P)$, precomposed with the inverse of the excision
$\Hh^i(Q,P)\to\Hh^i(Y^0,P^0)$. By naturality of~\ref{c:les} for
$(Y^\pm,Y^0\cup P^\pm,P^\pm)\subset(Y,Q,P)$, $r_\pm\delta_Q$ is the
boundary of the triple $(Y^\pm,Y^0\cup P^\pm,P^\pm)$ precomposed with
the first excision of~\ref{c:mv}. With $j:\Hh^{i+1}(Y,Q)\to
\Hh^{i+1}(Y,P)$ the restriction, this gives
$\Delta_\pm=j\,e_\pm r_\pm\delta_Q$. Therefore $\Delta_-+\Delta_+=
j\,\delta_Q=0$ by exactness of the triple sequence, and over $\F$ this
says $\Delta_-=\Delta_+$.
\end{proof}

\begin{lemma}[Tautness]\label{lem:taut}
Let $Y'\subset Y$ be compact and $\alpha\in\Hh^i(Y)$.
\begin{enumerate}[leftmargin=2em,label=\textup{(\alph*)}]
\item If $\alpha|_{Y'}=0$, there is $\epsilon>0$ such that $\alpha$
vanishes on $Y\cap N_\epsilon(Y')$, where $N_\epsilon(Y')$ is the closed
$\epsilon$-neighborhood of $Y'$ in $X$.
\item Every class on $Y'$ is the restriction of a class on
$Y\cap N_\epsilon(Y')$ for some $\epsilon>0$.
\end{enumerate}
The same holds for pairs $(Y,P)\supset(Y',P')$ with the neighborhoods
$(Y\cap N_\epsilon(Y'),P\cap N_\epsilon(Y'))$ when $P'=P\cap Y'$.
\end{lemma}

\begin{proof}
Apply~\ref{c:cont} to the decreasing family $Y\cap N_{1/k}(Y')$, whose
intersection is $Y'$ (for pairs, to $(Y\cap N_{1/k}(Y'),P\cap
N_{1/k}(Y'))$, whose intersection is $(Y',P\cap Y')$): an element of a direct limit vanishes if and only
if it vanishes at some stage, and every element of a direct limit is
represented at some stage.
\end{proof}

\subsection{Circles and their subsets}\label{sec:circles}
The walls are circles, so the following elementary consequences
of~\ref{c:fun}--\ref{c:circle} are used constantly.

\begin{lemma}[Circle toolkit]\label{lem:circle}
Let $K$ be a space homeomorphic to $S^1$.
\begin{enumerate}[leftmargin=2em,label=\textup{(\alph*)}]
\item A compact space that embeds in $\R$, in particular an arc or a
proper compact subset of $K$, has $\Hh^i=0$ for $i\ge1$. Every compact
pair $(Y,P)$ with $Y\subset K$ has $\Hh^i(Y,P)=0$ for $i\ge2$, and every
locally closed $S\subset K$ has $H^i_c(S)=0$ for $i\ge2$.
\item $\Hh^1(K)=\F$ and $\Hh^0(K)=\F$.
\item If $W\subset K$ is open and connected, $W\ne\varnothing$, then
$H^1_c(W)\cong\F$, and the map $H^1_c(W)\to\Hh^1(K)$ forgetting supports
is an isomorphism. We write $\omega_W$ for the nonzero element.
\item If $W\subset K$ is open with components $W_\alpha$, then every
element of $H^1_c(W)$ is a finite sum of extensions
$\ext(\omega_{W_\alpha})$. If $W'\subset W$ is nonempty, open and connected,
$\ext_{W'\to W_\alpha}(\omega_{W'})=\omega_{W_\alpha}$ for the component $W_\alpha\supset
W'$.
\item Let $S$ be relatively closed in an open set $W\subset K$. If a
component $W_\alpha$ of $W$ is not contained in $S$, then
$\res_{S\cap W_\alpha}(\omega_{W_\alpha})=0$. Every element of
$H^1_c(S)$ is a finite sum of extensions $\ext_{W_\alpha\to
S}(\omega_{W_\alpha})$ over components $W_\alpha\subset S$ of $W$. In
particular, if $W$ is connected and $S\ne W$, then $H^1_c(S)=0$.
\item If $S$ is locally closed in $K$, then $H^0_c(S)$ is the space of
continuous functions $\cl S\to\F$ vanishing on $\cl S\setminus S$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first statement is~\ref{c:line} and~\ref{c:fun}; a proper
compact subset of $K$ misses a point $p$ and $K\setminus\{p\}\cong\R$.
For the second, write $K=K_1\cup K_2$ as a union of two arcs meeting in
two points and apply~\ref{c:mv} to $(Y;Y\cap K_1,Y\cap K_2;P)$: the
pieces embed in $\R$, and their intersection $Y^0$ is finite, so by~(a)
for absolute groups and the exact sequences of the pairs,
$\Hh^i(Y^\pm,P^\pm)=0$ for $i\ge2$ and $\Hh^i(Y^0,P^0)=0$ for $i\ge1$;
for $i=1$ use also that $\Hh^0(Y^0)\to\Hh^0(P^0)$ is onto, since every
function on the finite set $P^0$ extends to $Y^0$ (\ref{c:zero}). Hence
all groups $\Hh^i(Y,P)$ in degrees $\ge2$ vanish. The statement on $H^i_c$ follows.

(b) is~\ref{c:circle} and~\ref{c:zero}.

(c) If $W=K$ this is (b). Otherwise $K\setminus W$ is an arc or a point,
hence connected with $\Hh^1=0$ by~(a), and the exact sequence of the
pair $(K,K\setminus W)$,
\[
 \Hh^0(K)\to\Hh^0(K\setminus W)\to\Hh^1(K,K\setminus W)\to\Hh^1(K)\to
 \Hh^1(K\setminus W)=0,
\]
has first map an isomorphism $\F\to\F$ by~\ref{c:zero}. Hence
$H^1_c(W)=\Hh^1(K,K\setminus W)\to\Hh^1(K)$ is an isomorphism.

(d) For a finite union $W_F$ of components this is
Lemma~\ref{lem:supports}(c) applied repeatedly, together with (c). In
general $K\setminus W=\bigcap_F(K\setminus W_F)$ over the finite unions
$W_F$ of components. The open sets $W_F$ increase with $F$, so their
compact complements $K\setminus W_F$ form a downward directed family.
By~\ref{c:cont} every class of $H^1_c(W)=\Hh^1(K,K\setminus W)$
is the restriction of a class of some $\Hh^1(K,K\setminus W_F)$, that
is, an extension from some $W_F$. For the last statement, factor
$\ext_{W'\to W}=\ext_{W_\alpha\to W}\circ\ext_{W'\to W_\alpha}$. By (c),
forgetting supports is injective on $H^1_c(W_\alpha)$, and both
$\ext_{W'\to W_\alpha}(\omega_{W'})$ and $\omega_{W_\alpha}$ map to the
generator of $\Hh^1(K)$, so they are equal.

(e) For the first statement, $W_\alpha\setminus S$ is a nonempty open
subset of $W_\alpha$; let $W'$ be one of its components. By (d),
$\omega_{W_\alpha}=\ext(\omega_{W'})$, and by~\eqref{eq:basechange}
its restriction to $S\cap W_\alpha$ factors through
$H^1_c(W'\cap S)=H^1_c(\varnothing)=0$. For the second, let $\kappa\in
H^1_c(S)$. The sequence of Lemma~\ref{lem:supports}(a) for $W\setminus
S\subset W$ shows that $\res_S:H^1_c(W)\to H^1_c(S)$ is onto, the next
term $H^2_c(W\setminus S)$ being zero by (a). Write
$\kappa=\res_S(\theta)$ and $\theta=\sum\ext(\omega_{W_\alpha})$ by
(d). By~\eqref{eq:basechange} and the first statement, the terms with
$W_\alpha\not\subset S$ restrict to zero, and for $W_\alpha\subset S$,
$\res_S(\ext_{W_\alpha\to W}\omega_{W_\alpha})=\ext_{W_\alpha\to
S}(\omega_{W_\alpha})$.

(f) The pair sequence of $(\cl S,\cl S\setminus S)$ and~\ref{c:zero}.
\end{proof}

\section{Topology of spaces with circle midsets}\label{sec:basic}

From now on $X$ satisfies \eqref{C}.

\begin{lemma}[Basic topology]\label{lem:basic}
\begin{enumerate}[leftmargin=2em,label=\textup{(\alph*)}]
\item $X$ is a locally connected continuum without isolated points, and
every region of $X$ is arcwise connected.
\item No open subset of $X$ is homeomorphic to an open interval of
$\R$. In particular no wall has interior.
\item Every region contains a triod.
\item A triod admits no continuous injection into $\R$.
\item No point separates $X$: $X\setminus\{p\}$ is connected for every
$p$. Consequently $X\setminus\{p\}$ is arcwise connected and $T$ is
path connected.
\item $\|f_t-f_s\|_\infty\le d(a,a')+d(b,b')$ for $t=(a,b)$,
$s=(a',b')$. The set $\{(t,x)\in T\times X:x\in K_t\}$ is closed in
$T\times X$, and the maps $t\mapsto K_t,A_t,B_t$ are upper
semicontinuous: if $N$ is a neighborhood of $K_t$ (respectively of
$A_t$, $B_t$), then $K_s\subset N$ (respectively $A_s\subset N$,
$B_s\subset N$) for all $s$ near $t$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) This is Input~\ref{in:lc}, since $X$ has at least two points and
satisfies~\eqref{C}. A continuum
with at least two points has no isolated points, and regions are
arcwise connected by Input~\ref{in:arc}.

(b) Let $J\subset X$ be open and $h:(0,1)\to J$ a homeomorphism. Put
$a=h(1/4)$, $b=h(3/4)$ and $t=(a,b)$. Since $f_t\circ h$ is negative at
$1/4$ and positive at $3/4$, the set $M=h^{-1}(K_t)$ is nonempty; it is
closed in $(0,1)$. We claim it is open. The set $K_t\cap J$ is open in
the circle $K_t$, so each point $m\in M$ has a neighborhood in $M$
homeomorphic to an open interval. Such a neighborhood is a connected
subset of $(0,1)$, hence an interval, and an interval homeomorphic to
an open interval is open (removing any point disconnects it). So $M$ is
open, hence $M=(0,1)$ and $a\in K_t$, which is impossible. If a wall
$K_t$ contained a nonempty open set $W$ of $X$, then $W$ would be open
in the circle $K_t$ and would contain an open arc, open in $W$ and hence
in $X$.

(c) Let $R$ be a region. By (a) it contains two points and an arc
$\alpha$ joining them. Let $p$ be an interior point of $\alpha$ and $R'$
a region with $p\in R'\subset R$ missing the endpoints of $\alpha$. If
$R'$ were contained in $\alpha$, it would be an open subset of the open
arc $\alpha\setminus\{\text{endpoints}\}$ containing $p$, so it would
contain an open arc open in $X$, contrary to (b). Choose $q\in
R'\setminus\alpha$ and an arc $\beta\subset R'$ from $q$ to $p$. Let
$p'$ be the first point of $\beta$, starting from $q$, lying on
$\alpha$. Then $p'\in R'$ is an interior point of $\alpha$, and the
subarc of $\beta$ from $q$ to $p'$ together with the two subarcs of
$\alpha$ from $p'$ to its endpoints is a triod in $R$.

(d) A continuous injection of a triod into $\R$ is an embedding onto a
compact interval. Removing the common endpoint leaves three components,
while removing a point from an interval leaves at most two.

(e) Suppose $X\setminus\{p\}=D\sqcup E$ with $D,E$ nonempty and open.
Choose $z\in E$. The open set $D$ contains a region, hence a triod $Y$
by (c), and by (d)
there are $u\ne v$ in $Y$ with $d(z,u)=d(z,v)$, so $z\in K(u,v)$. Since
$Y$ is connected and $f_{(u,v)}$ changes sign on it, $K(u,v)$ also meets
$D$. A circle minus at most one point is connected, so $K(u,v)\setminus
\{p\}$ lies in $D$ or in $E$, a contradiction. By Input~\ref{in:arc},
$X\setminus\{p\}$ is arcwise connected. Given $(a,b),(a',b')\in T$,
choose $e\notin\{a,a'\}$; move the second site from $b$ to $e$ in
$X\setminus\{a\}$, then the first from $a$ to $a'$ in
$X\setminus\{e\}$, and then the second from $e$ to $b'$ in
$X\setminus\{a'\}$.

(f) The inequality is the triangle inequality. Closedness of the
incidence set follows. If $K_{s_j}\not\subset N$ for a sequence $s_j\to t$, a limit of
points $x_j\in K_{s_j}\setminus\Int N$ lies in $K_t\setminus\Int N$,
which is empty; the same argument applies to the closed sides.
\end{proof}

\begin{lemma}[Carriers and vanishing]\label{lem:carrier}
\begin{enumerate}[leftmargin=2em,label=\textup{(\alph*)}]
\item If $(Y_0,P)$ is a compact pair in $X$ and
$\alpha\in\Hh^i(Y_0,P)$ is nonzero, there is a compact $Y$ with
$P\subset Y\subset Y_0$ such that $\alpha|_{(Y,P)}\ne0$ and
$\alpha|_{(Y',P)}=0$ for every compact $Y'$ with $P\subset Y'\subsetneq
Y$. We call $Y$ a \emph{minimal carrier}. If $i\ge1$, then
$Y\setminus P$ has at least two points.
\item Every compact pair $(Y,P)$ in $X$ has $\Hh^i(Y,P)=0$ for $i\ge3$.
Consequently $H^i_c(S)=0$ for $i\ge3$ and every locally closed
$S\subset X$, and for open $D_1,D_2\subset X$ the sum of the extensions
$H^2_c(D_1)\oplus H^2_c(D_2)\to H^2_c(D_1\cup D_2)$ is onto.
\item Every compact $Z\subsetneq X$ has $\Hh^2(Z)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Order the compact sets $Y'$ with $P\subset Y'\subset Y_0$ and
$\alpha|_{(Y',P)}\ne0$ by reverse inclusion. The empty chain has upper bound $Y_0$. For a
nonempty chain, the intersection $Y''$ is compact and $\alpha|_{(Y'',P)}\ne0$: otherwise,
by continuity~\ref{c:cont}, $\alpha$ would vanish on some member of the
chain. Zorn's lemma gives a maximal element in the reverse order,
hence an inclusion-minimal carrier. If $Y\setminus P$ were
empty, $\Hh^i(Y,P)=0$; if it were a single point $y$, then $y$ would be
isolated in $Y$, and by the canonical identification of
Section~\ref{sec:supports}, $\Hh^i(Y,P)\cong H^i_c(\{y\})=\Hh^i(\{y\})=0$
for $i\ge1$ by~\ref{c:zero}.

(b) Suppose $\alpha\in\Hh^i(Y,P)$ is nonzero, $i\ge3$, and let $Y$ be a
minimal carrier, with distinct $u,v\in Y\setminus P$. Put $t=(u,v)$,
$Y^-=(Y\cap A_t)\cup P$ and $Y^+=(Y\cap B_t)\cup P$. These are compact,
contain $P$, and are proper subsets of $Y$, since $v\notin Y^-$ and
$u\notin Y^+$. By minimality $\alpha$ restricts to zero on both, so by
Mayer--Vietoris~\ref{c:mv} (relative to $P$) it lies in the image of
$\Hh^{i-1}(Y^-\cap Y^+,P)$. Now $Y^-\cap Y^+=(Y\cap K_t)\cup P$, and
by excision $\Hh^{i-1}((Y\cap K_t)\cup P,P)\cong\Hh^{i-1}(Y\cap K_t,
P\cap K_t)$, which vanishes by Lemma~\ref{lem:circle}(a) since
$i-1\ge2$. This contradicts $\alpha\ne0$. The statement for $H^i_c$ is
a special case, and the surjectivity is Lemma~\ref{lem:supports}(d),
since $H^3_c(D_1\cap D_2)=0$.

(c) Suppose $\alpha\in\Hh^2(Z)$ is nonzero and let $Y\subset Z$ be a
minimal carrier with $P=\varnothing$. Choose $z\in X\setminus Z$. If
$d(z,\cdot)$ were injective on $Y$, then $Y$ would embed in $\R$ and
$\Hh^2(Y)=0$ by Lemma~\ref{lem:circle}(a). So there are $u\ne v$ in $Y$
with $z\in K(u,v)$. As in (b), $\alpha$ comes from $\Hh^1(Y\cap
K(u,v))$, and $Y\cap K(u,v)$ is a compact subset of the circle $K(u,v)$
missing $z$, hence proper, so this group is zero by
Lemma~\ref{lem:circle}(a). Contradiction.
\end{proof}

\section{Wall classes and detection}\label{sec:walls}

\subsection{Wall classes}
Let $D\subset X$ be open and $t\in T$. The trace $K_t\cap D$ is an
open subset of the circle $K_t$, and $D$ is covered by its relatively
closed subsets $S^-=D\cap A_t$ and $S^+=D\cap B_t$, with intersection
$D\cap K_t$. Let
\[
  \Delta^D_t:H^1_c(D\cap K_t)\longrightarrow H^2_c(D)
\]
be the boundary of Lemma~\ref{lem:supports}(b) for this cover.

\begin{definition}\label{def:wallclass}
For $x\in K_t\cap D$ let $C$ be the component of $K_t\cap D$ containing
$x$, and put $e_D(t,x)=\Delta^D_t(\omega_C)\in H^2_c(D)$, where
$\omega_C\in H^1_c(C)\subset H^1_c(D\cap K_t)$ is as in
Lemma~\ref{lem:circle}(c),(d). We call $e_D(t,x)$ a \emph{wall class}
in $D$.
\end{definition}

Thus $e_D(t,x)$ depends only on the component of $K_t\cap D$ containing
$x$. Moreover $e_D(\tau t,x)=e_D(t,x)$: passing from $t$ to $\tau t$
interchanges $S^-$ and $S^+$, which does not change the boundary by
Lemma~\ref{lem:mvsym}. By Lemma~\ref{lem:supports}, $\Delta^D_t$ is also
the boundary of~\ref{c:mv} for the triad $(X;A_t,B_t;X\setminus D)$.

\begin{lemma}\label{lem:wallbasic}
Let $D\subset D'$ be open and $x\in K_t\cap D$.
\begin{enumerate}[leftmargin=2em,label=\textup{(\alph*)}]
\item $\ext_{D\to D'}(e_D(t,x))=e_{D'}(t,x)$.
\item If $e_D(t,x)\ne0$, then both strict signs of $f_t$ occur in every
neighborhood of $x$.
\item The boundary $\Delta^D_t$ maps $H^1_c(D\cap K_t)$ onto the span of
the wall classes $e_D(t,y)$, $y\in K_t\cap D$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Mayer--Vietoris is natural for extension
(Lemma~\ref{lem:supports}(b)), and $\ext(\omega_C)=\omega_{C'}$ for the
component $C'\supset C$ of $K_t\cap D'$ by Lemma~\ref{lem:circle}(d).

(b) Suppose $f_t\ge0$ on a region $N$ with $x\in N\subset D$ (the case
$f_t\le0$ is symmetric). Then $N\cap A_t=N\cap K_t$, so the cover of $N$
is $\{N\cap K_t,N\}$. The map $H^1_c(N\cap A_t)\oplus H^1_c(N\cap
B_t)\to H^1_c(N\cap K_t)$ is onto (use the first summand), so
$\Delta^N_t=0$ by exactness and $e_N(t,x)=0$. By (a),
$e_D(t,x)=\ext(e_N(t,x))=0$.

(c) $H^1_c(D\cap K_t)$ is spanned by the $\omega_C$, by
Lemma~\ref{lem:circle}(d).
\end{proof}

\subsection{Detection}
A \emph{detector} is a pair $(M,\xi)$ with $M\subset X$ compact and
$\xi\in\Hh^1(M)$. Its domain is the open set
$\dom(M)=\{t\in T:K_t\subset\Int M\}$ (open by
Lemma~\ref{lem:basic}(f)), and its \emph{detection set} is
\[
  \Det(M,\xi)=\{t\in\dom(M):\ \xi|_{K_t}\ne0\}.
\]
A rectangle $R$ is \emph{detecting} if $R\subset\Det(M,\xi)$ for some
detector.

\begin{lemma}[Detection]\label{lem:detect}
\begin{enumerate}[leftmargin=2em,label=\textup{(\alph*)}]
\item For every detector $(M,\xi)$ the set $\{t\in\dom(M):\xi|_{K_t}=0\}$
is open, so $\Det(M,\xi)$ is relatively closed in $\dom(M)$.
\item Let $R\subset\Det(M,\xi)$ be a detecting rectangle and $(M',\eta)$
any detector. Then $t\mapsto\eta|_{K_t}\in\F$ is locally constant on
$R\cap\dom(M')$.
\item The union $G_0$ of the interiors of the sets $\Det(M,\xi)$, over
all detectors $(M,\xi)$, is a dense open subset of $T$, and every point
of $G_0$ lies in a detecting rectangle whose factors are regions.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $\xi|_{K_t}=0$, by tautness (Lemma~\ref{lem:taut}) $\xi$
vanishes on $M\cap N_\epsilon(K_t)$ for some $\epsilon>0$. By upper
semicontinuity, $K_s$ lies in the interior of $N_\epsilon(K_t)$ and of
$M$ for $s$ near $t$, so $\xi|_{K_s}=0$.

(b) Vanishing of $\eta|_{K_t}$ is open by (a). On $M''=M\cap M'$, which
satisfies $\Int M''=\Int M\cap\Int M'\supset K_t$ for $t\in
R\cap\dom(M')$, the class $\eta|_{K_t}$ is nonzero if and only if it
equals $\xi|_{K_t}$, the nonzero element, that is, if and only if
$(\eta+\xi)|_{K_t}=0$; this is open by (a) applied to
$(M'',\eta|_{M''}+\xi|_{M''})$.

(c) Let $\mathcal M$ be the countable set of finite unions of closures
of members of $\Basis$. By~\ref{c:count}, the set of detectors $(M,\xi)$
with $M\in\mathcal M$ is countable. These detectors already cover $T$.
Fix $t\in T$ and let $\mathcal M_t$ be the set of $M\in\mathcal M$ with
$K_t\subset\Int M$. If $M_1,M_2\in\mathcal M_t$ and $y\notin K_t$, cover
$K_t$ by finitely many $B\in\Basis$ with $\cl B\subset\Int M_1\cap\Int
M_2$ and $y\notin\cl B$; the union of their closures lies in $\mathcal
M_t$, in $M_1\cap M_2$, and misses $y$. Hence $\mathcal M_t$ is directed
downward with intersection $K_t$, so by continuity~\ref{c:cont} the nonzero element of
$\Hh^1(K_t)$ is the restriction of some $\xi\in\Hh^1(M)$; then
$t\in\Det(M,\xi)$. Now let $W\subset T$ be open and nonempty. Since
$W\subset\bigcup\cl{\Det(M,\xi)}$, a countable union of closed sets,
Baire's theorem (Input~\ref{in:baire}; $T$ is locally compact) gives a
nonempty open $V\subset W\cap\cl{\Det(M,\xi)}$ for some detector. As
$V$ is open and meets $\Det(M,\xi)\subset\dom(M)$, the set
$V\cap\dom(M)$ is nonempty, open, and contained in
$\cl{\Det(M,\xi)}\cap\dom(M)=\Det(M,\xi)$ by (a). Hence $W$ meets the
interior of $\Det(M,\xi)$, so $G_0$ is dense. Finally, every point of
an open subset of $T$ has a product neighborhood whose factors are
regions, by local connectedness.
\end{proof}

\subsection{A nonzero relative class}

\begin{lemma}\label{lem:relative}
There is a compact $P\subset X$ with $\Hh^2(X,P)\ne0$.
\end{lemma}

\begin{proof}
Let $R=R_1\times R_2$ be a detecting rectangle whose factors are
regions (Lemma~\ref{lem:detect}(c)). We first show that two walls of
$R$ differ. Suppose all walls $K_s$, $s\in R$, equal one circle $K$.
Fix $b\in R_2$ and distinct $a,a'\in R_1$. Every $x\in K$ satisfies
$d(x,a)=d(x,b)=d(x,a')$, so $K\subset K(a,a')$; a circle contained in a
circle is equal to it, because a proper subset of a circle embeds in
$\R$ and a circle does not. Thus $K(a,a')=K$. But $K$ misses $R_1$,
since each point of $R_1$ is a site of a wall $K(\cdot,b)=K$ of $R$,
whereas $K(a,a')$ meets the connected set $R_1$, on which $f_{(a,a')}$
changes sign. This contradiction gives $s,s'\in R$ with $K=K_s\ne
L=K_{s'}$.

Since $K\cap L$ is a proper compact subset of $K$, it has $\Hh^1=0$
(Lemma~\ref{lem:circle}(a)), so by Mayer--Vietoris the restriction
$\Hh^1(K\cup L)\to\Hh^1(K)\oplus\Hh^1(L)$ is onto. Choose $\theta$
restricting to $(1,0)$. If $\theta$ were the restriction of a class
$w\in\Hh^1(X)$, then $t\mapsto w|_{K_t}$ would be locally constant on
the connected set $R$ by Lemma~\ref{lem:detect}(b) (with $M'=X$), yet it
takes the values $1$ at $s$ and $0$ at $s'$. Hence $\theta$ is not in
the image of $\Hh^1(X)\to\Hh^1(K\cup L)$, and by the exact sequence of
the pair $(X,P)$, $P=K\cup L$, its boundary in $\Hh^2(X,P)$ is nonzero.
\end{proof}

\subsection{The band lemma}
The next lemma makes wall classes locally constant in the parameter, at
generic parameters.

\begin{lemma}[Band lemma]\label{lem:band}
There is a set $G\subset G_0$, comeager in $X\times X$, with the
following property. For every $t\in G$, every $U\in\Basis$ and every
$x\in K_t\cap U$ there are $N\in\Basis$ with $x\in N\subset U$ and a
detecting rectangle $R\ni t$ whose factors are regions, such that
\begin{equation}\label{eq:uniform}
  e_U(s,y)=e_U(t,x)\qquad\text{for all } s\in R,\ y\in K_s\cap N.
\end{equation}
\end{lemma}

\begin{proof}
Cover $G_0$ by countably many detecting rectangles $R_k$ (by
Lemma~\ref{lem:detect}(c), and since $G_0$ is second countable, hence
Lindel\"of). For $k$, for $U,N\in\Basis$ with $N\subset U$, and for
$v\in H^2_c(U)$ (a countable group by~\ref{c:count}), let
$\Sigma(k,U,N,v)$ be the set of $s\in R_k$ such that $e_U(s,y)=v$ for
all $y\in K_s\cap N$ (vacuously true if $K_s\cap N=\varnothing$).

\emph{Claim: $\Sigma=\Sigma(k,U,N,v)$ is relatively closed in $R_k$.}
Let $s_j\in\Sigma$ converge to $t\in R_k$, and let $y\in K_t\cap N$.
Choose an open arc $I\subset K_t\cap N$ containing $y$ and let
$\omega\in\Hh^1(K_t,K_t\setminus N)=H^1_c(K_t\cap N)$ be the extension
of $\omega_I$. Put $C_\eta=\{|f_t|\le\eta\}$. The pairs
$(C_{1/m},C_{1/m}\setminus N)$ decrease with intersection
$(K_t,K_t\setminus N)$, so by continuity~\ref{c:cont} there is $\eta>0$
such that $\omega$ is the restriction of a class
$\omega_\eta\in\Hh^1(C_\eta,C_\eta\setminus N)$. Consider the closed cover of $X$ by
$\{f_t\le\eta\}$ and $\{f_t\ge-\eta\}$, whose intersection is
$C_\eta$, and its Mayer--Vietoris boundary
$\Delta_\eta:\Hh^1(C_\eta,C_\eta\setminus N)\to\Hh^2(X,X\setminus N)$
relative to $X\setminus N$. If $s\in T$ satisfies
$\|f_s-f_t\|_\infty<\eta$, then $A_s\subset\{f_t\le\eta\}$,
$B_s\subset\{f_t\ge-\eta\}$ and $K_s\subset\{|f_t|<\eta\}$. By
Lemma~\ref{lem:supports}, $\Delta^N_s$ is the boundary of~\ref{c:mv}
for the triad $(X;A_s,B_s;X\setminus N)$, so by naturality
of~\ref{c:mv} for the inclusion of this triad in
$(X;\{f_t\le\eta\},\{f_t\ge-\eta\};X\setminus N)$,
\begin{equation}\label{eq:bandnat}
  \Delta_\eta(\omega_\eta)=\Delta^N_s\big(\omega_\eta|_{(K_s,K_s\setminus N)}\big)
  \in H^2_c(N).
\end{equation}
For $s=t$ the right side is $\Delta^N_t(\omega)$, whose extension to
$U$ is $e_U(t,y)$ by Lemma~\ref{lem:wallbasic}(a) and
Lemma~\ref{lem:circle}(d). For $s=s_j$ with $j$ large, write
$\omega_\eta|_{(K_{s_j},K_{s_j}\setminus N)}=\sum_C m_C\,\omega_C$ as a
finite sum over components $C$ of $K_{s_j}\cap N$
(Lemma~\ref{lem:circle}(d)). Extending to $U$, each
$\Delta(\omega_C)$ becomes $e_U(s_j,y_C)$ for a point $y_C\in C$, which
equals $v$ because $s_j\in\Sigma$. Hence
\[
  e_U(t,y)=\Big(\sum_C m_C\Big)\,v .
\]
It remains to see that $\sum_C m_C=1$. Forgetting supports sends each
$\omega_C$ to the generator of $\Hh^1(K_{s_j})$
(Lemma~\ref{lem:circle}(c)), so $\sum_Cm_C$ is the restriction to
$K_{s_j}$ of the image $\bar\omega_\eta\in\Hh^1(C_\eta)$ of
$\omega_\eta$. Likewise the restriction of $\bar\omega_\eta$ to $K_t$
is the image of $\omega$ in $\Hh^1(K_t)$, which is $1$. Now
$(C_\eta,\bar\omega_\eta)$ is a detector, $t\in\dom(C_\eta)$, and
$t,s_j\in R_k$, so by Lemma~\ref{lem:detect}(b) the restriction of
$\bar\omega_\eta$ to $K_{s_j}$ is also $1$ for large $j$. (In particular
$K_{s_j}\cap N\ne\varnothing$ for large $j$, since an empty sum would
give $0$.) Thus $e_U(t,y)=v$, proving the claim.

The relative boundary $\partial_k\Sigma$ of $\Sigma$ in $R_k$ is closed
in $R_k$ with empty interior, so its closure in $T$ is nowhere dense.
Let $G$ be $G_0$ minus the union of the closures of all the sets
$\partial_k\Sigma(k,U,N,v)$. Since $G_0$ is open and dense in $T$
(Lemma~\ref{lem:detect}(c)), and $T$ is open and dense in $X\times X$
(the diagonal has empty interior since $X$ has no isolated points), $G$
is an open dense subset of $X\times X$ minus countably many nowhere
dense sets, that is, comeager in $X\times X$.

Let $t\in G$, $U\in\Basis$ and $x\in K_t\cap U$; choose $k$ with $t\in
R_k$. Let $C_x$ be the component of $K_t\cap U$ containing $x$. It is
open in $K_t$, so $C_x=K_t\cap O$ for an open $O\subset X$; choose
$N\in\Basis$ with $x\in N\subset O\cap U$. Then every $y\in K_t\cap N$
lies in $C_x$, so $e_U(t,y)=e_U(t,x)=:v$ and $t\in\Sigma(k,U,N,v)$.
Since $t\notin\partial_k\Sigma$, $t$ is an interior point of $\Sigma$;
take $R\subset\Sigma$ a rectangle about $t$ whose factors are regions.
It is detecting because $R\subset R_k$.
\end{proof}

\section{The sweep}\label{sec:sweep}

\begin{lemma}[Plateaus]\label{lem:plateau}
For $a\in X$ let $\Lambda_a$ be the set of $x\in X$ such that
$d(x,\cdot)$ is constant on a neighborhood of $a$. Then $d(a,\cdot)$ is
injective on $\Lambda_a$.
\end{lemma}

\begin{proof}
If $x\ne x'$ in $\Lambda_a$ had $d(a,x)=d(a,x')$, then $d(x,\cdot)$ and
$d(x',\cdot)$ would be constant near $a$ with the same value, so the
wall $K(x,x')$ would contain a neighborhood of $a$, contrary to
Lemma~\ref{lem:basic}(b).
\end{proof}

\begin{proposition}[The sweep]\label{prop:sweep}
There are $U\in\Basis$, a region $\Omega\subset U$, a nonzero $v\in
H^2_c(U)$ and a path $\gamma:[0,1]\to T$ contained in a detecting
rectangle such that, with $Q=\gamma([0,1])$,
\begin{align}
 e_U(s,y)&=v &&\text{for all } s\in Q,\ y\in K_s\cap\Omega,
 \label{eq:sweep}\\
 f_{\gamma(0)}(y)&<0<f_{\gamma(1)}(y) &&\text{for all } y\in\Omega.
 \label{eq:bracket}
\end{align}
In particular every point of $\Omega$ lies on a wall $K_s$, $s\in Q$.
\end{proposition}

The last assertion holds because $s\mapsto f_s(y)$ changes sign on the
connected set $Q$. We call $(U,\Omega,v,\gamma)$ a \emph{sweep}. The
proof is by contradiction and occupies the rest of this section.
Assume from now until the end of the proof that no sweep exists.

\begin{lemma}\label{lem:flat}
Let $t=(a,b)\in G$, let $D\subset X$ be open, and let $x\in K_t\cap D$
with $e_D(t,x)\ne0$. If no sweep exists, then $x\in\Lambda_a$.
\end{lemma}

\begin{proof}
Choose $U\in\Basis$ with $x\in U\subset D$. By
Lemma~\ref{lem:wallbasic}(a), $e_D(t,x)=\ext(e_U(t,x))$, so
$v:=e_U(t,x)\ne0$. Let $N$ and $R=R_1\times R_2$ be as in the band
lemma~\ref{lem:band}. The factors of $R$ are regions, hence arcwise
connected, so $R$ is path connected.

Suppose some observer $y\in N$ and parameters $s_0,s_1\in R$ satisfy
$f_{s_0}(y)<0<f_{s_1}(y)$. Join $s_0$ to $s_1$ by a path $\gamma$ in
$R$ and let $\Omega\subset N$ be a region containing $y$ on which
$f_{s_0}<0<f_{s_1}$. By \eqref{eq:uniform}, $e_U(s,y')=v$ for all
$s\in\gamma([0,1])$ and $y'\in K_s\cap\Omega$, so $(U,\Omega,v,\gamma)$
is a sweep. Hence no observer in $N$ sees both strict signs as the
parameter ranges over $R$.

Now if $f_s(x)\ne0$ for some $s\in R$, say $f_s(x)>0$, then $f_s>0$ on a
neighborhood $N'\subset N$ of $x$. By Lemma~\ref{lem:wallbasic}(b),
$f_t$ takes a negative value at some $y\in N'$, and this observer sees
both signs for the parameters $t,s\in R$. Hence $f_s(x)=0$ for every
$s=(a',b')\in R$. Taking $b'=b$, we get $d(x,a')=d(x,b)$ for all
$a'\in R_1$, a neighborhood of $a$. So $x\in\Lambda_a$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sweep}]
\emph{Step 1: a carrier.} Let $P$ be as in Lemma~\ref{lem:relative} and
let $Y$, $P\subset Y\subset X$, be a minimal carrier of a nonzero class
of $\Hh^2(X,P)$ (Lemma~\ref{lem:carrier}(a)), with surviving class
$\alpha\in\Hh^2(Y,P)$. Choose distinct $o,o'\in Y\setminus P$ and an
open $N\ni o$ with $\cl N\cap(P\cup\{o'\})=\varnothing$.

\emph{Step 2: cuts with a common first site.} We find $a\in X$ and
$t_i=(a,b_i)\in G$, $1\le i\le k$, with
\begin{equation}\label{eq:cuts}
  f_{t_i}(o)<0\quad(1\le i\le k),\qquad
  Y\cap A_{t_1}\cap\dots\cap A_{t_k}\subset N .
\end{equation}
For $y\in Y\setminus N$ the comparison $(o,y)$ is negative at $o$ and
positive at $y$. By continuity of $(a,b,x)\mapsto f_{(a,b)}(x)$ there
are open sets $V_y\ni o$, $Q_y\ni y$ and $O_y\ni y$ such that
$f_{(a,b)}(o)<0$ and $f_{(a,b)}>0$ on $O_y$ whenever $a\in V_y$, $b\in
Q_y$. Choose $y_1,\dots,y_k$ with $Y\setminus N\subset\bigcup_iO_{y_i}$
and put $V_*=\bigcap_iV_{y_i}$, an open neighborhood of $o$. The set $G$
is comeager in $X\times X$ (Lemma~\ref{lem:band}). By the Kuratowski--Ulam theorem
(Input~\ref{in:ku}) there is $a\in V_*$ whose section $\{b:(a,b)\in G\}$
is comeager, hence dense, in $X$. Choose $b_i\in Q_{y_i}$ with
$t_i=(a,b_i)\in G$. Then \eqref{eq:cuts} holds: if $y'\in Y\setminus N$
then $y'\in O_{y_i}$ for some $i$, so $f_{t_i}(y')>0$ and $y'\notin
A_{t_i}$.

Choose an open $W\ni o$ with $W\subset N$ on which every $f_{t_i}$ is
negative. Then $W\cap P=\varnothing$ and $W\cap B_{t_i}=\varnothing$
for all $i$.

\emph{Step 3: a localized class.} The set $Y\setminus W$ is compact,
contains $P$, and is a proper subset of $Y$ (it misses $o$). By
minimality $\alpha$ restricts to zero on $(Y\setminus W,P)$, so by the
exact sequence of the triple $(Y,Y\setminus W,P)$ there is
$\beta\in\Hh^2(Y,Y\setminus W)=H^2_c(Y\cap W)$ whose image in
$\Hh^2(Y,P)=H^2_c(Y\setminus P)$ is $\alpha$; that image is the
extension $\ext_{Y\cap W\to Y\setminus P}(\beta)$.

\emph{Step 4: marking components.} Put $Y_0=Y$, $\mathcal P_0=P$ and, for
$1\le i\le k$, $Y_i=Y_{i-1}\cap A_{t_i}$. We define closed sets
$\mathcal P_0\subset \mathcal P_1\subset\dots\subset \mathcal P_k$ with $\mathcal P_i\cap W=\varnothing$
and $\mathcal P_i\setminus \mathcal P_{i-1}\subset K_{t_i}\cap\Lambda_a$, and we show
that the classes
\[
  \beta_i=\ext_{Y_i\cap W\to Y_i\setminus \mathcal P_i}\big(\res_{Y_i\cap W}(\beta)\big)
  \in H^2_c(Y_i\setminus \mathcal P_i)
\]
are all nonzero. (The extension is defined because $Y_i\cap W$ is
relatively open in $Y_i\setminus \mathcal P_i$, as $\mathcal P_i\cap W=\varnothing$.) For
$i=0$, $\beta_0=\alpha\ne0$ by Step~3.

Let $1\le i\le k$ and suppose $\mathcal P_{i-1}$ is defined and
$\beta_{i-1}\ne0$. Write $t=t_i$, $D=X\setminus \mathcal P_{i-1}$ (open) and
$Z=Y_{i-1}\cap D=Y_{i-1}\setminus \mathcal P_{i-1}$, a relatively closed subset
of $D$. Cover $Z$ by $Z^-=Z\cap A_t$ and $Z^+=Z\cap B_t$, with
intersection $Z\cap K_t$, and let $\Delta^Z:H^1_c(Z\cap K_t)\to H^2_c(Z)$
be the boundary. The components $C$ of $K_t\cap D$ are open arcs or the
whole circle, and the sets $Z\cap C$ are relatively clopen in $Z\cap
K_t$. By Lemma~\ref{lem:circle}(e), $H^1_c(Z\cap K_t)$ is spanned by
the classes
\begin{equation}\label{eq:decomp}
  \ext_{C\to Z\cap K_t}(\omega_C),\qquad C\subset Z \text{ a component of }
  K_t\cap D,
\end{equation}
which we again write $\omega_C$. Call such a component \emph{marked} if
$\Delta^Z(\omega_C)\ne0$,
and put
\[
  \mathcal P_i=\mathcal P_{i-1}\cup\bigcup\{C: C \text{ marked}\}.
\]

\emph{$\mathcal P_i$ is closed.} A limit point $p\notin \mathcal P_{i-1}$ of marked
components lies in $K_t\cap D$, hence in a component $C_p$ of $K_t\cap
D$; as $C_p$ is a neighborhood of $p$ in $K_t$, it meets a marked
component, so it is marked and $p\in \mathcal P_i$.

\emph{$\mathcal P_i\cap W=\varnothing$}, because $W\cap K_t=\varnothing$.

\emph{$\mathcal P_i\setminus \mathcal P_{i-1}\subset\Lambda_a$.} Let $x$ lie in a marked
component $C$. Restriction from $D$ to the relatively closed set $Z$ is
compatible with the two Mayer--Vietoris sequences
(Lemma~\ref{lem:supports}(b)), and by~\eqref{eq:basechange} it maps
$\ext_{C\to D\cap K_t}(\omega_C)$ to the class $\omega_C$
of~\eqref{eq:decomp}, because $C\subset Z$. Hence $\res_Z(e_D(t,x))=\Delta^Z(\omega_C)\ne0$,
so $e_D(t,x)\ne0$ and $x\in\Lambda_a$ by Lemma~\ref{lem:flat}.

\emph{$\beta_i\ne0$.} Suppose $\beta_i=0$. Let $Z'=Z\setminus \mathcal P_i$,
which is relatively open in $Z$, with the cover $Z'^-=Z'\cap
A_t=Y_i\setminus \mathcal P_i$ and $Z'^+=Z'\cap B_t$. Let
$\beta'=\ext_{Y_{i-1}\cap W\to Z'}(\res_{Y_{i-1}\cap W}\beta)\in
H^2_c(Z')$. By \eqref{eq:basechange}, $\res_{Z'^-}(\beta')=\beta_i=0$,
and $\res_{Z'^+}(\beta')=0$ because $W\cap B_t=\varnothing$. By
Mayer--Vietoris for $Z'$, $\beta'=\Delta^{Z'}(\mu)$ for some $\mu\in
H^1_c(Z'\cap K_t)$. Extend to $Z$: $\ext_{Z'\to Z}(\beta')=\beta_{i-1}$,
and by naturality $\ext(\Delta^{Z'}(\mu))=\Delta^Z(\ext\mu)$. Now
$Z'\cap K_t$ is relatively closed in $K_t\cap(X\setminus\mathcal P_i)$,
whose components are the \emph{unmarked} components of $K_t\cap D$.
By Lemma~\ref{lem:circle}(e), applied to $Z'\cap K_t$ in this open
subset of $K_t$, $\mu$ is a finite sum of classes $\omega_C$ with $C$
unmarked and $C\subset Z'$, so $\ext\mu$ is a sum of the corresponding
classes~\eqref{eq:decomp}, each of which has $\Delta^Z(\omega_C)=0$ by
definition. Hence $\beta_{i-1}=\Delta^Z(\ext\mu)=0$, a
contradiction.

\emph{Step 5: the contradiction.} By \eqref{eq:cuts}, $Y_k\subset N$,
so $Y_k\cap P=\varnothing$ and $o'\notin Y_k$; thus $Y_k$ is a proper
compact subset of $X$ and $\Hh^2(Y_k)=0$ by
Lemma~\ref{lem:carrier}(c). The compact set $Y_k\cap \mathcal P_k$ is contained
in $\bigcup_i(\mathcal P_i\setminus \mathcal P_{i-1})\subset\Lambda_a$, so $d(a,\cdot)$
embeds it in $\R$ (Lemma~\ref{lem:plateau}) and $\Hh^1(Y_k\cap \mathcal P_k)=0$.
The exact sequence of the pair $(Y_k,Y_k\cap \mathcal P_k)$ gives
$H^2_c(Y_k\setminus \mathcal P_k)=\Hh^2(Y_k,Y_k\cap \mathcal P_k)=0$, contradicting
$\beta_k\ne0$.
\end{proof}

\begin{remark}
All cuts share their first site $a$. Thus all newly marked points
belong to the same set $\Lambda_a$, on which $d(a,\cdot)$ is injective
by Lemma~\ref{lem:plateau}. Every compact subset of their union
therefore embeds in $\R$. In Step~5 we apply this to
$Y_k\cap\mathcal P_k$, which is compact and misses $P$.
No embedding of the full union is needed. The implication of
Lemma~\ref{lem:flat} is used under the assumption that no sweep exists.
On the round sphere every wall class is nonzero and
$\Lambda_a=\varnothing$, so that implication would fail in general.
\end{remark}

\section{Crossing, transport and coherence}\label{sec:transport}

\subsection{Two cuts}
Let $D\subset X$ be open and $t,r\in T$. The set $D\cap K_t$ is covered
by its relatively closed subsets $D\cap K_t\cap A_r$ and $D\cap K_t\cap
B_r$, with intersection $D\cap K_t\cap K_r$; let
$\Delta^{D,t}_r:H^0_c(D\cap K_t\cap K_r)\to H^1_c(D\cap K_t)$ be the
boundary of Lemma~\ref{lem:supports}(b) for this cover, and define
$\Delta^{D,r}_t:H^0_c(D\cap K_t\cap K_r)\to H^1_c(D\cap K_r)$
symmetrically.

\begin{lemma}[Two-cut identity; item~\ref{c:twocut}]\label{lem:twocut}
For every open $D$ and $t,r\in T$,
\[
  \Delta^D_t\circ\Delta^{D,t}_r=\Delta^D_r\circ\Delta^{D,r}_t
  \quad\text{as maps } H^0_c(D\cap K_t\cap K_r)\to H^2_c(D).
\]
\end{lemma}

This is item~\ref{c:twocut} for $S=D$ with the covers
$S_1^\pm=D\cap A_t,D\cap B_t$ and $S_2^\pm=D\cap A_r,D\cap B_r$; then
$\Delta_1=\Delta^D_t$, $\Delta_2^{(1)}=\Delta^{D,t}_r$, $\Delta_2=\Delta^D_r$
and $\Delta_1^{(2)}=\Delta^{D,r}_t$. Appendix~\ref{app:cochain} proves the general identity by
comparing the two lifts on a single compact pair.

\subsection{The crossing lemma}

\begin{lemma}[A zero interval]\label{lem:zerointerval}
Let $D$ be open, $r\in T$, and let $h:[0,1]\to D$ be continuous with
$f_r(h(0))<0<f_r(h(1))$. There are $0<\theta_0'<\theta_1'<1$ with
$f_r(h(\theta_0'))<0<f_r(h(\theta_1'))$ and a component $\Gamma'$ of
$K_r\cap D$ such that $h([\theta_0',\theta_1'])\cap K_r$ is nonempty and
contained in $\Gamma'$. When $h$ is injective we call the arc
$J'=h([\theta_0',\theta_1'])$ a \emph{zero interval} of $J=h([0,1])$
for $r$, with \emph{zero component} $\Gamma'$; it is determined by $J'$,
as the component of $K_r\cap D$ containing $J'\cap K_r$.
\end{lemma}

\begin{proof}
Put $g=f_r\circ h$. Let $\theta_1=\inf\{\theta:g(\theta)>0\}$; then
$g(\theta_1)=0$. Let $\theta_0=\sup\{\theta<\theta_1:g(\theta)<0\}$;
then $g(\theta_0)=0$ and $g=0$ on $[\theta_0,\theta_1]$, and there are
points arbitrarily close to $\theta_0$ on the left where $g<0$ and
points arbitrarily close to $\theta_1$ on the right where $g>0$. The
connected set $h([\theta_0,\theta_1])\subset K_r\cap D$ lies in one
component $\Gamma'$ of $K_r\cap D$. Since $\Gamma'$ is open and closed
in $K_r\cap D$ (components of open subsets of the circle $K_r$ are
open), the set $\Theta=\{\theta:g(\theta)=0,\ h(\theta)\notin\Gamma'\}$
is closed in $[0,1]$ and disjoint from $[\theta_0,\theta_1]$. Choose
$\theta_0'<\theta_0$ and $\theta_1'>\theta_1$ with
$g(\theta_0')<0<g(\theta_1')$ and
$[\theta_0',\theta_1']\cap\Theta=\varnothing$. Injectivity of $h$ is
not used.
\end{proof}

\begin{lemma}[Crossing]\label{lem:cross}
Let $D$ be open, $t,r\in T$, and let $\Gamma\subset K_t\cap D$ be
connected. Let $J\subset\Gamma$ be an arc from $u$ to $w$ with
$f_r(u)<0<f_r(w)$, and let $\Gamma'$ be a component of $K_r\cap D$ with
$J\cap K_r\subset\Gamma'$. Then there is $m\in\F$ such that
$e_D(t,x)=m\,e_D(r,z)$ for every $x\in\Gamma$ and every $z\in\Gamma'$.
In particular, if $e_D(t,x)\ne0$ then $e_D(t,x)=e_D(r,z)$ for every
$z\in\Gamma'$.
\end{lemma}

The hypotheses hold for a zero interval $J$ (of any arc in $\Gamma$)
and its zero component $\Gamma'$, by Lemma~\ref{lem:zerointerval}; this
is how the lemma is applied below. Note that $J\cap K_r$ is nonempty,
since $f_r$ changes sign on the connected set $J$.

\begin{proof}
Let $J^\circ=J\setminus\{u,w\}$. Since $J\ne K_t$, choose $q\in
K_t\setminus J$; a homeomorphism $K_t\setminus\{q\}\cong\R$ carries $J$
onto a compact interval with endpoints the images of $u,w$, so
$J^\circ$ is an open arc, open in $K_t$. Let $Z=J\cap K_r=J^\circ\cap
K_r$, a nonempty compact set which is relatively open in $D\cap K_t\cap
K_r$. Let $\chi\in H^0_c(D\cap K_t\cap K_r)$ be the indicator function
of $Z$ (Lemma~\ref{lem:circle}(f)). We compute both sides of the
two-cut identity on $\chi$.

\emph{First, $\Delta^{D,t}_r(\chi)=\omega_{C_t}$, where $C_t$ is the
component of $K_t\cap D$ containing $\Gamma$.} By naturality for
extension from $J^\circ$ (Lemma~\ref{lem:supports}(b)) and
Lemma~\ref{lem:circle}(d), it suffices to show that the boundary
$\Delta$ of the cover of $J^\circ$ by $J^\circ\cap A_r$ and $J^\circ\cap
B_r$ sends $\ind_Z$ to the nonzero element of $H^1_c(J^\circ)\cong\F$.
In terms of compact pairs, $J^\circ=J\setminus P$ with $P=\{u,w\}$,
and by Lemma~\ref{lem:supports} this boundary is that of~\ref{c:mv}
for the triad $(J;Y^-,Y^+;P)$ with $Y^-=J\cap A_r\ni u$ and
$Y^+=J\cap B_r\ni w$, since $Y^\pm\setminus P=J^\circ\cap A_r$,
$J^\circ\cap B_r$. Here $P^-=\{u\}$, $P^+=\{w\}$, $P^0=\varnothing$
and $Y^0=Z$. If $\Delta(\ind_Z)$ were zero, then by exactness there
would be continuous $g_\pm:Y^\pm\to\F$ with $g_-(u)=0$, $g_+(w)=0$ and
$g_--g_+=\ind_Z=1$ on $Y^-\cap Y^+=Z$ (Lemma~\ref{lem:circle}(f)). The
function equal to $g_-$ on $Y^-$ and to $g_++1$ on $Y^+$ is then well
defined and continuous on the arc $J$, hence constant, yet it takes the
value $0$ at $u$ and $1$ at $w$. Hence $\Delta(\ind_Z)\ne0$.

\emph{Second, $\Delta^{D,r}_t(\chi)=m\,\omega_{\Gamma'}$ for some
$m\in\F$.} Indeed $Z\subset\Gamma'$, and $\Gamma'\cap K_t$ is relatively
open in $D\cap K_t\cap K_r$, so $\chi$ is extended from $H^0_c(\Gamma'
\cap K_t)$; by naturality its image lies in the image of
$H^1_c(\Gamma')=\F\,\omega_{\Gamma'}$.

By Lemma~\ref{lem:twocut},
$e_D(t,x)=\Delta^D_t(\omega_{C_t})=\Delta^D_r(m\,\omega_{\Gamma'})
=m\,e_D(r,z)$ for every $z\in\Gamma'$ and every $x\in\Gamma$.
\end{proof}

\begin{corollary}[Common arcs]\label{cor:common}
Let $D$ be open, $s,t\in T$, and let $\Gamma_0\subset K_s\cap K_t\cap D$
be a connected set that contains an arc. If $e_D(s,x)\ne0$ and
$e_D(t,x)\ne0$ for some $x\in\Gamma_0$, then $e_D(s,x)=e_D(t,x)$.
\end{corollary}

\begin{proof}
Let $J_0\subset\Gamma_0$ be an arc from $u$ to $w$ and put $r=(u,w)$,
so that $f_r(u)<0<f_r(w)$. Let $J$ be a zero interval of $J_0$ for $r$,
with zero component $\Gamma'$ (Lemma~\ref{lem:zerointerval}). Apply
Lemma~\ref{lem:cross} twice with $\Gamma=\Gamma_0$ and this arc $J$:
once in the wall $K_t$ and once in the wall $K_s$. For $z\in\Gamma'$
this gives $e_D(t,x)=e_D(r,z)=e_D(s,x)$.
\end{proof}

\subsection{Transport}

\begin{proposition}[Transport]\label{prop:transport}
Let $D$ be open, $(t_j,x_j)\to(t,x)$ in $T\times X$ with $x_j\in
K_{t_j}\cap D$ and $x\in K_t\cap D$, and suppose that $e_D(t,x)\ne0$
and $e_D(t_j,x_j)\ne0$ for all $j$. Then $e_D(t_j,x_j)=e_D(t,x)$ for all
large $j$.
\end{proposition}

\begin{proof}
It suffices to show that every subsequence has a further subsequence
along which equality holds; we pass to subsequences freely. Let
$t=(a,b)$ and let $C_x$ be the component of $K_t\cap D$ containing $x$.

\emph{Setup.} Choose a closed arc $E\subset C_x$ containing $x$ in its
relative interior $E^\circ$, a path $\pi$ from $a$ to $b$ in
$X\setminus\{x\}$ (Lemma~\ref{lem:basic}(e)), and $\rho>0$ such that
$\cl B(x,\rho)\subset D$, $\cl B(x,\rho)\cap\pi=\varnothing$ and
$\cl B(x,\rho)\cap K_t\subset E^\circ$; the last is possible because
$K_t\setminus E^\circ$ is compact and misses $x$. For large $j$,
$f_{t_j}(a)<0<f_{t_j}(b)$, so $K_{t_j}$ meets $\pi$, outside
$\cl B(x,\rho)$, and $x_j\in B(x,\rho)$. Following the circle $K_{t_j}$
from $x_j$ towards a point of $\pi$, let $y_j$ be the first point with
$d(x,y_j)=\rho$ and let $Y_j\subset K_{t_j}\cap\cl B(x,\rho)$ be the
arc from $x_j$ to $y_j$. It lies in the component of $K_{t_j}\cap D$
containing $x_j$. By Input~\ref{in:hyp} we may assume that $Y_j$
converges in the Hausdorff metric to a nonempty compact set $Y_\infty$
and that $y_j\to y$. Then $x,y\in Y_\infty$, $d(x,y)=\rho$, and
$Y_\infty\subset K_t\cap\cl B(x,\rho)\subset E^\circ$ because the
incidence set is closed. (We do not need to know that $Y_\infty$ is
connected.)

\emph{A crossing comparison.} Fix a homeomorphism $\varphi:E\to[0,1]$
with $\varphi(x)<\varphi(y)$. Choose $p,p'\in E$ with
$\varphi(x)<\varphi(p)<\varphi(p')<\varphi(y)$, and let $r=(p,p')$, so
that $f_r(p)<0<f_r(p')$. Apply Lemma~\ref{lem:zerointerval} to the arc
$\varphi^{-1}[\varphi(p),\varphi(p')]$, parametrized by
$\theta\mapsto\varphi^{-1}((1-\theta)\varphi(p)+\theta\varphi(p'))$: it
gives a zero interval $E'=\varphi^{-1}[\varphi(u),\varphi(w)]$ with
$\varphi(p)<\varphi(u)<\varphi(w)<\varphi(p')$, $f_r(u)<0<f_r(w)$, and
zero component $\Gamma'\supset E'\cap K_r$. Since $\Gamma'$ is open in
$K_r$, each point of $E'$ has a neighborhood in $D$ that either misses
$K_r$ or meets $K_r$ only in $\Gamma'$; by compactness there is an open
$V\supset E'$ in $D$ with $V\cap K_r\subset\Gamma'$.

\emph{The limit wall.} Apply Lemma~\ref{lem:cross} to $t$, $\Gamma=C_x$,
the arc $E'$ and $\Gamma'$. Since $e_D(t,x)\ne0$ we get
$e_D(t,x)=e_D(r,z)$ for $z\in\Gamma'$.

\emph{The approximating walls.} Extend $\varphi$ to a continuous
$g:X\to\R$ (Tietze). Parametrize $Y_j$ from $x_j$ to $y_j$. Since
$g(x_j)\to\varphi(x)<\varphi(u)$ and $g(y_j)\to\varphi(y)>\varphi(w)$,
for large $j$ there is a first point $w_j$ of $Y_j$ with
$g(w_j)=\varphi(w)$ and a last point $u_j$ before $w_j$ with
$g(u_j)=\varphi(u)$; let $Y'_j\subset Y_j$ be the arc from $u_j$ to
$w_j$, on which $\varphi(u)\le g\le\varphi(w)$. Every limit of points of
the arcs $Y'_j$ lies in $Y_\infty\subset E$ and has $g=\varphi$ in
$[\varphi(u),\varphi(w)]$, hence lies in $E'$. It follows that
$Y'_j\subset V$ for large $j$ (otherwise points of $Y'_j\setminus V$
would accumulate at a point of $E'\setminus V=\varnothing$), and that
$u_j\to u$ and $w_j\to w$ (their limits are points of $E$ with
$\varphi$-values $\varphi(u)$, $\varphi(w)$). Hence
$f_r(u_j)<0<f_r(w_j)$ for large $j$. Apply Lemma~\ref{lem:cross} to
$t_j$, the component $\Gamma_j$ of $K_{t_j}\cap D$ containing $Y_j$
(and $x_j$), the arc $Y'_j$ and $\Gamma'$, which is allowed because
$Y'_j\cap K_r\subset V\cap K_r\subset\Gamma'$. Since $e_D(t_j,x_j)\ne0$
we get $e_D(t_j,x_j)=e_D(r,z)=e_D(t,x)$ for large $j$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.15cm,y=1.15cm,font=\small,>=Stealth]
\draw[gray!60] (0,0) circle (2.2);
\node[gray,anchor=south east] at (-1.55,1.6) {$\cl B(x,\rho)$};
\draw[navy,very thick] (-2.7,0)--(2.7,0) node[right] {$K_t\supset E$};
\fill[navy] (0,0) circle (1.8pt) node[above left] {$x$};
\fill[navy] (2.2,0) circle (1.8pt) node[below right] {$y$};
\draw[rust,thick] (.1,-.55) .. controls (.5,.45) and (.95,-.45) .. (1.3,.25)
 .. controls (1.6,.75) and (1.9,-.35) .. (2.16,.45);
\fill[rust] (.1,-.55) circle (1.5pt) node[below] {$x_j$};
\fill[rust] (2.16,.45) circle (1.5pt) node[above right] {$y_j$};
\draw[teal,thick] (1.05,-1.6)--(1.05,1.6) node[above] {$K_r$};
\fill[teal] (.75,0) circle (1.5pt) node[below left] {$u$};
\fill[teal] (1.4,0) circle (1.5pt) node[below right] {$w$};
\end{tikzpicture}
\caption{Transport. The stopped arcs $Y_j\subset K_{t_j}$ (rust)
converge into the arc $E$ of the limit wall. A comparison $r$ with sites
on $E$ crosses $E$ between $u$ and $w$, and all its zeros near $E'$ lie
in one component $\Gamma'$ of $K_r\cap D$. The crossing lemma
identifies both $e_D(t,x)$ and $e_D(t_j,x_j)$ with the class of
$\Gamma'$.}
\label{fig:transport}
\end{figure}

\begin{remark}
Transport requires the approximating classes $e_D(t_j,x_j)$ to be
nonzero: the crossing lemma identifies a \emph{nonzero} class on the
arc being cut with the class of the cutting wall, but a nonzero class
on the cutting wall does not force the class of the arc being cut to be
nonzero. This is why the sweep of Proposition~\ref{prop:sweep} must
produce nonzero classes before transport is used.
\end{remark}

\subsection{Coherence}

\begin{proposition}[Coherence]\label{prop:coherent}
Let $D$ be open, $Q\subset T$ compact and connected, and
$\Omega'\subset D$ a region. Suppose that
\begin{enumerate}[leftmargin=2em,label=\textup{(\roman*)}]
\item there are $s_0,s_1\in Q$ with $f_{s_0}<0<f_{s_1}$ on $\Omega'$,
and
\item $e_D(s,y)\ne0$ for all $s\in Q$ and $y\in K_s\cap D$.
\end{enumerate}
Then there is a nonzero $c\in H^2_c(D)$ such that $e_D(t,x)\in\{0,c\}$
for every $t\in T$ and $x\in K_t\cap\Omega'$, and $e_D(s,x)=c$ for
every $s\in Q$ and $x\in K_s\cap\Omega'$.
\end{proposition}

\begin{proof}
\emph{Local constancy on $\mathcal Z=\{(s,y):s\in Q,\ y\in K_s\cap D\}$.}
For every $(s,y)\in\mathcal Z$ there is a neighborhood $N$ of $(s,y)$
in $T\times X$ such that $e_D(s',y')=e_D(s,y)$ for all $(s',y')\in
N\cap\mathcal Z$. Otherwise there is a sequence in $\mathcal Z$
converging to $(s,y)$ along which the wall classes differ from
$e_D(s,y)$; all these classes are nonzero by (ii), and this contradicts
transport (Proposition~\ref{prop:transport}).

\emph{Uniqueness at a point.} Fix $x\in\Omega'$, and suppose that
$t_1,t_2\in T$ satisfy $x\in K_{t_1}\cap K_{t_2}$ and that
$c_1=e_D(t_1,x)$ and $c_2=e_D(t_2,x)$ are nonzero and distinct. For
$c\in H^2_c(D)$ let $\iota(c)=2$ if $c=c_1$ and $\iota(c)=1$ otherwise,
so that $c_{\iota(c)}\ne c$. Call $s\in Q$ a \emph{tie} if $f_s(x)=0$;
for a tie put $c(s)=e_D(s,x)$, nonzero by (ii), and $i(s)=\iota(c(s))$.

For each tie $s$ we choose the following data. By local constancy on
$\mathcal Z$ there are a neighborhood $Q_s$ of $s$ in $T$ and an open
$N_s\ni x$ inside $D$ such that $e_D(s',z)=c(s)$ whenever $s'\in
Q_s\cap Q$ and $z\in K_{s'}\cap N_s$. Let $h_s:[0,1]\to K_{t_{i(s)}}\cap
N_s$ be an arc with $h_s(1/2)=x$ (Lemma~\ref{lem:circle} and (E3)); its
interior $h_s((0,1))$ is open in the circle $K_{t_{i(s)}}$, say
$h_s((0,1))=K_{t_{i(s)}}\cap O_s$ with $O_s$ open in $X$. We write
$\Gamma_s=h_s([0,1])$. The data have two properties.

\emph{(1) No $s'\in Q_s\cap Q$ takes both strict signs on $\Gamma_s$.}
Otherwise $\Gamma_s$ contains an arc $J_0$ from a point where
$f_{s'}<0$ to one where $f_{s'}>0$. Let $J$ be a zero interval of
$J_0$ for $s'$, with zero component $\Gamma'$, and pick $z\in J\cap
K_{s'}$ (Lemma~\ref{lem:zerointerval}). Lemma~\ref{lem:cross}, applied
to the wall $K_{t_i}$ ($i=i(s)$), $r=s'$, $\Gamma=\Gamma_s$ and $J$,
gives $c_i=e_D(t_i,x)=e_D(s',z)$ (the first class is nonzero). But
$z\in K_{s'}\cap N_s$, so $e_D(s',z)=c(s)$, contrary to the choice of
$i$.

\emph{(2) $f_s$ does not vanish identically on $h_s([\tfrac12-\eta,
\tfrac12+\eta]\cap[0,1])$, for any $\eta>0$.} Otherwise this arc lies
in $K_s\cap K_{t_i}\cap D$, and Corollary~\ref{cor:common} gives
$c(s)=e_D(s,x)=e_D(t_i,x)=c_i$, again contrary to the choice of $i$.

\emph{Labels.} For a strict sign $\epsilon\in\{-,+\}$ let $Q^\epsilon$
be the set of $s\in Q$ such that either $f_s(x)$ has sign $\epsilon$,
or $s$ is a tie and $f_s$ takes the sign $\epsilon$ somewhere on
$\Gamma_s$. By (2), every $s\in Q$ lies in $Q^+\cup Q^-$; by (1) applied
to $s'=s$, no tie lies in both, and clearly no other parameter does.
By (i), $s_0\in Q^-$ and $s_1\in Q^+$. We show that $Q^\epsilon$ is
relatively open in $Q$. Since $Q$ is connected, this is a
contradiction.

Let $s\in Q^\epsilon$. If $f_s(x)$ has sign $\epsilon$, so does
$f_{s'}(x)$ for $s'$ near $s$. Let $s$ be a tie, and choose $p\in
\Gamma_s$ at which $f_s$ has sign $\epsilon$. For $s'\in Q_s\cap Q$
close enough to $s$, $f_{s'}(p)$ also has sign $\epsilon$; by (1) for
$s'$, $f_{s'}$ then has weak sign $\epsilon$ on all of $\Gamma_s$. If
$f_{s'}(x)\ne0$, its sign is therefore $\epsilon$, since $x\in\Gamma_s$.
If $f_{s'}(x)=0$, then $s'$ is a tie with $c(s')=c(s)$ (as $x\in
K_{s'}\cap N_s$), so $i(s')=i(s)$ and $h_{s'}$ is an arc in the same
circle $K_{t_i}$. As $h_{s'}$ is continuous at $1/2$ and
$h_{s'}(1/2)=x\in O_s$, there is $\eta>0$ such that
$h_{s'}(\theta)\in K_{t_i}\cap O_s=h_s((0,1))\subset\Gamma_s$ for
$|\theta-\frac12|\le\eta$. By (2) for $s'$, $f_{s'}$ is nonzero at
some such point $h_{s'}(\theta)\in\Gamma_s$, where its sign is
therefore $\epsilon$. So $s'\in Q^\epsilon$ in both cases.

This proves that the nonzero wall classes at $x$ all coincide. By (i)
and the intermediate value theorem on the connected set $Q$ there is
$s\in Q$ with $x\in K_s$, and $e_D(s,x)\ne0$ by (ii); so $x$ has
exactly one nonzero wall class, which we call $c(x)$.

\emph{Local constancy in $x$.} Suppose local constancy fails at
$x\in\Omega'$. Choose $x_j\to x$ in $\Omega'$ with $c(x_j)\ne c(x)$
for every $j$. Choose $s_j\in Q$ with $x_j\in K_{s_j}$. By compactness
a subsequence $s_{j_\ell}$ converges to $s\in Q$, so $x\in K_s$.
Local constancy on $\mathcal Z$ gives
\[
 c(x_{j_\ell})=e_D(s_{j_\ell},x_{j_\ell})=e_D(s,x)=c(x)
 \quad\text{for all sufficiently large }\ell,
\]
a contradiction. Thus $c$ is locally constant and hence constant
on the connected set $\Omega'$. Its nonzero value has the two stated
properties by uniqueness at each point.
\end{proof}

\begin{corollary}[Coherent classes on the sweep region]\label{cor:coherent}
Let $(U,\Omega,v,\gamma)$ be a sweep. For every region $D\subset\Omega$
there is a nonzero $c_D\in H^2_c(D)$ such that every wall class
$e_D(t,x)$, $t\in T$, $x\in K_t\cap D$, is $0$ or $c_D$, and
$e_D(s,x)=c_D$ for $s\in Q$. If $D'\subset D\subset\Omega$ are regions,
then $\ext_{D'\to D}(c_{D'})=c_D$.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{prop:coherent} with $\Omega'=D$ and
$Q=\gamma([0,1])$: (i) is \eqref{eq:bracket}, and (ii) holds because
$e_D(s,y)$ extends to $e_U(s,y)=v\ne0$ (Lemma~\ref{lem:wallbasic}(a)).
For the last assertion choose $x\in D'$ and $s\in Q$ with $x\in K_s$;
then $\ext(c_{D'})=\ext(e_{D'}(s,x))=e_D(s,x)=c_D$.
\end{proof}

\section{Proof of Theorem~\ref{thm:B}}\label{sec:B}

Fix a sweep $(U,\Omega,v,\gamma)$ (Proposition~\ref{prop:sweep}), put
$Q=\gamma([0,1])$, and let $c_D$, $D\subset\Omega$, be the classes of
Corollary~\ref{cor:coherent}.

\subsection{Normalization by the sweeping path}\label{sec:normalize}

For $s\in T$ and $w\in\Hh^1(X)$ with $w|_{K_s}=0$, Mayer--Vietoris for
$X=A_s\cup B_s$ gives an exact sequence
\[
 \Hh^0(A_s)\oplus\Hh^0(B_s)\to\Hh^0(K_s)\to\Hh^1(X)\to
 \Hh^1(A_s)\oplus\Hh^1(B_s)\to\Hh^1(K_s).
\]
The first map is onto, because $\Hh^0(K_s)=\F$ consists of the
constants (Lemma~\ref{lem:circle}(b)), which extend to $A_s$. Hence
restriction $\Hh^1(X)\to\Hh^1(A_s)\oplus\Hh^1(B_s)$ is injective (for
every $s\in T$, whatever $w$), and
since $(w|_{A_s},0)$ maps to $w|_{K_s}=0$, there is a unique
$\Pi_sw\in\Hh^1(X)$ with
\begin{equation}\label{eq:split}
 (\Pi_sw)|_{A_s}=w|_{A_s},\qquad (\Pi_sw)|_{B_s}=0 .
\end{equation}

\begin{lemma}[Local constancy of the splitting]\label{lem:splitconst}
Let $w\in\Hh^1(X)$ and let $S\subset T$ be a set such that $w|_{K_s}=0$
for all $s\in S$. Then $s\mapsto\Pi_sw$ is locally constant on $S$.
\end{lemma}

\begin{proof}
Let $s\in S$ and $\pi=\Pi_sw$. By tautness (Lemma~\ref{lem:taut}),
$w-\pi$ vanishes on a closed neighborhood $N_A$ of $A_s$, and $\pi$
vanishes on a closed neighborhood $N_B$ of $B_s$. For $s'\in S$ near
$s$, upper semicontinuity gives $A_{s'}\subset N_A$ and $B_{s'}\subset
N_B$, so $\pi$ satisfies \eqref{eq:split} at $s'$ and $\Pi_{s'}w=\pi$
by uniqueness.
\end{proof}

\begin{lemma}[Normalization]\label{lem:norm}
Restriction $\Hh^1(X)\to\Hh^1(X\setminus\Omega)$ is injective.
\end{lemma}

\begin{proof}
Let $w|_{X\setminus\Omega}=0$. By \eqref{eq:bracket}, the walls
$K_{\gamma(0)}$ and $K_{\gamma(1)}$ miss $\Omega$, so $w$ vanishes on
them. The path $\gamma$ lies in a detecting rectangle, so
$s\mapsto w|_{K_s}$ is locally constant on $Q$ by
Lemma~\ref{lem:detect}(b) (with the detector $(X,w)$), hence constant:
$w|_{K_s}=0$ for all $s\in Q$. By Lemma~\ref{lem:splitconst},
$\Pi_sw$ is constant on the connected set $Q$. At $s=\gamma(0)$ the
side $B_s$ misses $\Omega$, so $w|_{B_s}=0$ and $\Pi_sw=w$; at
$s=\gamma(1)$ the side $A_s$ misses $\Omega$, so $\Pi_sw=0$. Hence
$w=0$.
\end{proof}

\subsection{Lifts and the index}
\emph{From now until the end of this section assume, to reach a
contradiction, that $\Hh^2(X)=0$.} For open $D$, the exact sequence of
the pair $(X,X\setminus D)$,
\[
 \Hh^1(X)\to\Hh^1(X\setminus D)\xrightarrow{\ \delta_D\ }H^2_c(D)\to
 \Hh^2(X)=0,
\]
shows that $\delta_D$ is onto.

\begin{lemma}[Normalized lifts]\label{lem:lifts}
There are classes $u_D\in\Hh^1(X\setminus D)$, for the regions
$D\subset\Omega$, with $\delta_D(u_D)=c_D$ and
$u_{D'}|_{X\setminus D}=u_D$ whenever $D'\subset D\subset\Omega$ are
regions.
\end{lemma}

\begin{proof}
Fix $u_\Omega\in\Hh^1(X\setminus\Omega)$ with
$\delta_\Omega(u_\Omega)=c_\Omega$. We show that for every region
$D\subset\Omega$ there is a unique $u_D\in\Hh^1(X\setminus D)$ with
$\delta_D(u_D)=c_D$ and $u_D|_{X\setminus\Omega}=u_\Omega$; these
classes have the required compatibility.
Let $u$ be any lift of $c_D$. By naturality of the pair sequence for
$(X,X\setminus\Omega)\subset(X,X\setminus D)$,
$\delta_\Omega(u|_{X\setminus\Omega})=\ext_{D\to\Omega}(c_D)=c_\Omega$
(Corollary~\ref{cor:coherent}). So $u|_{X\setminus\Omega}-u_\Omega$ lies
in the kernel of $\delta_\Omega$, which is the image of $\Hh^1(X)$: it
equals $g|_{X\setminus\Omega}$ for some $g\in\Hh^1(X)$. Then
$u_D=u-g|_{X\setminus D}$ is a lift with the required restriction. If
$u_D,u'_D$ are two such lifts, their difference is
$g'|_{X\setminus D}$ for some $g'\in\Hh^1(X)$ with
$g'|_{X\setminus\Omega}=0$, so $g'=0$ by Lemma~\ref{lem:norm}. For the
last assertion, $u_{D'}|_{X\setminus D}$ is a lift of
$\ext_{D'\to D}(c_{D'})=c_D$ with restriction $u_\Omega$ to
$X\setminus\Omega$, so it equals $u_D$ by uniqueness.
\end{proof}

\begin{definition}\label{def:index}
Let $L$ be a wall and $z\in\Omega\setminus L$. Choose a region $D$ with
$z\in D\subset\Omega\setminus L$ and put
\[
  I_L(z)=u_D|_L\in\Hh^1(L)=\F .
\]
\end{definition}

For definiteness one may take for $D$ the component of $\Omega\setminus
L$ containing $z$. The index is well defined: if $D_1,D_2$ are two such
regions, choose a
region $D_3\ni z$ in $D_1\cap D_2$; then $u_{D_i}|_L=(u_{D_3}|_{X
\setminus D_i})|_L=u_{D_3}|_L$ by Lemma~\ref{lem:lifts}. It depends only
on the wall $L$, not on the order of the sites of a comparison defining
it, and it is constant on every region contained in $\Omega\setminus L$.

\begin{lemma}[Openness of the index]\label{lem:indexopen}
Let $\mathcal O_1=\{(s,z)\in T\times\Omega: z\notin K_s\}$ and
$\mathcal O_2=\{(s,z,w)\in T\times\Omega\times\Omega:z,w\notin K_s\}$.
\begin{enumerate}[leftmargin=2em,label=\textup{(\alph*)}]
\item The sets $\{I_{K_s}(z)=0\}\subset\mathcal O_1$ and
$\{I_{K_s}(z)+I_{K_s}(w)=0\}\subset\mathcal O_2$ are open.
\item If $R$ is a detecting rectangle, then the function
$(s,z)\mapsto I_{K_s}(z)$ on $\mathcal O_1\cap(R\times\Omega)$ is
locally constant.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $(s,z)\in\mathcal O_1$ with $I_{K_s}(z)=0$. Choose a region
$D\ni z$ with $\cl D\subset\Omega\setminus K_s$, so that $u_D|_{K_s}=0$.
By tautness $u_D$ vanishes on $(X\setminus D)\cap N_\epsilon(K_s)$ for
some $\epsilon>0$, and shrinking $\epsilon$ we may assume
$N_\epsilon(K_s)\cap\cl D=\varnothing$. By upper semicontinuity, for
$s'$ near $s$ the wall $K_{s'}$ lies in the open $\epsilon$-neighborhood
of $K_s$; then $K_{s'}\cap D=\varnothing$ and $u_D|_{K_{s'}}=0$, so
$I_{K_{s'}}(z')=0$ for all $z'\in D$. For the sum, choose regions
$D_z\ni z$ and $D_w\ni w$ with closures in $\Omega\setminus K_s$, put
$Y=X\setminus(D_z\cup D_w)$, and apply the same argument to the class
$u_{D_z}|_Y+u_{D_w}|_Y$: for $s'$ near $s$, $z'\in D_z$ and $w'\in D_w$,
its restriction to $K_{s'}$ is $I_{K_{s'}}(z')+I_{K_{s'}}(w')$.

(b) Let $R\subset\Det(M,\xi)$ and let $(s,z)\in\mathcal O_1$ with $s\in
R$. With $D$ as in (a), the compact set $M\cap(X\setminus D)$ contains
$K_{s'}$ in its interior for $s'$ near $s$. Since $\xi|_{K_{s'}}$ is the
nonzero element, $I_{K_{s'}}(z')=1$ if and only if
$(u_D+\xi)|_{K_{s'}}=0$, where both classes are restricted to
$M\cap(X\setminus D)$. By Lemma~\ref{lem:detect}(a), applied to the
detector $(M\cap(X\setminus D),(u_D+\xi)|_{M\cap(X\setminus D)})$, whose
domain contains $s$ because $\Int(M\cap(X\setminus D))=\Int M\setminus\cl
D\supset K_s$, the value $1$ is also open.
\end{proof}

\subsection{The local index identity}
We need one more consequence of the description of the Mayer--Vietoris
boundary in~\ref{c:mv}.

\begin{lemma}[Boundary lemma]\label{lem:boundary}
Let $Y^-,Y^+,P\subset X$ be compact with $P\subset Y=Y^-\cup Y^+$, put
$Y^0=Y^-\cap Y^+$, and let $V\subset X$ be open with $V\cap
Y^-=\varnothing$ and $V\cap P=\varnothing$. Put $Y^+_V=Y^+\setminus V$,
a compact set with $Y^0\cup(P\cap Y^+)\subset Y^+_V$. For
$\vartheta\in\Hh^i(Y^+_V,P\cap Y^+)$,
\[
  \Delta\big(\vartheta|_{(Y^0,P\cap Y^0)}\big)=j\big(\delta_{Y^+_V}(\vartheta)\big),
\]
where $\Delta$ is the boundary of~\ref{c:mv} for $(Y;Y^-,Y^+;P)$,
$\delta_{Y^+_V}:\Hh^i(Y^+_V,P\cap Y^+)\to\Hh^{i+1}(Y^+,Y^+_V)$ is the
boundary of the triple $(Y^+,Y^+_V,P\cap Y^+)$, and $j$ is the inverse
of the excision $\Hh^{i+1}(Y,Y^-\cup Y^+_V)\to\Hh^{i+1}(Y^+,Y^+_V)$
followed by restriction to $\Hh^{i+1}(Y,P)$. In terms of supports, when
$V\subset Y^+$, $\Hh^{i+1}(Y^+,Y^+_V)=H^{i+1}_c(V)$ and $j=\ext_{V\to
Y\setminus P}$.
\end{lemma}

\begin{proof}
Put $P^+=P\cap Y^+$, $P^0=P\cap Y^0$ and $T=Y^0\cup P^+$.
Write $e_0,e_1,e_2$ for the following restriction isomorphisms
from~\ref{c:exc}:
\begin{align*}
 e_0&:\Hh^i(T,P^+)\longrightarrow\Hh^i(Y^0,P^0),\\
 e_1&:\Hh^{i+1}(Y,Y^-\cup Y^+_V)\longrightarrow\Hh^{i+1}(Y^+,Y^+_V),\\
 e_2&:\Hh^{i+1}(Y,Y^-\cup P)\longrightarrow\Hh^{i+1}(Y^+,T).
\end{align*}
The intersections with $Y^+$ in the last two lines are $Y^+_V$
and $T$, respectively. By~\ref{c:mv}, the first step in computing
$\Delta$ is to apply $e_0^{-1}$. Applied to
$\vartheta|_{(Y^0,P^0)}$, it gives $\vartheta|_{(T,P^+)}$.
Since $T\subseteq Y^+_V$, naturality of the triple boundary gives
\[
 \delta_T\big(\vartheta|_{(T,P^+)}\big)
      =r\big(\delta_{Y^+_V}(\vartheta)\big),
\]
where $r$ restricts from $(Y^+,Y^+_V)$ to $(Y^+,T)$.
Let $r'$ restrict from $(Y,Y^-\cup Y^+_V)$ to $(Y,Y^-\cup P)$.
By~\ref{c:fun}, $e_2r'=re_1$, hence $e_2^{-1}r=r'e_1^{-1}$.
Applying this identity to $\delta_{Y^+_V}(\vartheta)$ and restricting
to $(Y,P)$ proves the formula in degree $i+1$.
\end{proof}

\begin{lemma}[Local index identity]\label{lem:index}
Let $D\subset\Omega$ be a region, $t\in T$, $L=K_t$ and $x\in L\cap D$,
and write $e_D(t,x)=m\,c_D$ with $m\in\F$. There is a region
$D_0\subset D$ containing $x$ such that
\begin{equation}\label{eq:index}
  \sigma_t(z)+\sigma_t(w)=m\big(I_L(z)+I_L(w)\big)
  \qquad\text{for all } z,w\in D_0\setminus L.
\end{equation}
\end{lemma}

\begin{proof}
Let $C$ be the component of $L\cap D$ containing $x$. It is open in
$L$, so $C=L\cap O$ for an open $O$; let $D_0$ be the component of
$D\cap O$ containing $x$. Then $L\cap D_0\subset C$. Let $z,w\in
D_0\setminus L$ (not necessarily distinct). Let $V_z$ be the component
of $D_0\cap\{y:f_t(y)f_t(z)>0\}$ containing $z$, a region in
$D_0\setminus L$ on which $f_t$ has the sign of $f_t(z)$, and define
$V_w$ likewise. Put $\Theta=X\setminus(V_z\cup V_w)$, a compact set
containing $X\setminus D_0$ and $L$.

\emph{A class $\mathfrak b$.} Consider
\[
  \bar{\mathfrak b}=u_{V_z}|_\Theta+u_{V_w}|_\Theta\in\Hh^1(\Theta).
\]
By Lemma~\ref{lem:lifts}, both terms restrict to $u_{D_0}$ on
$X\setminus D_0$, so $\bar{\mathfrak b}$ vanishes there, and by the
exact sequence of the pair $(\Theta,X\setminus D_0)$ it is the image of
a class $\mathfrak b\in\Hh^1(\Theta,X\setminus D_0)$. Since $V_z$ and
$V_w$ are regions about $z$ and $w$ in $\Omega\setminus L$,
\begin{equation}\label{eq:babs}
  \bar{\mathfrak b}|_L=I_L(z)+I_L(w).
\end{equation}

\emph{The boundary of $\mathfrak b$.} Let $\delta:\Hh^1(\Theta,X\setminus
D_0)\to\Hh^2(X,\Theta)$ be the boundary of the triple
$(X,\Theta,X\setminus D_0)$. By naturality of triple boundaries
(\ref{c:les}) for $(X,\Theta,\varnothing)\subset(X,\Theta,X\setminus
D_0)$ and for $(X,\Theta,\varnothing)\subset(X,X\setminus V,\varnothing)$,
$V\in\{V_z,V_w\}$,
\begin{equation}\label{eq:deltab}
  \delta(\mathfrak b)=\delta_\Theta(\bar{\mathfrak b})
  =c_{V_z}|_{(X,\Theta)}+c_{V_w}|_{(X,\Theta)},
\end{equation}
where $\delta_\Theta$ is the boundary of $(X,\Theta,\varnothing)$ and
$c_V\in\Hh^2(X,X\setminus V)$ is restricted to $(X,\Theta)$; here we
used $\delta_{V}(u_V)=c_V$.

\emph{First computation.} The restriction $\mathfrak b|_L\in\Hh^1(L,L\setminus
D_0)=H^1_c(L\cap D_0)$ extends to $H^1_c(L\cap D)$ through
$H^1_c(C)=\F\,\omega_C$, because $L\cap D_0\subset C$. Forgetting
supports maps $H^1_c(C)$ isomorphically onto $\Hh^1(L)$
(Lemma~\ref{lem:circle}(c)) and sends the image of $\mathfrak b|_L$ to
$\bar{\mathfrak b}|_L$. Hence $\ext(\mathfrak b|_L)=(I_L(z)+I_L(w))\,\omega_C$
by \eqref{eq:babs}, and
\[
  \Delta^D_t(\ext(\mathfrak b|_L))=(I_L(z)+I_L(w))\,e_D(t,x)
  =m\,(I_L(z)+I_L(w))\,c_D .
\]

\emph{Second computation.} Let $V^+=(V_z\cup V_w)\cap\{f_t>0\}$, an
open set missing $A_t$ and $P=X\setminus D_0$, and put
$B_t^V=B_t\setminus V^+$. Since $f_t\ne0$ on $V_z\cup V_w$, we have
$B_t^V\subset\Theta$. Apply the boundary lemma~\ref{lem:boundary} with
$Y^-=A_t$, $Y^+=B_t$, $P$, $V=V^+$ and
$\vartheta=\mathfrak b|_{(B_t^V,P\cap B_t)}$. By
Lemma~\ref{lem:supports}, the boundary of~\ref{c:mv} for this triad is
$\Delta^{D_0}_t$, and $\vartheta|_{(K_t,P\cap K_t)}=\mathfrak b|_L$. So
$\Delta^{D_0}_t(\mathfrak b|_L)=j(\delta_{B_t^V}(\vartheta))$. By
naturality of triple boundaries for $(B_t,B_t^V,P\cap B_t)\subset
(X,\Theta,P)$ and by~\eqref{eq:deltab},
\[
  \delta_{B_t^V}(\vartheta)=\delta(\mathfrak b)|_{(B_t,B_t^V)}
  =\sum_{V\in\{V_z,V_w\}}c_V|_{(B_t,B_t^V)} ,
\]
the sum having two terms (counted with multiplicity if $V_z=V_w$). We
compute $j$ of each term. If $f_t<0$ on $V$, then $V\cap
B_t=\varnothing$, so $c_V|_{(B_t,B_t^V)}$ factors through
$\Hh^2(B_t,B_t)=0$. If $f_t>0$ on $V$, then $V\subset V^+$, so
$A_t\cup B_t^V\subset X\setminus V$ and $c_V|_{(B_t,B_t^V)}$ is the
image under the excision of $c_V|_{(X,A_t\cup B_t^V)}$; hence $j$ of
it is $c_V|_{(X,P)}=\ext_{V\to D_0}(c_V)=c_{D_0}$
(Corollary~\ref{cor:coherent}). Thus
$\Delta^{D_0}_t(\mathfrak b|_L)=(\sigma_t(z)+\sigma_t(w))\,c_{D_0}$,
and extending from $D_0$ to $D$ (naturality,
Lemma~\ref{lem:supports}(b), and Corollary~\ref{cor:coherent}),
\[
  \Delta^D_t(\ext(\mathfrak b|_L))=(\sigma_t(z)+\sigma_t(w))\,c_D .
\]
Comparing the two computations and using $c_D\ne0$ gives
\eqref{eq:index}.
\end{proof}

\subsection{Where the index can disagree with the sign}\label{sec:exceptional}
Let $\Basis_\Omega=\{W\in\Basis:W\subset\Omega\}$. Call $t\in T$
\emph{good} if $t\in G_0$ and for every $W\in\Basis_\Omega$ and each
relation $\diamond\in\{\le,\ge\}$: if $f_t\diamond0$ on $W$, then
$f_s\diamond0$ on $W$ for all $s$ in a neighborhood of $t$. For fixed
$W$ and $\diamond$ the set of $s\in T$ with $f_s\diamond0$ on $W$ is
closed, and $t$ has the stated property exactly when $t$ is not in its
boundary, a closed set with empty interior. Removing these countably
many boundaries from $G_0$ leaves a dense $G_\delta$ set; so good
parameters are dense in $T$.

Fix a good $t=(a,b)$ and put $L=K_t$. The function
$\phi=I_L+\sigma_t$ is locally constant on $\Omega\setminus L$. Let
$\mathcal J\subset\Omega$ be the set of points $x$ such that $\phi$ takes both
values on $(N\cap\Omega)\setminus L$ for every neighborhood $N$ of $x$. Then
$\mathcal J\subset L$, $\mathcal J$ is relatively closed in $\Omega$, and $\phi$ extends
to a locally constant function on $\Omega\setminus \mathcal J$, still denoted
$\phi$: at $x\in(L\cap\Omega)\setminus \mathcal J$ give it the constant value it
has on $(N\cap\Omega)\setminus L$ for a small neighborhood $N$, which is
nonempty because $L$ has no interior (Lemma~\ref{lem:basic}(b)).

\begin{lemma}[Grid lemma]\label{lem:grid}
$\mathcal J\subset\Lambda_a$. In particular $d(a,\cdot)$ is injective on $\mathcal J$.
\end{lemma}

\begin{proof}
Let $x\in \mathcal J$. Let $D\subset\Omega$ be a region containing $x$, write
$e_D(t,x)=m\,c_D$, and let $D_0$ be as in Lemma~\ref{lem:index}. If
$m=1$, then \eqref{eq:index} says that $\phi(z)=\phi(w)$ for all
$z,w\in D_0\setminus L$, so $x\notin \mathcal J$. Hence $m=0$, and
\eqref{eq:index} says that $\sigma_t$ is constant on $D_0\setminus L$:
$f_t$ has one weak sign on $D_0$, say $f_t\ge0$. Choose
$W\in\Basis_\Omega$ with $x\in W\subset D_0$. Since $x\in \mathcal J$ and
$\sigma_t$ is constant on $W\setminus L$, the index $I_L$ takes both
values on $W'\setminus L$ for every neighborhood $W'\subset W$ of $x$.

Since $t$ is good, $f_s\ge0$ on $W$ for all $s$ in a rectangle
$R'=R_1\times R_2\ni t$ whose factors are regions, and we may take
$R'$ inside a detecting rectangle.

\emph{Dense observers.} Let $Y_*$ be the set of $y\in X$ such that
$d(y,\cdot)$ is constant on no nonempty open set. For $O\in\Basis$ and
distinct $p,p'\in O$, the closed set of $y$ with $d(y,\cdot)$ constant
on $O$ is contained in $K(p,p')$, which has empty interior; by Input~\ref{in:baire},
$Y_*$ is dense.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw (0,0) rectangle (4,3);
\node[below] at (2,0) {$R_1$}; \node[left] at (0,1.5) {$R_2$};
\fill[rust!25] (1.0,0.95) rectangle (2.9,2.15);
\draw[rust] (1.0,0.95) rectangle (2.9,2.15);
\node[rust] at (1.95,1.55) {$M_1\times M_2$};
\draw[navy,thick] (0.5,0)--(0.5,3);
\draw[navy,thick] (0,2.6)--(4,2.6);
\draw[navy,thick] (3.4,0)--(3.4,3);
\fill (0.5,0.6) circle (1.6pt) node[right] {$t$};
\fill (3.4,1.5) circle (1.6pt) node[right] {$s_0$};
\draw[teal,thick,->] (0.5,0.6)--(0.5,2.6)--(3.4,2.6)--(3.4,1.6);
\end{tikzpicture}
\caption{The grid lemma for $y\in Y_*\cap W$. The tie set is
empty or a product $M_1\times M_2$ with $M_i\ne R_i$. Its
complement is covered by full vertical and horizontal fibers.
Both families are nonempty, and every vertical fiber in the cover
meets every horizontal one. Thus the complement is connected.
For $t,s_0$ in it the index has the same value. The drawing is schematic.}
\label{fig:grid}
\end{figure}

\emph{Ties form a product.} Let $y\in Y_*\cap W$. If $s=(a',b')\in R'$
satisfies $f_s(y)=0$, then, since $d(y,a'')\ge d(y,b'')$ for all
$a''\in R_1$, $b''\in R_2$, we get $\inf_{R_1}d(y,\cdot)=d(y,a')=
d(y,b')=\sup_{R_2}d(y,\cdot)$. Hence the set of such $s$ is empty or
equal to $M_1\times M_2$, where $M_i\subset R_i$ is the set where
$d(y,\cdot)$ equals this common value; $M_i\ne R_i$ because $y\in Y_*$.
In the empty case take $M_1=M_2=\varnothing$.
The complement $R'\setminus(M_1\times M_2)$ is the union of the sets
$\{a''\}\times R_2$ with $a''\notin M_1$ and $R_1\times\{b''\}$ with
$b''\notin M_2$; each is connected, and each set of the first kind
meets each set of the second kind, so the complement is connected. By
Lemma~\ref{lem:indexopen}(b), $s\mapsto I_{K_s}(y)$ is constant on it.

\emph{Every wall of $R'$ contains $x$.} Suppose $x\notin K_{s_0}$ for
some $s_0\in R'$. Let $D'\subset W$ be a region about $x$ missing
$K_{s_0}$; then $I_{K_{s_0}}$ is constant on $D'$. The sets
$\{I_L=0\}$ and $\{I_L=1\}$ in $D'\setminus L$ are open and both
nonempty, so by density we can choose $y_0,y_1\in Y_*$ with
$I_L(y_i)=i$. For each $i$, the parameters $t$ and $s_0$ lie in the
connected set $R'\setminus(M_1\times M_2)$ attached to $y_i$ (neither
wall contains $y_i$), so $I_{K_{s_0}}(y_i)=I_L(y_i)=i$, contradicting
constancy of $I_{K_{s_0}}$ on $D'$. Hence $d(x,a'')=d(x,b'')$ for all
$(a'',b'')\in R'$; taking $b''=b$ shows that $d(x,\cdot)$ is constant
on the neighborhood $R_1$ of $a$, so $x\in\Lambda_a$.
\end{proof}

\subsection{Exchange}
Fix $o\in\Omega$ and $\rho>0$ with $\cl B(o,2\rho)\subset\Omega$, and
a region $V$ with $o\in V\subset B(o,\rho/4)$.

\begin{lemma}\label{lem:exchange}
Let $t=(a,b)$ be good with $d(a,o)<\rho/4$. Then
\begin{equation}\label{eq:exchange}
  I_{K_t}(z)+I_{K_t}(w)=\sigma_t(z)+\sigma_t(w)\qquad\text{for all }
  z,w\in V\setminus K_t .
\end{equation}
\end{lemma}

\begin{proof}
Here $\mathcal J$ is the exceptional set of
Section~\ref{sec:exceptional} for this $t$. Let $O=\{y:d(a,y)<\rho\}$, $E=\mathcal J\cap\{d(a,\cdot)\le\rho\}$ and
$F=E\cap\{d(a,\cdot)=\rho\}$. Then $O\subset B(o,5\rho/4)\subset\Omega$
and $\{d(a,\cdot)\le\rho\}\subset\cl B(o,2\rho)$, so $E$ is compact (as
$\mathcal J$ is relatively closed in $\Omega$). By Lemma~\ref{lem:grid},
$d(a,\cdot)$ embeds $E$ in $\R$ and $F$ has at most one point. In the
exact sequence $\Hh^0(E)\to\Hh^0(F)\to\Hh^1(E,F)\to\Hh^1(E)=0$ the
first map is onto (trivially if $F=\varnothing$), so $H^1_c(\mathcal J\cap O)=\Hh^1(E,F)=0$. By
Lemma~\ref{lem:supports}(a) for the relatively closed set $\mathcal J\cap O$ of
$O$, the extension
\[
  H^2_c(O\setminus \mathcal J)\longrightarrow H^2_c(O)
\]
is injective.

We claim that $O'\setminus \mathcal J$ is connected for every component $O'$ of
$O$. Otherwise choose two distinct components $\Omega_1,\Omega_2$ of $O\setminus
\mathcal J$ inside $O'$. These are regions in $\Omega$ (components of open sets
are open by local connectedness), and so is $O'$. The elements
$\ext(c_{\Omega_1})$ and $\ext(c_{\Omega_2})$ of $H^2_c(O\setminus
\mathcal J)$ are distinct. To see this, put $P=X\setminus(O\setminus\mathcal J)$
and $Y=P\cup\Omega_1$, which is compact because $\Omega_1$ is
relatively clopen in $O\setminus\mathcal J$. Restriction from
$\Hh^2(X,P)=H^2_c(O\setminus\mathcal J)$ to $\Hh^2(Y,P)$ is the
restriction $\res_{\Omega_1}$ to the relatively closed set $\Omega_1$.
It sends $\ext(c_{\Omega_1})$, the restriction of
$c_{\Omega_1}\in\Hh^2(X,X\setminus\Omega_1)$ to $(X,P)$, to the image
of $c_{\Omega_1}$ under the excision $\Hh^2(X,X\setminus\Omega_1)\to
\Hh^2(Y,P)$ (note $Y\cap(X\setminus\Omega_1)=P$), which is nonzero.
It sends $\ext(c_{\Omega_2})$ to zero, because $Y\subset
X\setminus\Omega_2$, so this restriction factors through
$\Hh^2(Y,Y)=0$. Their extensions to $H^2_c(O)$ both equal
$\ext(c_{O'})$ by Corollary~\ref{cor:coherent}. This contradicts
injectivity.

The region $V$ lies in $O$ (as $d(a,y)<\rho/2$ for $y\in V$), hence in
one component $O'$. The locally constant function $\phi$ on $\Omega
\setminus \mathcal J$ is constant on the connected set $O'\setminus \mathcal J\supset
V\setminus \mathcal J\supset V\setminus K_t$. This is \eqref{eq:exchange}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Let $z\ne w$ in $V$. Good parameters are dense, so there are good
$t_k=(a_k,b_k)\to(z,w)$, and we may assume $d(a_k,o)<\rho/4$. Since
$f_{t_k}(z)\to-d(z,w)<0$ and $f_{t_k}(w)\to d(z,w)>0$, for large $k$
the observers $z,w$ are off $K_{t_k}$ with $\sigma_{t_k}(z)=0$,
$\sigma_{t_k}(w)=1$, so $I_{K_{t_k}}(z)+I_{K_{t_k}}(w)=1$ by
\eqref{eq:exchange}. Since $z,w\notin K(z,w)$ and vanishing of the sum
is open (Lemma~\ref{lem:indexopen}(a)), the sum cannot vanish at
$(z,w)$:
\begin{equation}\label{eq:sumone}
  I_{K(z,w)}(z)+I_{K(z,w)}(w)=1\qquad(z\ne w\in V).
\end{equation}
Let $g(z,w)=I_{K(z,w)}(z)$ on the set of ordered pairs of distinct
points of $V$. Its zero set is open by Lemma~\ref{lem:indexopen}(a),
and by \eqref{eq:sumone} its one set is the zero set of
$(z,w)\mapsto I_{K(z,w)}(w)$, which is open for the same reason; so $g$
is locally constant. Since $K(w,z)=K(z,w)$, \eqref{eq:sumone} gives
$g(w,z)=1+g(z,w)$.

By Lemma~\ref{lem:basic}(c), $V$ contains a triod with center $q_0$ and
endpoints $q_1,q_2,q_3$. Move the first point from $q_1$ to $q_3$
through $q_0$ while the second rests at $q_2$; then the second from $q_2$
to $q_1$ while the first rests at $q_3$; then the first from $q_3$ to
$q_2$ while the second rests at $q_1$. This is a path of ordered pairs
of distinct points from $(q_1,q_2)$ to $(q_2,q_1)$, along which $g$ is
constant. Hence $g(q_2,q_1)=g(q_1,q_2)$, contradicting
$g(q_2,q_1)=1+g(q_1,q_2)$. Therefore $\Hh^2(X)\ne0$.
\end{proof}

\section{Separation and the classical proof of Theorem~\ref{thm:A}}\label{sec:A}

In this section $X$ satisfies \eqref{C} and, by Theorem~\ref{thm:B},
$\Hh^2(X)\ne0$.

\begin{lemma}\label{lem:after}
\begin{enumerate}[leftmargin=2em,label=\textup{(\alph*)}]
\item For every $t\in T$ the boundary $\Delta^X_t:\Hh^1(K_t)\to\Hh^2(X)$
is an isomorphism; thus $\Hh^2(X)=\F$, and every wall class $e_X(t,x)$
is the nonzero element of $\Hh^2(X)$.
\item Every wall class $e_D(t,x)$, for $D$ open and $x\in K_t\cap D$,
is nonzero.
\item $\Hh^1(X)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In the Mayer--Vietoris sequence $\Hh^1(K_t)\to\Hh^2(X)\to
\Hh^2(A_t)\oplus\Hh^2(B_t)$, the last group is zero by
Lemma~\ref{lem:carrier}(c), since $A_t$ misses $b$ and $B_t$ misses
$a$. So $\Delta^X_t$ is onto from $\Hh^1(K_t)=\F$ to the nonzero group
$\Hh^2(X)$. The trace of $K_t$ on $X$ is the whole circle, so
$e_X(t,x)=\Delta^X_t(\omega_{K_t})$ is the nonzero element.

(b) $\ext_{D\to X}(e_D(t,x))=e_X(t,x)\ne0$ by
Lemma~\ref{lem:wallbasic}(a).

(c) Let $w\in\Hh^1(X)$. By (a), the boundary $\Hh^1(K_t)\to\Hh^2(X)$
is injective, so by exactness the map
$\Hh^1(A_t)\oplus\Hh^1(B_t)\to\Hh^1(K_t)$ is zero and
$w|_{K_t}=(w|_{A_t})|_{K_t}=0$ for every $t\in T$. By
Lemma~\ref{lem:splitconst} with $S=T$, which is connected
(Lemma~\ref{lem:basic}(e)), there is one class $\pi\in\Hh^1(X)$ with
$\pi=\Pi_tw$ for every $t\in T$. Fix $t$. At $t$,
$\pi|_{A_t}=w|_{A_t}$ and $\pi|_{B_t}=0$. At $\tau t$, where
$A_{\tau t}=B_t$ and $B_{\tau t}=A_t$, $\pi|_{B_t}=w|_{B_t}$ and
$\pi|_{A_t}=0$. Hence $w|_{A_t}=0$ and $w|_{B_t}=0$, and $w=0$ by the
injectivity of $\Hh^1(X)\to\Hh^1(A_t)\oplus\Hh^1(B_t)$
(Section~\ref{sec:normalize}).
\end{proof}

\begin{lemma}[Global coherence]\label{lem:globalcoh}
For every region $D$ there is $c_D\in H^2_c(D)$ with $e_D(t,x)=c_D$
for all $t\in T$ and $x\in K_t\cap D$; it maps to the nonzero element
of $\Hh^2(X)$.
\end{lemma}

\begin{proof}
Every point $z\in X$ lies on some wall: choose $y\ne z$ and a path in
$T$ from $(z,y)$ to $(y,z)$ (Lemma~\ref{lem:basic}(e)); the function
$s\mapsto f_s(z)$ is negative at the start and positive at the end, so
it vanishes somewhere. For each $z$ fix such a parameter $s(z)$ with
$z\in K_{s(z)}$, and put $g(z)=e_D(s(z),z)$ for $z\in D$.

\emph{Local coherence.} Let $x\in D$. Choose $y\ne x$, a path $\gamma_x$
in $T$ from $t_0=(x,y)$ to $t_1=(y,x)$, and let $\Omega_x$ be the
component of $D\cap\{f_{t_0}<0<f_{t_1}\}$ containing $x$, a region.
Proposition~\ref{prop:coherent} applies to $D$, $Q=\gamma_x([0,1])$ and
$\Omega'=\Omega_x$: (i) holds by construction and (ii) by
Lemma~\ref{lem:after}(b). It gives a class $c_x$ with
$e_D(t,z)\in\{0,c_x\}$, hence $e_D(t,z)=c_x$ by
Lemma~\ref{lem:after}(b), for all $t\in T$ and $z\in K_t\cap\Omega_x$.
In particular $g=c_x$ on the neighborhood $\Omega_x$ of $x$.

So $g$ is locally constant on $D$, hence constant on the connected set
$D$; call its value $c_D$. For every $t\in T$ and $x\in K_t\cap D$ we
then have $e_D(t,x)=c_x=g(x)=c_D$. Finally
$\ext_{D\to X}(c_D)=e_X(t,x)$ by Lemma~\ref{lem:wallbasic}(a), which is
the nonzero element of $\Hh^2(X)$ by Lemma~\ref{lem:after}(a).
\end{proof}

\begin{lemma}[Generation]\label{lem:gen}
For every region $D\subset X$, $H^2_c(D)$ is spanned by the class $c_D$
of Lemma~\ref{lem:globalcoh}; in particular it is spanned by the wall
classes $e_D(t,x)$, $t\in T$, $x\in K_t\cap D$.
\end{lemma}

\begin{proof}
We work in the pair form. Put $P=X\setminus D$ and $c=c_D$, so that
$c,\kappa\in H^2_c(D)=\Hh^2(X,P)$. For a compact $Z\supset P$, write
$\res_Z:\Hh^2(X,P)\to\Hh^2(Z,P)=H^2_c(Z\cap D)$ for the restriction.
For $t\in T$, restriction to the sides means restriction to
$\Hh^2(A_t,P\cap A_t)$ and $\Hh^2(B_t,P\cap B_t)$, written $|_{A_t}$ and
$|_{B_t}$. We use four facts.

\emph{(K) The kernel of the splitting is contained in $\F c$.} If $n\in
\Hh^2(X,P)$ and $n|_{A_t}=0=n|_{B_t}$, then by Mayer--Vietoris~\ref{c:mv}
for $(X;A_t,B_t;P)$, $n=\Delta^D_t(y)$ for some $y\in H^1_c(D\cap K_t)$,
and by Lemma~\ref{lem:wallbasic}(c) this is a sum of wall classes
$e_D(t,x)=c$. So $n\in\F c$. In fact the kernel is zero if
$D\cap K_t=\varnothing$. Otherwise it equals $\F c$, since one such
wall class belongs to the image of the boundary.

\emph{(S) $c$ lies on one side of every wall.} For every $t\in T$,
$c|_{A_t}=0$ or $c|_{B_t}=0$. Indeed, $D\not\subset K_t$ since walls
have no interior (Lemma~\ref{lem:basic}(b)); choose $p\in D\setminus
K_t$, say with $f_t(p)>0$, and let $N$ be the component of
$D\cap\{f_t>0\}$ containing $p$. Choose $s$ with $p\in K_s$. Then
$c=e_D(s,p)=\ext_{N\to D}(e_N(s,p))$ (Lemma~\ref{lem:wallbasic}(a)),
which is the restriction of a class of $\Hh^2(X,X\setminus N)$; since
$A_t\subset X\setminus N$, its restriction to $A_t$ factors through
$\Hh^2(A_t,A_t)=0$. The case $f_t(p)<0$ gives $c|_{B_t}=0$.

\emph{(Sp) Splitting.} For every compact $Q$ and $t\in T$, restriction
$\Hh^2(X,Q)\to\Hh^2(A_t,Q\cap A_t)\oplus\Hh^2(B_t,Q\cap B_t)$ is onto:
by~\ref{c:mv} for $(X;A_t,B_t;Q)$ the next term is
$\Hh^2(K_t,Q\cap K_t)=0$ (Lemma~\ref{lem:circle}(a)).

\emph{(L) Localization.} Let $t\in T$, $\{A',B'\}=\{A_t,B_t\}$, let
$Z\supset P$ be compact and $x\in\Hh^2(X,P)$ with $\res_{Z\cap(A'\cup
P)}(x)=0$. Then there is $x'\in\Hh^2(X,P)$ with $\res_Z(x')=0$,
$x'|_{A'}=x|_{A'}$ and $x'|_{B'}=0$. Indeed, by the sequence of the
triple $(X,Z\cap(A'\cup P),P)$, $x$ is the restriction of some
$\alpha\in\Hh^2(X,Z\cap(A'\cup P))$. By
Lemma~\ref{lem:supports}(d) in the pair form, with
$\Hh^3(X,Z\cup A'\cup P)=0$ (Lemma~\ref{lem:carrier}(b)),
$\alpha=\beta_1|+\beta_2|$ with $\beta_1\in\Hh^2(X,Z)$ and
$\beta_2\in\Hh^2(X,A'\cup P)$. By (Sp) relative to $Z$ there is
$\eta\in\Hh^2(X,Z)$ with $\eta|_{A'}=\beta_1|_{A'}$ and
$\eta|_{B'}=0$. Put $x'=\eta|_{(X,P)}$. Then $\res_Z(x')$ factors through
$\Hh^2(Z,Z)=0$, $x'|_{B'}=0$, and $x'|_{A'}=\beta_1|_{A'}=x|_{A'}$
because $\beta_2|_{A'}$ factors through $\Hh^2(A',A')=0$.

Now suppose that some $\kappa\in\Hh^2(X,P)$ is not in $\F c$. Call a
compact $Z\supset P$ \emph{bad} if
$\kappa\notin\F c+\ker\res_Z$. The set $X$ is bad, since $\res_X$ is the
identity.

\emph{Step: if $Z$ is bad and $t\in T$, then $Z\cap(A_t\cup P)$ or
$Z\cap(B_t\cup P)$ is bad.} Suppose neither is bad: $\kappa=m_1c+x_1$
with $\res_{Z\cap(A_t\cup P)}(x_1)=0$ and $\kappa=m_2c+x_2$ with
$\res_{Z\cap(B_t\cup P)}(x_2)=0$, where $m_1,m_2\in\F$. By (L) there
are $x_1',x_2'$ vanishing on $Z$ with $x_1'|_{A_t}=x_1|_{A_t}$,
$x_1'|_{B_t}=0$, $x_2'|_{B_t}=x_2|_{B_t}$, $x_2'|_{A_t}=0$, and by (Sp)
there is $\kappa_A$ with $\kappa_A|_{A_t}=\kappa|_{A_t}$ and
$\kappa_A|_{B_t}=0$. Suppose $c|_{A_t}=0$ (the other case of (S) is
symmetric). Then $\kappa_A-x_1'$ restricts to
$\kappa|_{A_t}-x_1|_{A_t}=m_1c|_{A_t}=0$ on $A_t$ and to $0$ on $B_t$;
and $\kappa-\kappa_A-x_2'-m_2c$ restricts to $0$ on $A_t$ and to
$\kappa|_{B_t}-x_2|_{B_t}-m_2c|_{B_t}=0$ on $B_t$. By (K) both lie in
$\F c$, and therefore
\[
 \kappa=(\kappa_A-x_1')+(\kappa-\kappa_A-x_2'-m_2c)+m_2c+(x_1'+x_2')
 \in\F c+\ker\res_Z ,
\]
contradicting badness of $Z$.

\emph{Iteration.} Fix a dense sequence $(t_k)$ in $X\times X$. Put
$Z_0=X$ and, given a bad $Z_k$, let $Z_{k+1}=Z_k$ if $t_k\notin T$ and
otherwise one of $Z_k\cap(A_{t_k}\cup P)$, $Z_k\cap(B_{t_k}\cup P)$
that is bad. The compact sets $Z_k\supset P$ decrease; let
$Z_\infty=\bigcap_kZ_k$. The set $Z_\infty\cap D$ has at most one point:
if $y\ne y'$ were in it, some $t_k\in T$ close to $(y,y')$ would satisfy
$f_{t_k}(y)<0<f_{t_k}(y')$, so $y'\notin A_{t_k}\cup P$ and $y\notin
B_{t_k}\cup P$, and $Z_{k+1}$ could not contain both. Hence
$\Hh^2(Z_\infty,P)=0$: if $Z_\infty=P$ this is $\Hh^2(P,P)=0$, and if
$Z_\infty=P\cup\{y\}$ with $y\in D$, excision~\ref{c:exc} with
$Y_1=\{y\}$, $Y_2=P$ gives $\Hh^2(Z_\infty,P)\cong\Hh^2(\{y\})=0$
by~\ref{c:zero}. So $\kappa$ restricts to zero on $(Z_\infty,P)$, and by
continuity~\ref{c:cont}, applied to the decreasing pairs $(Z_k,P)$, it
restricts to zero on some $(Z_k,P)$. Then $\kappa\in\ker\res_{Z_k}$,
contradicting badness of $Z_k$.
\end{proof}

\begin{proposition}\label{prop:separate}
\begin{enumerate}[leftmargin=2em,label=\textup{(\alph*)}]
\item For every region $D$, extension $H^2_c(D)\to\Hh^2(X)$ is an
isomorphism.
\item Every simple closed curve in $X$ separates $X$.
\item No pair of points separates $X$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By Lemmas~\ref{lem:globalcoh} and~\ref{lem:gen}, $H^2_c(D)$ is
spanned by $c_D$, which maps to the nonzero element of $\Hh^2(X)$; so
extension is injective. It is onto because, in the exact sequence
$\Hh^2(X,X\setminus D)\to\Hh^2(X)\to\Hh^2(X\setminus D)$ of the pair,
the last group is zero by Lemma~\ref{lem:carrier}(c), $X\setminus D$
being a proper compact subset.

(b) Let $\Sigma\subset X$ be a simple closed curve. It is proper
since $\Hh^2(\Sigma)=0$ by Lemma~\ref{lem:circle}(a), whereas
$\Hh^2(X)\ne0$ by Theorem~\ref{thm:B}. If $D=X\setminus\Sigma$ were connected, it would be a region, and
the exact sequence of the pair $(X,\Sigma)$,
\[
 0=\Hh^1(X)\to\Hh^1(\Sigma)\to H^2_c(D)\to\Hh^2(X),
\]
together with (a) and Lemma~\ref{lem:after}(c), would give
$\Hh^1(\Sigma)=0$, contradicting Lemma~\ref{lem:circle}(b).

(c) Let $a\ne b$. The complement of $\{a,b\}$ contains $K(a,b)$
and is nonempty. Suppose it is disconnected. Its
components are open (local connectedness), and there are at least two.
Let $C$ be one of them. If $b\notin\cl C$, then $C$ would be open and
closed in $X\setminus\{a\}$ and different from it (it misses $b$), so
$a$ would separate $X$, contrary to Lemma~\ref{lem:basic}(e). Hence
$b\in\cl C$, and likewise $a\in\cl C$. The set $\cl C$ is connected and
$f_{(a,b)}$ changes sign on it, so $K(a,b)$ meets $\cl C\setminus
\{a,b\}=C$. Thus $K(a,b)$ meets every component of $X\setminus\{a,b\}$.
But $K(a,b)$ is connected and contained in $X\setminus\{a,b\}$, so it
lies in a single component, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A} using Bing]
By Lemma~\ref{lem:basic}(a), $X$ is a nondegenerate locally connected
metric continuum. By Proposition~\ref{prop:separate} it is separated by
each of its simple closed curves and by no pair of its points. By
Bing's theorem (Input~\ref{in:bing}), $X\cong S^2$.
\end{proof}

\begin{remark}\label{rem:loveland}
Loveland's result \cite[Theorem~3.2]{Loveland}, also stated in
\cite[Theorem~8(b)]{Hattori}, gives a further way to conclude. A
nondegenerate compact metric space with circle midsets in which every
simple closed curve separates is a two-sphere. With this result, parts
(a) and (b) of Proposition~\ref{prop:separate} suffice. Loveland's
proof of this result itself uses the Kline characterization.
\end{remark}

\section{Direct construction of the homeomorphism}\label{sec:direct}

We give a second proof of Theorem~\ref{thm:A}. It is the one used by
the unconditional Lean theorem. There are two issues. A separating
circle need not be given with any information about its complementary
domains. Even after we know their boundaries, we must subdivide them
without assuming they are discs.

We follow the classical idea of matching subdivisions of Jordan
regions. Compare Timorin \cite[\S\S2,4]{Timorin}, especially the
crosscut and grid arguments. The input from cohomology consists
of two local bounds on the number of complementary components. After
establishing them, we will be able to forget the given family of
midsets. In particular, no restrictions on intersections of circles
are imposed. Neither the planar Jordan curve theorem nor
Input~\ref{in:bing} is used in this section.

\begin{theorem}[Recognition from local separation bounds]\label{thm:criteria}
Let $Z$ be a nondegenerate locally connected metric continuum in
which every embedded circle separates. Assume the following for
each nonempty connected open set $U\subset Z$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item If $F\subset Z$ is closed and embeds in $\R$, and
$F\setminus U$ has at most one point, then $U\setminus F$ is
connected whenever it is nonempty.
\item If $K\subset Z$ is an embedded circle and $K\cap U$ is
nonempty and connected, then $U\setminus K$ has at most two components.
\end{enumerate}
Then $Z$ is homeomorphic to $S^2$.
\end{theorem}

We first verify these conditions for a space satisfying \eqref{C}.
We then prove the recognition theorem, using $X$ for an arbitrary
space meeting its hypotheses.

\subsection{Components and supports}

\begin{lemma}\label{lem:marks}
Assume \eqref{C}. Let $U$ be a region and $C$ closed in $X$. If $U\setminus C$ is
nonempty, its components inject, after a choice of base component,
into $\Hh^1(C,C\setminus U)$. In particular, a zero group allows only
one component and a group of order two allows at most two.
\end{lemma}

\begin{proof}
Fix $0\ne t\in\Hh^2(X)$ by Theorem~\ref{thm:B}. For an open set $G$
and a component $V$ of $G$, lift $t$ uniquely to $H^2_c(V)$ by
Proposition~\ref{prop:separate}(a) and extend to $H^2_c(G)$. Write
$m_V$ for this class. The components are open. They are also closed
in $G$, so $F=(X\setminus G)\cup V$ is closed. Restriction to
$(F,X\setminus G)$ detects the lift on $V$ by excision and kills the
extensions from all other components, since $F$ misses those components.
Thus the $m_V$ are distinct, even if there are infinitely many components.

Put $G=U\setminus C$. The classes $m_V$ have the same image in
$H^2_c(U)$ by injectivity of its extension to $X$. For a fixed $V_0$,
exactness for the triple $X\supset X\setminus G\supset X\setminus U$
and excision give
\[
 \Hh^1(C,C\setminus U)
 \ \cong\ \Hh^1(X\setminus G,X\setminus U)
 \ \xrightarrow{\delta}\ H^2_c(G)\longrightarrow H^2_c(U).
\]
Choose a preimage of each $m_V-m_{V_0}$ under the first two arrows.
These choices are distinct. Lean verifies this full injection.
The application below uses only the zero and order-two cases.
\end{proof}

\begin{corollary}\label{cor:laws}
A nondegenerate compact metric space satisfying \eqref{C} has all the
properties assumed in Theorem~\ref{thm:criteria}.
\end{corollary}
\begin{proof}
Use Lemma~\ref{lem:basic}(a) and Proposition~\ref{prop:separate}(b).
In (i), $\Hh^1(F)=0$ by Lemma~\ref{lem:circle}(a), and
$\Hh^0(F)\to\Hh^0(F\setminus U)$ is onto since constants suffice.
Thus $\Hh^1(F,F\setminus U)=0$. In (ii),
$\Hh^1(K,K\setminus U)=\F$ by Lemma~\ref{lem:circle}(c).
Lemma~\ref{lem:marks} proves both bounds.
\end{proof}

\medskip
\noindent\emph{Change of hypotheses.}
Until the round sphere calculation, $X$ satisfies the assumptions
of Theorem~\ref{thm:criteria} only. We refer to (i) and (ii) in that
theorem as the two local bounds.

\begin{proposition}\label{prop:jordan}
Every embedded circle $K$ has precisely two complementary regions.
Both have frontier $K$. At each point of $K$ there are arbitrarily
small open connected neighborhoods whose intersections with the two
regions are both nonempty and connected.
\end{proposition}

\begin{proof}
There are at least two components by separation and at most
two by (ii) with $U=X$. They are open by local connectedness.
For either complementary region $D$, the set $\cl D\cap K$ separates
$D$ from the other region, since $D$ is open and is relatively closed
off that set. A proper closed subset of $K$ embeds in a punctured circle,
hence cannot separate $X$ by (i). This proves the
frontier assertion.

Given $p\in K$ and an open neighborhood $O$ of $p$, take a connected
relatively open subarc of $K$ containing $p$ and contained in $O$.
Realize it as the trace on $K$ of an open subset of $O$ and take
the component containing $p$. The resulting region $U$ retains the
entire trace. Both sides meet $U$, and there are at most two components
of $U\setminus K$ by (ii).
\end{proof}

Call a complementary region $D$ of a circle $K$ a \emph{Jordan region}
with boundary $K$. We work with the open region, specifying its
closure when needed. A \emph{crosscut} is an embedded arc $W$ with
distinct endpoints $p,q\in K$ and $W\setminus\{p,q\}\subset D$.

\begin{lemma}\label{lem:splitJordan}
Any two distinct boundary points can be joined by a crosscut visiting
a prescribed nonempty open subset of $D$. If $A,B$ are the two arcs of
$K$ between the endpoints of any crosscut $W$, then $D\setminus W$
has precisely two components $L,R$. They are Jordan regions bounded
by $A\cup W,B\cup W$, respectively, and
\[
 \cl L\cup\cl R=\cl D,\qquad \cl L\cap\cl R=W.
\]
\end{lemma}

\begin{proof}
First join $p$ to any $z\in D$ by a path in $\{p\}\cup D$.
Choose nested neighborhoods from Proposition~\ref{prop:jordan}
of diameter tending to zero. Choose a point of $D$ in each and join
successive points by paths in the larger trace on $D$, using
Input~\ref{in:arc}. Concatenate on intervals accumulating at $0$ and
assign $p$ to $0$. The diameter bound proves continuity there. Complete
the path inside $D$ to $z$. The same construction works at $q$.
A path between distinct points contains an arc between them, so we
already have a crosscut.

For the additional requirement take $z$ in the prescribed open set
$O\subset D$ and choose an arc from $p$ to $z$ as above. Truncate
it shortly before $z$, leaving a final segment in $O$, and denote the
closed initial arc by $F$. Then $D\setminus F$ is connected. Indeed,
$F\setminus D=\{p\}$, so (i) applies.
Take a sufficiently short initial portion of an access arc from $q$
to avoid $F$ and continue to $z$ in $D\setminus F$. The two resulting
paths from $p,q$ to $z$ have compact images meeting only in $O$.
An arc from $p$ to $q$ in their union must meet their intersection,
as each endpoint belongs to just one image.

For the splitting assertion, $A\cup W$ and $B\cup W$ are embedded
circles by pasting interval parametrizations. Let $E$ be the other
side of $K$. It lies on one side of $A\cup W$. The opposite side $L$
is contained in $D$, since it is open and disjoint from $E$ and hence
misses $\cl E=E\cup K$. Define $R$ in the same way for $B\cup W$.
If $L$ met $R$, the connected set $L$, which misses $B\cup W$, would
lie in $R$. An interior point of $A$ would then lie in $\cl R$,
which is impossible. Each of $L,R$ is a component of $D\setminus W$
by its frontier. There are at most two by (ii)
applied to $A\cup W$ in $D$, since the trace is the open arc of $W$.
The two closure identities now follow from the stated frontiers.
\end{proof}

\subsection{Constructing circles that distinguish points}

\begin{lemma}\label{lem:detour}
For every embedded arc $F$ from $p$ to $q$ there is a second arc
from $p$ to $q$ meeting $F$ exactly at $p,q$.
\end{lemma}

\begin{proof}
Write $F=f([0,1])$ with $f(0)=p$. First, every open neighborhood of
$p$ meets $X\setminus F$. Otherwise its component $V$ at $p$ is open,
lies in $F$ and contains some $f([0,t])$, $t>0$. For $0<s<t$,
$V\setminus\{f(s)\}$ is disconnected by the interval coordinate on $F$,
contrary to (i) for a singleton.

In any open neighborhood $O$ of $p$ choose $t>0$ with
$f([0,t])\subset O$. Let $V$ be the component of $p$ in
$O\setminus f([t,1])$. It is open and contains $f([0,t))$ by
connectedness. Thus $V\setminus F=V\setminus f([0,t])$ is connected
by (i) for this shorter arc. This use of a shorter arc is essential
since the whole of $F$ may have many points outside $V$.

By (i) for $U=X$, the nonempty open set $X\setminus F$ is connected.
Repeating the shrinking-neighborhood construction in the proof of
Lemma~\ref{lem:splitJordan}, using the connected sets $V\setminus F$,
gives access from $p$ to any chosen $z\in X\setminus F$. The same
holds at $q$ by reversing the parametrization. Simplify the joined
path to an arc.
\end{proof}

\begin{lemma}\label{lem:tests}
For $x\ne y$ there are a continuous $g:X\to\R$ and $r>0$ with
$g(x)<-r<r<g(y)$ such that $g^{-1}(0)$ is an embedded circle.
\end{lemma}
\begin{proof}
Join $x$ to $y$ by an arc and apply Lemma~\ref{lem:detour} to obtain a
circle $K$ through them. Choose points $p,q$ on the respective open
arcs between $x,y$. They divide $K$ into two arcs $A,B$ with $x$ in
the interior of $A$ and $y$ in the interior of $B$. On each side of
$K$ draw a crosscut from $p$ to $q$. Call them $W,V$. They meet
exactly at their endpoints, so $W\cup V$ is a circle.

Let $P$ be the union of the closures of the two child regions
adjacent to $A$ and $Q$ the corresponding union for $B$.
Lemma~\ref{lem:splitJordan} gives $P\cup Q=X$ and $P\cap Q=W\cup V$.
Indeed, on either open side these identities follow from the split
on that side, while on $K$ the two traces are $A,B$. Thus
$x\in P\setminus Q$ and $y\in Q\setminus P$. Take
$g(z)=d(z,P)-d(z,Q)$. Its zero set is the intersection since $P,Q$
are closed and cover $X$. Any sufficiently small $r>0$ works.
\end{proof}

\subsection{One crosscut from a possibly infinite intersection}

\begin{lemma}\label{lem:onecut}
Let $C$ be a circle with at least two points outside the open Jordan
region $D$. Suppose $x,y$ lie in distinct components of $D\setminus C$.
Some crosscut of $D$ contained in $C$ separates $x$ from $y$ in $D$.
\end{lemma}

\begin{proof}
Let $V$ be the component of $x$ in $D\setminus C$ and let $T$ be the
component of $y$ in $D\setminus\cl V$. The latter is defined since
$V$ is relatively closed in $D\setminus C$. There is a point
$z\in D\cap\cl T\cap\cl V$. Otherwise $T$ is both open and closed
in $D$, contrary to $x\notin T$. Such a point belongs to $C$, since
it cannot belong to $V$.

The component of $C\cap D$ containing $z$ is an open arc.
Its two endpoints are distinct since $C\setminus D$ has at least two
points. They lie on $\partial D$. Thus its closure $W$ is a crosscut.
Write $W^\circ=W\cap D$. There is an open set $O$ containing
$W^\circ$ with $O\cap C\subset W$, since $W^\circ$ is open in $C$.
By Lemma~\ref{lem:splitJordan} label the sides $L,R$ with $V\subset L$.

We claim $W^\circ\subset\cl V$. The trace of $\cl V$ on $W^\circ$
is closed and contains $z$. At any point of this trace use
Proposition~\ref{prop:jordan} for $\partial L$ to choose an open
neighborhood $N\subset O$ with $L\cap N$ connected. It misses $C$
and meets $V$, so $L\cap N\subset V$. Every point of $W^\circ\cap N$
is approached by $L\cap N$, proving relative openness and the claim.
Now $T$ misses $W^\circ$ and lies on one side. If that side were $L$,
the same neighborhood at $z$ would force $T$ to meet $V$. Thus
$y\in R$.
\end{proof}

\begin{lemma}\label{lem:mesh}
For every $\varepsilon>0$, every Jordan region admits a finite binary
subdivision by crosscuts such that any two points in the same open
terminal region are at distance less than $\varepsilon$.
\end{lemma}

\begin{proof}
Equivalently, suppose a property of Jordan regions holds for regions
satisfying this distance bound and passes from the two children of
every split to their parent. We prove it for all regions. The stated
conclusion follows by taking the property to be existence of the
desired finite subdivision. Call a region \emph{bad} if the property
fails. Every split of a bad region has a bad child.

We use the following finite observation twice. In a family of regions
ordered by inclusion, suppose every member meets a compact set of
pairs in the sense that its square meets the set. Given an open cover
of that compact set, one can pass below any given member to a member
all of whose subregions in the family have squares meeting the same
cover element. Indeed, take a finite subcover. If possible, pass to a
subregion whose square misses the first element, then the next, and
so on. A missed element stays missed. The process must stop at an
element that cannot be missed.

Suppose a bad region exists. Apply the observation to the bad regions
and the compact set $\{(a,b):d(a,b)\ge\varepsilon\}$. At each such $(a,b)$ use
Lemma~\ref{lem:tests} to choose $g,r$ and the open product
$\{g<-r\}\times\{g>r\}$. We obtain a bad region $D$ and a single
function $f$ with margin $r>0$ such that every bad subregion, including
$D$, meets both strict margins.
Its zero circle $C$ therefore meets $D$.

We may pass to a bad region $U\subset D$ with at least two points of
$C$ outside $U$. If this already holds take $U=D$. Otherwise $\partial D$
meets $C$ in at most one point, so two distinct points of $\partial D$
lie on the same side of $C$. The other side meets $D$ by the common
frontier property. Join the two points by a crosscut visiting this
other side. It hits $C$ at least twice, once before the visit and once
after. Neither intersection point belongs to either open child.
Choose a bad child for $U$.

Keep $U$ fixed. Consider bad subregions $F\subset U$ that contain
every connected subset of $U\setminus C$ they meet. This condition
holds for $U$ and is inherited by children after a cut contained in $C$,
because such a connected set avoids the cut. Use the finite observation
on this family and the compact product
\[
 (\cl U\cap\{f\le-r\})\times
 (\cl U\cap\{f\ge r\}).
\]
Cover by products of open neighborhoods on the respective strict
sign sides, each having connected trace on $U$. At boundary points
use Proposition~\ref{prop:jordan}, and at interior points use local
connectedness. We obtain $F$ and two fixed traces $P,Q$ met by every
member of the family below $F$. Such members contain all of $P,Q$.

Take $x\in P$, $y\in Q$. Their signs put them in distinct components
of $F\setminus C$. Lemma~\ref{lem:onecut} supplies a crosscut in $C$
separating them. A bad child would again be in our family and would
have to contain both points. This contradiction proves the assertion.
\end{proof}

\subsection{Compatible subdivisions and the limit}

\begin{theorem}\label{thm:match}
Any two spaces $X,Y$ satisfying the assumptions of
Theorem~\ref{thm:criteria} are homeomorphic. More precisely, given a homeomorphism
between embedded circles and a choice of corresponding sides, there
is a homeomorphism of the closures of those sides extending the
given boundary map.
\end{theorem}

\begin{proof}
Start with a pair $D,E$ of Jordan regions and a homeomorphism of
their boundaries with graph $H$. A split of $D$ can be matched in
$E$. Transfer the endpoints and the two boundary arcs by the boundary
map, choose a crosscut joining the new endpoints, and map the first
crosscut homeomorphically to the second respecting endpoints.
Lemma~\ref{lem:splitJordan} gives two pairs of child regions.
Pasting on each pair of arcs gives the child boundary maps. They
agree along the entire common crosscut, and their graphs together
contain $H$. These assertions also hold with the two spaces interchanged.

Represent a finite stage by the compact relation
\[
 T=\bigcup_i\cl{D_i}\times\cl{E_i}
\]
over its paired terminal regions. Its projections cover the original
closed regions. It contains $H$ and decreases under further subdivision.
At a join, every point common to the two closed children in one space
has an assigned partner common to both child boundary graphs in the
other. This is precisely the intersection assertion of
Lemma~\ref{lem:splitJordan}. We can also start with the entire spaces
by pairing the two sides of any two circles with the same boundary
map. The corresponding intersection is then the whole initial circle.

Here is the quantitative point in passing from leaves to a stage.
For a stage with assigned graph $H$ require
\begin{align*}
 (x,z)\in T,\ (y,z)\in H &\ \Longrightarrow\ d_X(x,y)<\eta,\\
 (x,z),(y,z)\in T &\ \Longrightarrow\ d_X(x,y)<2\eta .
\end{align*}
Both estimates pass from two children to the parent with the same
$\eta$. For the first, the parent assignment lies in some child
graph. If the two pairs come from different children, the common
partner at $z$ must equal $y$ by injectivity in the assigning child.
Thus the assignment is available in both. For the second, if the
pairs come from different children use the common partner $w$ at $z$.
The first estimate in each child gives $d_X(x,w),d_X(y,w)<\eta$.
This is why the bound does not grow with the depth of subdivision.

Every leaf can be refined to satisfy both estimates. Use
Lemma~\ref{lem:mesh} in $X$ with $\varepsilon=\eta/2$, matching
each split in $Y$. A terminal closure has diameter at most
$\eta/2$ by continuity. The join argument therefore gives the
estimates throughout the refined stage. Next interchange $X,Y$
and refine in the other direction. The previous bounds persist by
inclusion of relations and preservation of the assigned graph.

Repeat with $\eta=1/(n+1)$, $n\ge0$. The intersection of the resulting
nested compact relations projects onto both original closed regions,
by compactness on each fixed fiber. The two diameter estimates give
uniqueness in each direction. The two coordinate projections of the
intersection are therefore continuous bijections from a compact
space to Hausdorff spaces, hence homeomorphisms. Their composite,
inverting the first projection, extends the prescribed boundary map.
For the whole spaces use
Lemma~\ref{lem:tests} to find one circle in each space, identify the
two circles, and use the initial pairing of both sides described above.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:criteria} and direct proof of Theorem~\ref{thm:A}]
Give $S^2\subset\R^3$ the induced Euclidean metric. For unit vectors
$a\ne b$ and $x$ we have
\[
 \|x-a\|^2-\|x-b\|^2=-2\langle x,a-b\rangle.
\]
The perpendicular plane to $a-b$ is linearly isometric to $\R^2$,
and the isometry identifies its unit circle with this midset.
Thus the round sphere satisfies \eqref{C} and, by
Corollary~\ref{cor:laws}, both local bounds and all other hypotheses
of Theorem~\ref{thm:criteria}. Theorem~\ref{thm:match} with $Y=S^2$
proves Theorem~\ref{thm:criteria}. Applying Corollary~\ref{cor:laws}
to the original metric space now proves Theorem~\ref{thm:A}.
\end{proof}

\begin{remark}
Theorem~\ref{thm:criteria} takes the two local bounds as hypotheses.
Corollary~\ref{cor:laws} establishes them under \eqref{C}.
Section~\ref{sec:spokes} derives both from the Kline hypotheses
alone, as formalized in \texttt{Bing.cuts\_of\_kline}.
For instance, nonseparation by pairs alone does not imply
(i). Two closed discs glued along a common boundary arc illustrate
the distinction. Deleting any two points leaves a connected set,
whereas deleting the common arc disconnects the union. The example
fails the circle separation hypothesis, since its outer boundary
has connected complement. The general Kline
characterization and this application have different proof obligations.
\end{remark}

\section{Recognition by a minimal carrier}\label{sec:carrierrecognition}

Throughout this section $X$ is a nondegenerate compact locally
connected metric space. We drop \eqref{C} and require connectedness
only where stated or derived. Each component of an open subset of
$X$ is open and arcwise connected. Indeed the components of $X$
are compact and open, and Input~\ref{in:arc} applies within each one.

This section gives a second
way to obtain the two bounds in Theorem~\ref{thm:criteria}.
The calculation concerns restrictions of a single cohomology class.
We do not impose a dimension bound or assume the existence of local
charts. Coefficients are still in $\F$.

\begin{theorem}\label{thm:carriercriterion}
Let $X$ be a nondegenerate compact locally connected metric space.
Then $X\cong S^2$ if and only if every embedded circle separates $X$
and there exists
\begin{equation}\label{eq:full}
0\ne\alpha\in\Hh^2(X)
\quad\text{such that}\quad
\alpha|_Y=0\quad\text{for every proper closed }Y\subsetneq X.
\end{equation}
\end{theorem}

In the language of Lemma~\ref{lem:carrier}(a), $X$ must itself be a
minimal carrier. The elementary argument that \eqref{eq:full}
excludes a separating pair would already allow the use of
Input~\ref{in:bing}. We give the direct proof because we want to
locate exactly where cohomology enters the recognition argument.

For a circle $K$ and a component $D$ of $X\setminus K$ write
$Y_D=K\cup D$. This is closed, since the other components are open.
We will use the condition
\begin{equation}\label{eq:sidezero}
\Hh^1(Y_D)\longrightarrow\Hh^1(K)
\quad\text{is zero for every such } K,D.
\end{equation}
This does not require vanishing of the whole group on $Y_D$.
At this stage neither $\partial D=K$ nor a bound on the number of
components is available.

\subsection{The consequence of a class carried by the whole space}

\begin{lemma}\label{lem:sidezero}
Under \eqref{eq:full}, no closed set embeddable in $\R$ separates $X$.
If every circle separates, then \eqref{eq:sidezero} also holds.
\end{lemma}

\begin{proof}
For any proper closed sets $P,Q$ covering $X$, exactness places
$\alpha$ in the image of
$\Delta\colon\Hh^1(P\cap Q)\to\Hh^2(X)$.
If $F$ is a closed separator, take a component $D$ of its complement.
The sets $P=F\cup D$ and $Q=X\setminus D$ are proper closed sets
covering $X$ with intersection $F$. Thus $\Hh^1(F)\ne0$, excluding
a compact subset of the line by \ref{c:line}. This also excludes
$F=\varnothing$, so $X$ is connected.

For $F=K$ a circle, $\Hh^1(K)\cong\F$. The nonzero map $\Delta$
is injective. Exactness makes the difference of the two restrictions
to $K$ zero, hence either restriction separately is zero by setting
the other input to zero.
\end{proof}

\subsection{An obstruction on a circle}

For a closed set $A$ write $x\sim_A y$ when $x,y$ belong to the same
component of $X\setminus A$. We will derive the following form of
the Janiszewski union property for closed $A,B$:
\begin{equation}\label{eq:union}
\left.
\begin{array}{c}
A\cap B\text{ is connected or empty}\\
x\sim_A y,\quad x\sim_B y
\end{array}\right\}
\quad\Longrightarrow\quad x\sim_{A\cup B}y .
\end{equation}
We include the proof. Merely knowing that $X$ is unicoherent would
not justify applying a separation result in $X\setminus(A\cap B)$.

\begin{lemma}\label{lem:witness}
Let $X$ be a nondegenerate compact locally connected metric space
and $A,B$ closed subsets. Suppose $x\sim_A y$ and $x\sim_B y$
but $x\not\sim_{A\cup B}y$.
There is a circle $K$ disjoint from $A\cap B$ such that for
\emph{every} closed $Y$ with
$K\subseteq Y\subseteq X\setminus(A\cap B)$ the restriction
$\Hh^1(Y)\to\Hh^1(K)$ is nonzero.
\end{lemma}

\begin{proof}
Let $G$ be the component of $x$ off $A\cup B$. Take an arc $L$ from
$x$ to $y$ off $A$ and a parametrized arc $f$ from $x$ to $y$ off
$B$, using Input~\ref{in:arc} in the respective open components.
The compact set $L\cap f([0,1])$ lies off $A\cup B$, where $G$ is
relatively clopen. Let $a$ be the last parameter with $f(a)\in L\cap G$,
and $b$ the first parameter at or after $a$ with $f(b)\in L\setminus G$.
Both extrema exist and $a<b$. The open subarc between them misses $L$.
Thus $N=f([a,b])$ and the subarc $M$ of $L$ with the same endpoints
$p=f(a),q=f(b)$ meet exactly in $\{p,q\}$. Put $K=M\cup N$.
This step allows infinitely many intersections of the original arcs.

Fix $Y$ as in the assertion. Choose disjoint open neighborhoods $U,V$
of $Y\cap A,Y\cap B$, respectively. The closed sets
\[
 P=M\cup(Y\setminus U), \qquad Q=N\cup(Y\setminus V)
\]
cover $Y$. We have $P\cap Q\subset X\setminus(A\cup B)$.
The indicator of $G$ on $P\cap Q$ is locally constant and defines
$\theta\in\Hh^0(P\cap Q)$ taking different values at $p,q$.

By excision choose $\beta\in\Hh^1(Y,P)$ restricting to
$\delta_Q\theta\in\Hh^1(Q,P\cap Q)$, and let $z$ be its image in
$\Hh^1(Y)$. If $z|_K=0$, then $\beta|_{(K,M)}=0$.
Indeed $\Hh^1(K,M)\to\Hh^1(K)$ is injective since constants on
the connected arc $M$ extend over $K$. Restricting further to
$(N,\{p,q\})$ and using naturality gives
\[
 0=\beta|_{(N,\{p,q\})}=\delta_N(\theta|_{\{p,q\}}).
\]
By exactness $\theta|_{\{p,q\}}$ would extend over the connected
arc $N$ in degree zero, contradicting its two different values.
\end{proof}

\begin{proposition}\label{prop:sideunion}
Under the standing assumptions of this section, if every circle
separates and \eqref{eq:sidezero} holds, then \eqref{eq:union} holds.
\end{proposition}
\begin{proof}
A failure produces the circle of Lemma~\ref{lem:witness}.
The overlap $A\cap B$ meets at most one component of the complement
of that circle. Choose another component $D$, possible by separation.
Then $Y_D$ is a closed enlargement missing the overlap, contradicting
\eqref{eq:sidezero}.
\end{proof}

\smallskip\noindent
\emph{Why local connectedness matters.}
The conclusion of Lemma~\ref{lem:witness} can fail even in an
arcwise connected continuum if we drop local connectedness.
Take the Warsaw circle (compare \cite[Example~1]{FM}). Let $B$ be
the closure of the graph of $\sin(1/t)$ for $0<t\le 1/\pi$.
Join $(0,-1)$ to $(1/\pi,0)$ by a polygonal arc $R$ meeting $B$
only at its endpoints, running via $(0,-2),(1,-2),(1,0)$.
Put $X=B\cup R$. Choose $p,x,q$ in that order in the interior
of the bottom horizontal segment and $y\in B$. Deleting either
$p$ or $q$ alone leaves two half-open arcs attached to the
connected set $B$. Deleting both separates $x$ from $y$.
Thus $A=\{p\}$ and $B'=\{q\}$ violate \eqref{eq:union}.
The space $X$ is arcwise connected via $R$. It fails local
connectedness at $(0,0)$. In a small horizontal strip about that
point the component on the vertical interval cannot reach the graph,
since the first coordinate of a connected set has interval image.
Graph points in the strip nevertheless accumulate at $(0,0)$.

No embedded circle can witness the failure. The two path components
of $B$ are the graph and the vertical interval, each embeddable in
the line. Indeed, after the last zero of the first coordinate on
a path from the interval to the graph, the second coordinate would
oscillate between $-1$ and $1$ arbitrarily near that time.
A circle meeting the interior of $R$ must contain that entire
interior, since its intersection there is both relatively closed
and relatively open by interval topology. Its complementary arc
would then join the two endpoints in $B$. In particular the circle
conditions of Proposition~\ref{prop:sideunion} are vacuous here.
This example falls outside the hypotheses of that proposition
and of Bing's theorem.

\subsection{From a union to the local bounds}

We give a second source of global nonseparation by subsets of the
line. This is useful when no class as in \eqref{eq:full} is given.

\begin{lemma}\label{lem:realline}
Suppose $X$ is connected and no pair separates it. The conclusion of
\eqref{eq:union} for overlaps of at most one point suffices to rule
out every closed separator embeddable in $\R$.
\end{lemma}
\begin{proof}
A singleton cannot separate two distinct points $x,y$ in its
complement. Delete a further point different from both, available
since a nondegenerate continuum is infinite. If a closed set $F$
embeddable in $\R$ separates $x$ from $y$, take a minimal closed
subset $T$ doing so. To justify minimality, suppose the intersection
of a nonempty chain of such sets failed to separate them. An arc in
the open complementary component joining $x$ to $y$ would meet each
member of the chain. Compactness forces it to meet the intersection.
Zorn's lemma now applies. The set $T$ contains two points. In its
real coordinate split $T$ by the two closed half-lines at a value
strictly between their coordinates. Each piece is proper, hence
leaves $x,y$ connected. They meet in at most one point, contrary to
the union property.
\end{proof}

\begin{lemma}\label{lem:third}
Suppose every circle separates $X$ and no closed subset embeddable
in $\R$ separates $X$. Then the complement of every circle has
exactly two components.
\end{lemma}

\begin{proof}
We give details independent of the local bounds. Compare
Hackett~\cite[Lemmas 2.3.5--2.3.7]{Hackett} on the corresponding
step in Zippin's characterization. For any circle $K$, each component
$D$ of its complement has boundary $K$. Indeed $\partial D\subseteq K$
separates $D$ from a different component, and a proper closed subset
of $K$ embeds in a punctured circle.

Suppose $U,V,W$ are distinct components. We construct a second circle
$C\subseteq K\cup U\cup V$ meeting both $U$ and $V$. Fix disjoint
nonempty relatively open arcs $I,J$ in $K$. From $U$ there is an
accessible point in $I$. To see this, choose a connected open
neighborhood of a point of $I$ whose trace on $K$ lies in $I$. It
meets $U$. Join such an interior point to the chosen point by an arc
in the neighborhood, and stop at the first hit of $K$. Before the hit
the arc stays in $U$. Do the same for $J$. Join the two interior
points in $U$ and extract an arc between the two landing points from
the resulting path. Its interior lies in $U$. Repeat for $V$.

Choose one interior point on each of these two arcs. Their initial
halves together with $I$ contain an arc between the chosen points.
The terminal halves together with $J$ contain another. The supporting
sets meet exactly at the two chosen points. This remains true when
the two landing points on $I$ coincide, or when those on $J$ do.
The resulting circle is $C$.

Every component of $X\setminus C$ has boundary $C$ and hence meets
both open sets $U,V$. By connectedness it meets $K$, and by openness
it then meets $W$ since $K\subseteq\cl W$. But $W$ is connected and
misses $C$. It cannot meet two different components of $X\setminus C$.
This contradicts separation by $C$.
\end{proof}

\begin{proposition}\label{prop:unioncuts}
Suppose every circle separates and no closed set embeddable in $\R$
separates. If \eqref{eq:union} holds for overlaps which embed in
$\R$ and are connected or empty, both local bounds in
Theorem~\ref{thm:criteria} hold.
\end{proposition}

\begin{proof}
For an open connected set $U$ and closed $F$, take $A=F$ and
$B=X\setminus U$. The overlap is $F\setminus U$. When it satisfies
the stated conditions, two points of $U\setminus F$ in the same
component of $X\setminus F$ are in the same component of $U\setminus F$.
This proves (i). For (ii) put $F=K$. The complement in a circle of
a nonempty connected relatively open set is empty, a singleton or
a closed arc. Hence the same localization applies, and
Lemma~\ref{lem:third} bounds the number of global components by two.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:carriercriterion}]
Assume \eqref{eq:full} and separation by circles.
Lemma~\ref{lem:sidezero} proves connectedness, global nonseparation
by closed subsets of the line and \eqref{eq:sidezero}.
Propositions~\ref{prop:sideunion} and~\ref{prop:unioncuts} give both
local bounds, so Theorem~\ref{thm:criteria} applies.
Conversely, on the round sphere the midset property was verified at
the end of Section~\ref{sec:direct}. It gives circle separation and,
by Theorem~\ref{thm:B} and Lemma~\ref{lem:carrier}(c),
\eqref{eq:full}. Transport the class and its restrictions along a
homeomorphism. Only this converse uses a homeomorphism from $X$ to
the round sphere as an assumption.
\end{proof}

\begin{remark}[Dependency on the Kline hypotheses]\label{rem:boundary}
For a space satisfying the assumptions of Input~\ref{in:bing},
Lemma~\ref{lem:realline} and Proposition~\ref{prop:unioncuts}
reduce the remaining work to \eqref{eq:union} for connected or empty
overlaps embeddable in $\R$. Proposition~\ref{prop:sideunion} gives
a sufficient cohomological condition. To use
\eqref{eq:full} here without an independent proof would beg the
question, by Theorem~\ref{thm:carriercriterion}. In
Section~\ref{sec:spokes} we instead eliminate the witness of
Lemma~\ref{lem:witness} directly.
\end{remark}

\section{Eliminating the obstruction under the Kline hypotheses}\label{sec:spokes}

In this section we prove Input~\ref{in:bing}. The space $X$ is a
nondegenerate locally connected metric continuum. We distinguish the
two Kline hypotheses
\begin{enumerate}[leftmargin=2em,label=\textup{(\roman*)}]
\item\label{kl:p} deleting any two distinct points leaves $X$ connected,
\item\label{kl:s} every embedded circle separates $X$.
\end{enumerate}
We impose no condition on the midsets of $X$. Hypothesis~\ref{kl:p}
alone suffices for the obstruction construction. We use~\ref{kl:s}
to exclude the resulting circle and obtain \eqref{eq:union} even
when the overlap has no real coordinate.

Here is the idea. Keep the particular indicator used in the proof of
Lemma~\ref{lem:witness} fixed as the circle varies. On any circle on
which the indicator still detects a discrepancy, one can change a
subarc and preserve the discrepancy. Three disjoint arcs suffice to do
this while extending a connected set outside the circle. We make this
set dense in the limit. The main difficulty is that a limit of circles
need not be locally connected. We control finite covers of the moving
circles by connected pieces.

Our argument for Bing's theorem \cite{Bing} will produce a
nonseparating circle under a contrary assumption.
A useful graph-theoretic analogy is
Tutte's generation of the cycle space by peripheral circuits, and
Bruhn's extension to locally finite graphs \cite{Tutte,Bruhn}. Here
we keep a single obstruction nonzero. We use no graph representation
of $X$.

\subsection{Keeping track of the indicator}

For open $P,Q\subset X$ and a locally constant map
$w\colon P\cap Q\to\F$, write $m=(P,Q,w)$ and $Z=P\cup Q$.
We call $m$ a \emph{mark}. A splitting on an open $V\subseteq Z$ is
a function $f$ on $V$ such that
\[
 f\big|_{V\cap P}\quad\text{and}\quad
 (f-w)\big|_{V\cap Q}\quad\text{are locally constant}.
\]
Here and below fix an arbitrary extension of $w$ to $X$.
Equivalently, one can ask for locally constant functions $a,b$
on $V\cap P,V\cap Q$ with $a-b=w$ on $V\cap P\cap Q$. Indeed take
$a=f$ and $b=f-w$ there on the respective charts. Conversely put
$f=a$ on $V\cap P$ and $f=b+w$ on $V\cap Q$. These prescriptions
agree on the overlap. Thus the existence of a splitting is independent
of how $w$ is extended. A set $H\subseteq Z$ splits if there is a
splitting on an open neighborhood of $H$ in $Z$. We call it
\emph{nonsplit} otherwise. All splittings and discrepancies below refer
to one fixed mark.

\begin{lemma}\label{lem:detect-mark}
Every closed arc in $Z$ splits. A nonsplit compact, connected, locally
connected subset of $Z$ contains a nonsplit circle. The latter conclusion
also holds for a nonsplit open subset of $Z$.
\end{lemma}
\begin{proof}
The difference of two splittings is locally constant wherever both
are defined. Hence they agree on a connected subset of their common
domain if they agree at one point of it. We can always add a constant
to a splitting. On two compact sets with splittings agreeing on their
intersection we can glue the splittings. Indeed the agreement locus is
open on the common domain and contains the intersection. Shrink the two
open domains about the respective compact sets so their intersection
lies there. This follows by separating the two compact remainders outside
the agreement locus by disjoint open sets. In particular two compact
sets that split and have at most one common point have split union.
Subdivide an arc into finitely many closed subarcs lying in individual
charts and apply this fact successively. On $P$ take $f=0$, and on $Q$
take $f=w$.

Let $H$ be as in either assertion and suppose all its circles split.
Work in one component. It is open relative to $H$, and any two of
its points can be joined by an arc. This follows from local path
connectedness and arc extraction, applied to the compact space $H$
in the first case and to $X$ in the second.

Two splittings along arcs between the same endpoints that agree at
the first endpoint have to agree at the last. Otherwise, parametrize
the second arc. On the compact set of times when it meets the first,
agreement and disagreement give a partition into two relatively clopen
sets. Take the last time of agreement and the first later contact of
disagreement. The intervening open subarc misses the first arc. The
two subarcs between the selected contacts therefore form a circle.
Normalize its splitting at the first contact. Agreement propagates on
each subarc and contradicts the choice of the last contact.

Consequently normalized splittings on two path connected compact
subsets agree throughout their intersection if they agree at one
common point. To see this apply the preceding argument to arcs
from that point to any other common point. Now fix a root in the
component. Assign a value to each point by taking a splitting along
an arc from the root with initial value zero. Give the root itself
value zero. To transport this value along a further short arc,
normalize a splitting on that arc at the starting point. It agrees
with the previous splitting on their entire intersection. Glue and
use an arc in the union to read the terminal value. Thus on a
path connected relative neighborhood in $P$ the assigned value is
constant, and in $Q$ its difference from $w$ is constant.

This gives an actual splitting if $H$ is open. For compact $H$, on
each of these neighborhoods the assigned values have an ambient
realization by a constant or by $w$ plus a constant. Choose a finite
closed refinement on $H$ and glue as above. This verifies the
neighborhood requirement in the definition.
\end{proof}

\begin{theorem}\label{thm:split-mark}
Assume \ref{kl:p}. Let $m=(P,Q,w)$ be a mark and suppose
$X\setminus Z$ is connected or empty, where $Z=P\cup Q$.
\begin{enumerate}[leftmargin=2em,label=\textup{(\alph*)}]
\item If $Z$ is nonsplit, it contains an embedded circle $C$ such
that $X\setminus C$ is connected or empty and the same $w$ admits
no splitting on any open neighborhood of $C$ in $Z$.
\item If \ref{kl:s} also holds, then $Z$ splits.
\end{enumerate}
\end{theorem}

Before proving this theorem, we spell out its application. If
\eqref{eq:union} fails, take $P=X\setminus A$, $Q=X\setminus B$ and
let $w$ be the indicator of the component of $x$ in $P\cap Q$.
It is locally constant since $X$ is locally connected. The two
arcs $M,N$ constructed in Lemma~\ref{lem:witness} lie respectively
in $P,Q$. For their common endpoints $p,q$ a splitting would give
\[
 f(p)=f(q), \qquad f(p)-w(p)=f(q)-w(q).
\]
But $w(p)\ne w(q)$. Theorem~\ref{thm:split-mark}(b) will thus exclude
the very witness producing the restriction obstruction. This avoids
making any choice of compatible cohomology classes on different
enlargements $Y$.

\subsection{Three disjoint arcs}

We give the argument used in the formal proof, including the
disjoint-arcs input. Compare the second $n$-arc theorem of
Menger and Whyburn \cite{Menger,Whyburn}. The formulation recalled
by Hunt \cite[p.~351]{Hunt} assumes local compactness. The
open-and-closed induction follows Tymchatyn \cite[Theorem~1]{Tym},
whose conclusion gives disjoint open sets. In the present setting one
could apply that theorem in $G$ to $P_0\cap G,Q_0\cap G$. The component
hypothesis excludes separation in the broad sense after any allowed
deletion. In each joining open set, a component meeting the two targets
is open and path connected. Arc extraction and trimming then suffice.
For the formal proof we give the path argument below, using a fixed
point to choose simultaneous stopping times.

\begin{lemma}\label{lem:many-arcs}
Let $G$ be open in a locally path connected metric space and let
$P_0,Q_0$ be disjoint closed subsets of the ambient space.
Suppose that for every set $F$ of fewer than $n$ points some
component of $G\setminus F$ meets both sets. Then there are $n$
pairwise disjoint arcs in $G$ from $P_0$ to $Q_0$, meeting each set
only at the corresponding endpoint.
\end{lemma}
\begin{proof}
First seek paths with disjoint images. The assertion for zero paths
is immediate. Assume it for $n$ and suppose the deletion hypothesis
holds for $n+1$. Fix $y\in G$. Adjoining $y$ to a deletion of
fewer than $n$ points deletes fewer than $n+1$ points. Thus induction
gives $n$ paths in $G\setminus\{y\}$ from $Q_0$ to $P_0$.

Let $S$ consist of $x\in G$ for which $n$ disjoint paths from $P_0$
to $Q_0$ admit one more path, disjoint from them, from $P_0$ to
$Q_0\cup\{x\}$. Constant paths are allowed. For $x\in P_0\cap G$ use the $n$ paths
avoiding $x$, reversed, and the constant path at $x$. Thus $P_0\cap G\subset S$.
The set $S$ is open in $G$. If the extra path already meets $Q_0$,
then $S=G$. Otherwise extend it in a path connected neighborhood of
$x$ avoiding the first $n$ compact images.

Fix $y$ in the relative closure of $S$. Take the $n$ paths
$\alpha_i$ from $Q_0$ to $P_0$ missing $y$. In a path connected
neighborhood of $y$ disjoint from them choose $x\in S$ and a path
from $x$ to $y$ with image $R$ in this neighborhood. We have
$n+1$ disjoint paths $\beta_j$ from $P_0$ to $Q_0\cup R$.

For a vector $t$ of stopping times of the $\beta_j$, let $a_i(t)$
be the first time $\alpha_i$ hits $P_0$ or any of the portions
$\beta_j([0,t_j])$. Define $b_j(s)$ by reversing the roles of the
two families, with target $Q_0\cup R$ for $\beta_j$. These first
hits exist by closedness, compactness and the terminal conditions.
Both maps reverse coordinatewise order. Hence $a\circ b$ is monotone
on the complete lattice $[0,1]^n$. By the lattice fixed point theorem
\cite{Tarski} there is $s=a(b(s))$. Put $t=b(s)$. This argument
requires no continuity of the first hit times.

Two stopped paths from opposite families can meet only at the
terminal point of both. Indeed a contact time is at least the first
hit time, and also at most the stopping time. As the images within
each family are disjoint, contacts form a matching. For each
$\alpha_i$, keep its stopped portion if it is unmatched, and otherwise
adjoin the stopped portion of its partner. Each of the $n$ resulting
sets joins $Q_0$ to $P_0$. They are pairwise disjoint and miss $R$.
In fact a matched $\beta_j$ meeting $R$ would have ended there, yet
its terminal point is on an $\alpha_i$.

Some stopped $\beta_j$ is unmatched. It ends on $Q_0$ or on $R$.
In the latter case continue within $R$ to $y$. Thus $y\in S$ and
$S$ is relatively closed. With $F=\varnothing$ the hypothesis
gives a component meeting both $P_0$ and $Q_0$. This component lies
in $S$, so $S$ meets $Q_0$, giving the required $n+1$ paths.
Finally extract an arc in each path image between its endpoints,
stop at the first hit of $Q_0$, and start at the last preceding hit
of $P_0$. Disjointness is preserved.
\end{proof}

\subsection{Changing one subarc}

Write $E$ for a compact connected set with nonempty interior containing
$X\setminus Z$. Let $K$ be a nonsplit circle disjoint from $E$.
Here is how to start the construction for
Theorem~\ref{thm:split-mark}(a). If $Z$ is nonsplit,
Lemma~\ref{lem:detect-mark} gives a nonsplit circle $K\subseteq Z$.
If $X\setminus K$ is connected or empty, the conclusion holds with
$C=K$. Otherwise $X\setminus K$ contains a point. Begin with
$X\setminus Z$ if nonempty and with a singleton outside $K$ otherwise.
This step does not require \ref{kl:s}. Given any nonempty compact
connected set missing $K$, take an open neighborhood whose closure
misses $K$. The closure of its component containing the set is a compact
connected neighborhood still missing $K$. We will use this enlargement
again.

\begin{lemma}\label{lem:replace}
Suppose $O\subseteq G$ are open, $O\ne\varnothing$, and after
deleting any two points, every surviving point of $O$ lies in a
component of the remaining part of $G$ meeting $E$.
We can enlarge $E$ to meet $O$ and keep a nonsplit circle disjoint
from the enlargement. Either the circle is unchanged, or the old and
new circles have the form
\[
 K=L\cup D,\qquad K'=L\cup J,\qquad
 L\cap D\subseteq J,\qquad J\subseteq G,
\]
where $L,J$ are closed arcs meeting exactly at their endpoints
and $D$ is closed.
\end{lemma}
\begin{proof}
If $E$ meets $O$ we are done. Otherwise take a closed arc $W$ in
$O$. Such an arc exists since a nonempty connected open neighborhood
cannot be a singleton. The arc has at least three points. The hypothesis
therefore gives the condition of Lemma~\ref{lem:many-arcs} for
$W,E$ in $G$ with $n=3$. For fewer than two deleted points enlarge
the deletion to a pair. Take three disjoint arcs from $W$ to $E$,
called the legs. If a leg misses $K$, adjoin it to $E$.

Suppose all legs meet $K$. On each leg keep an initial closed portion
from $W$ ending strictly after the last contact with $K$ and strictly
before $E$. The union $T$ of these portions with $W$ is a compact
tree in $G\setminus E$. It contains all the contacts and splits by
successive gluing at singletons. Let $f$ be a splitting there.

Choose contacts on two distinct legs and divide $K$ there into two
arcs. On each take a splitting agreeing with $f$ at the first chosen
contact. If both agree with $f$ at the second contact then they glue
to a splitting on $K$. On an arc where the second agreement fails,
use the last agreement and first subsequent disagreement on $T$,
as in Lemma~\ref{lem:detect-mark}. This gives a closed arc $L$ whose
interior misses $T$ and whose endpoint discrepancies differ.
The rest of $K$, with both endpoints included, gives $D$.

Join the endpoints of $L$ by an arc $J$ in $T$. It can be taken in
$W$ together with at most two legs, since each endpoint outside $W$
uses just one leg. The circle $J\cup L$ is nonsplit. Otherwise,
normalize its splitting to agree with $f$ at the first endpoint and
propagate equality along $J$ and along $L$ to contradict the different
discrepancies. On the unused leg take a final closed segment starting
in $O$ strictly after leaving $W$ and ending on $E$. It misses $J$.
Every possible contact with $L$ lies in $T$ and hence at an endpoint
of $L$, already in $J$. The segment thus misses the new circle.
Adjoin it to $E$.
\end{proof}

\subsection{Controlling the connected pieces}

Call $E$ \emph{$\delta$-dense} if every open ball of radius $\delta$
meets $E$. The size of the open set $G$ in Lemma~\ref{lem:replace}
can be controlled when $E$ is sufficiently dense.

\begin{lemma}\label{lem:window}
For every $r>0$ there is $\delta>0$ such that, if $E$ is
$\delta$-dense, Lemma~\ref{lem:replace} applies to
$G=B(p,10r)$ and every nonempty open $O\subseteq B(p,r)$.
For $G=X$ the lemma applies to any nonempty open $O$ without
a density assumption.
\end{lemma}
\begin{proof}
A nonempty open subset of $X$ cannot be finite since a finite open
set would contain an isolated point. Thus $E$ survives every deletion
of two points. This proves the last assertion by \ref{kl:p}.

By compactness and local connectedness choose $\delta$ such that
points within $\delta$ of $z$ can be joined to $z$ by a connected
set in $B(z,r)$, uniformly in $z$. For example, take a Lebesgue
number for a cover by connected open sets of diameter less than $r$.
Fix the deleted pair $a,b$ and $x\in O\setminus\{a,b\}$. Let $C$
be the component of $x$ in $G\setminus\{a,b\}$. If $C$ misses $E$,
it must contain a point at distance greater than $8r$ from $p$.
Otherwise its closure is contained in $G$, so $C$ is closed in
$X\setminus\{a,b\}$ as well as open there. This contradicts
\ref{kl:p} since a point of $E$ survives.

Choose $u$ from $2r,5r,8r$ with distance at least $r$ from both
$d(a,p)$ and $d(b,p)$. Each of the latter numbers excludes at most
one choice. By connectedness some $z\in C$ has $d(z,p)=u$. Now
$B(z,r)$ misses the deleted pair and lies in $G$. The density and
the choice of $\delta$ join $z$ to $E$ inside this ball, a contradiction.
\end{proof}

Suppose that $K$ is covered by $N$ compact connected pieces.
We allow empty pieces for indexing. Under the replacement in
Lemma~\ref{lem:replace}, carry each piece $H$ to
\[
 H'=\begin{cases}
 (H\cap L)\cup J& \text{if }H\cap J\ne\varnothing,\\
 H\cap L&\text{otherwise}.
 \end{cases}
\]
These pieces cover the new circle because at least one old piece
contains an endpoint. Each $H'$ is compact and connected or empty.
Indeed when $H$ misses $J$, the closed pieces $L,D$ are disjoint
on $H$. Otherwise in a closed separation of $H'$ the connected
set $J$ lies on one side. Adjoin $D$ to that side and intersect both
sides with $H$. They still cover $H$ and are disjoint since
$L\cap D\subseteq J$. Both meet $H$, on the enlarged side because
$H$ meets $J$. This is impossible. In particular each point of $H'$
either belongs to $H$ or can be paired with a point of $H$ in the
same $G$. An unchanged circle uses the identity correspondence.

Fix a dense sequence $(v_k)_{k\ge0}$ in $X$ and set
\[
 \pi_i(z)=(d(z,v_k))_{0\le k\le i},\qquad
 \tau_i=\frac1{i+1},\qquad e_i=\tau_i-\tau_{i+1}.
\]
Use the maximum norm on these finite coordinate spaces. It is
important that the number of targets visited at a stage can be
arbitrarily large.

\begin{lemma}\label{lem:batch}
For each $i$ there is $\delta_i>0$ with the following property.
Starting with $E$ which is $\delta_i$-dense, we may make it
$\eta$-dense for any prescribed $\eta>0$, with $E$ contained in
the interior of the enlarged set. We retain a disjoint nonsplit
circle. Any finite cover of the starting circle by connected pieces
can be carried to a cover of the final circle with the same indices.
For each point $z'$ in a final piece there is a point $z$ in the
corresponding initial piece with
\begin{equation}\label{eq:shift}
 \|\pi_i(z')-\pi_i(z)\|_\infty\le e_i .
\end{equation}
\end{lemma}
\begin{proof}
Choose $r>0$ so that $5^{i+1}\cdot30r=e_i$, and take $\delta_i$
from Lemma~\ref{lem:window}. Cover $X$ by finitely many balls
$B(p,\eta/2)$. At each center visit the target
$B(p,\min(r,\eta/2))$, using $G=B(p,10r)$. The density hypothesis
continues to hold as $E$ grows. Once all targets have been visited
the resulting set is $\eta$-dense.

To order the visits, give each center the integer vector
\[
 m_k(p)=\left\lfloor d(p,v_k)/(10r)\right\rfloor,\qquad 0\le k\le i.
\]
Group centers by these vectors modulo $5$, treating all centers of
each group consecutively. The projection of $G$ lies in the box
\[
 \prod_{k=0}^i \big(10r(m_k(p)-1),\,10r(m_k(p)+2)\big)
\]
by the triangle inequality. Within one group two boxes are equal
or disjoint. Follow a point of a final piece backwards through
the group by the preceding correspondence. At every change the
two projections are in a common box. Consecutive changes, even
with intervening stationary steps, therefore use the same box.
Their total displacement from the initial projection is at most
$30r$. Summing over at most $5^{i+1}$ groups proves \eqref{eq:shift}.
Finally take a compact connected neighborhood of the enlarged set
still missing the final circle, as before Lemma~\ref{lem:replace}.
\end{proof}

\subsection{Passing to a limit}

\begin{proof}[Proof of Theorem~\ref{thm:split-mark}]
For (a), assume $Z$ is nonsplit. If the first circle already
has connected or empty complement we are done. Otherwise take the
initial data constructed before Lemma~\ref{lem:replace}.
Make $E$ initially $\delta_0$-dense by finitely many visits using
$G=X$. Apply Lemma~\ref{lem:batch} successively. Write $K_i,E_i$
for the sets at the start of stage $i$, and at that stage require
density at scale $\min(\delta_{i+1},\tau_{i+1})$. Then
\[
 E_i\subseteq\Int E_{i+1},\qquad K_i\cap E_i=\varnothing,\qquad
 E_*=\bigcup_i E_i\ \text{is connected and dense in }X .
\]

Here is the local control that we will need. Given $x\in X$ and
$\varepsilon>0$, put $\rho=\varepsilon/10$. Choose $k$ such that
$d(x,v_k)<\rho$ and $i\ge k$ with $\tau_i<\rho$. Cover $K_i$ by
finitely many connected compact pieces of diameter less than $\rho$.
For each $j\ge i$ carry the cover forward. Each point of a piece
at time $j$ has an antecedent in the corresponding piece at time
$i$ whose distance to $v_k$ differs by at most
$\sum_{\ell=i}^{j-1}e_\ell\le\tau_i$. Thus if a piece at time $j$
meets $B(x,\rho)$, all its points lie in $\cl{B}(x,8\rho)$.
Indeed the distance to $v_k$ varies on the piece by at most
$2\tau_i+\rho$, and at a point in $B(x,\rho)$ it is less than
$2\rho$. Discard the other pieces, using empty sets to keep the
indices. This gives covers of $K_j\cap B(x,\rho)$ by a fixed finite
number of connected or empty subsets of $K_j$ in a closed subset
of $B(x,\varepsilon)$.

For clarity we describe the compactness argument in the form used
in Lean. Fix an ultrafilter $\mathcal U$ on $\mathbb N$ extending
the cofinite filter. For a sequence $H_i\subset X$ put
\[
 [H_i]=\{x:\ \{i:H_i\cap V\ne\varnothing\}\in\mathcal U
             \text{ for every neighborhood }V\text{ of }x\}.
\]
This set is closed. If an open $V$ contains it, then $H_i\subset V$
for $\mathcal U$-almost all $i$. Indeed each point of $X\setminus V$
has a neighborhood missed for $\mathcal U$-almost all $i$, and
compactness reduces the assertion to finitely many neighborhoods.
If each $H_i$ is connected or empty, so is $[H_i]$. A separation of
the latter would give disjoint open neighborhoods of its two compact
parts. For $\mathcal U$-almost every $i$, $H_i$ would meet both
neighborhoods and be contained in their union.

It follows that $K_*=[K_i]$ is a continuum. It misses $E_*$ since
every point of $E_*$ has a neighborhood eventually missed by the
circles. In particular $K_*\subset Z$. If $K_*$ split, its open
splitting neighborhood would contain $K_i$ for $\mathcal U$-almost
every $i$, which is impossible.

We verify local connectedness. Take the local covers above, filling
in the finitely many initial terms with empty sets. Take $[\,\cdot\,]$
separately for each of the finitely many indices. The resulting closed
pieces are connected or empty, lie in $K_*\cap\cl{B}(x,8\rho)$, and
cover $K_*\cap B(x,\rho)$. Indeed if a point there missed all limiting
pieces, intersect finitely many neighborhoods witnessing this and
stay inside $B(x,\rho)$ to contradict membership in $K_*$. For
$x\in K_*$ the union of the resulting pieces containing $x$ is
a connected neighborhood in $K_*$, since the remaining pieces form
a closed set missing $x$. The neighborhood lies in $B(x,\varepsilon)$.
This proves local connectedness.

By Lemma~\ref{lem:detect-mark} there is a nonsplit embedded circle
$C\subseteq K_*$. The connected dense set $E_*$ lies in $X\setminus C$,
so this complement is connected. Since $C$ is nonsplit for the
original mark, the same transition $w$ fails to split on every open
neighborhood of $C$ in $Z$. This proves (a). Under \ref{kl:s} the
complement of every embedded circle is disconnected. This excludes
the conclusion of (a) and proves (b).
\end{proof}

\begin{corollary}[Bing's characterization]\label{cor:bing}
The hypotheses of Input~\ref{in:bing} imply \eqref{eq:union},
both local bounds of Theorem~\ref{thm:criteria}, and $X\cong S^2$.
They also imply \eqref{eq:sidezero}.
\end{corollary}
\begin{proof}
The endpoint calculation following Theorem~\ref{thm:split-mark}
gives \eqref{eq:union}. Lemma~\ref{lem:realline} and
Proposition~\ref{prop:unioncuts} give the local bounds, so
Theorem~\ref{thm:criteria} gives the homeomorphism. In that
application the earlier metric argument verifies the criteria for
the round target. The source satisfies them by the preceding
topological argument. Now transport
the carrier from the sphere as in Theorem~\ref{thm:carriercriterion}
and apply Lemma~\ref{lem:sidezero}. The last implication is used only
after recognition.
\end{proof}

\appendix

\section{Two cuts by exactness and excision}\label{app:cochain}

We prove~\ref{c:twocut} using the triple boundary, excision and the
definition of the Mayer--Vietoris boundary. An earlier approach used
sheaf cohomology following Bredon~\cite{Bredon}. The argument here works
entirely with closed pairs. Write $H$ for $\Hh$ over
$\F$. In a triple $(R,T,N)$ let $\delta_R$ denote
$H^j(T,N)\to H^{j+1}(R,T)$, with $T,N$ determined by the source.
All restrictions below are restrictions of pairs.

\emph{A rule for one cut.} Suppose $Y=M\cup N$ is a compact closed
cover, $P\subset W=M\cap N$ is closed, and $u\in H^j(W,P)$.
Excision gives a unique $b\in H^{j+1}(Y,M)$ with
$b|_{(N,W)}=\delta_N u$. By the formula in~\ref{c:mv}, the boundary
of $u$ for the induced cover of $Y\setminus P$ is
$b|_{(Y,P)}$. Here and below we use the canonical identifications of
Section~\ref{sec:supports}.  Both sides contain $P$
and the formula uses exactly this triple.

\emph{The two faces.} In~\ref{c:twocut} take $Y=\cl S$ and $P=Y\setminus S$.
Adjoin $P$ to the closures of $S_1^-,S_1^+,S_2^-,S_2^+$, respectively,
to obtain compact sets $A,B,C,D$. Then $Y=A\cup B=C\cup D$, and
deleting $P$ recovers the original sides by relative closedness.
Put
\[
 \begin{gathered}
 W=A\cap B,\quad V=C\cap D,\quad K=W\cap V,\quad
 Q=B\cap D,\quad L=A\cup C,\\
 F=W\cap D,\qquad G=V\cap B,\qquad J=F\cup G .
 \end{gathered}
\]
Thus $F\cap G=K$, $Q\cup L=Y$, $Q\cap L=J$.
An input to the two composites is a class $a\in H^i(K,P)$.

\emph{The first order.} Set $U=B\cap C$ and $T=W\cup U=B\cap L$.
We have $T=F\cup U$ and $F\cap U=K$. Use excision twice to choose
\[
 z\in H^{i+1}(T,U),\quad z|_{(F,K)}=\delta_F a,\qquad
 w\in H^{i+2}(Y,L),\quad w|_{(B,T)}=\delta_B z .
\]
For the second choice use $Y=B\cup L$. We claim that the first
composite $\Delta_1\Delta_2^{(1)}$ sends $a$ to $w|_{(Y,P)}$.
Indeed, on $W=(W\cap C)\cup F$ the class $z|_{(W,W\cap C)}$
is the lift in the one-cut rule. Thus the inner boundary is
$z|_{(W,P)}$. For the outer boundary use the lift $w|_{(Y,A)}$.
Its restriction to $(B,W)$ is $\delta_B(z|_{(W,P)})$ by naturality
for $(B,W,P)\subset(B,T,U)$, proving the claim.

Now set $x=z|_{(J,K)}$. Its restrictions to $(F,K)$ and $(G,K)$
are $\delta_F a$ and $0$, respectively, since $G\subset U$ and the
latter map factors through $H^{i+1}(U,U)=0$.
Naturality for $(Q,J,K)\subset(B,T,U)$ gives $w|_{(Q,J)}=\delta_Q x$.
Interchanging $(A,B)$ with $(C,D)$ exchanges $F$ and $G$ and leaves
$K,J,Q,L$ fixed. Hence the other composite is $w'|_{(Y,P)}$ for
a class $w'\in H^{i+2}(Y,L)$ with $w'|_{(Q,J)}=\delta_Q x'$,
where $x'$ restricts to $0$ on $(F,K)$ and to $\delta_G a$ on $(G,K)$.

\emph{Cancellation.} Restriction from $(J,K)$ to $(F,K)$ and $(G,K)$
is jointly injective. Indeed, a class vanishing on $(F,K)$ lifts to
$(J,F)$ by exactness for $(J,F,K)$, and its restriction to $(G,K)$
determines that lift by excision. The face restrictions and naturality
therefore give $x+x'=\delta_J a$. This class maps to zero in
$H^{i+1}(J,P)$ by exactness for $(J,K,P)$. Naturality for the inclusion
$(Q,J,P)\subset(Q,J,K)$ now gives
\[
 (w+w')|_{(Q,J)}=\delta_Q(x+x')
   =\delta_Q\big((x+x')|_{(J,P)}\big)=0.
\]
The two boundary maps here have the same target $H^{i+2}(Q,J)$.
Excision for $Y=Q\cup L$ gives $w+w'=0$, hence $w=w'$ over $\F$.
This proves~\ref{c:twocut}, including $i=0$.

\section{A model on the nerves of ball covers}\label{app:balls}

We construct the cohomology data used in this paper. Throughout this
appendix $X$ is any compact metric space. It may be disconnected or
empty. In particular, the construction is independent of~\eqref{C} and
of all recognition results. We explain the model in some detail since
the choice of the connecting map matters in the two-cut argument.

\subsection{Tuples and radii}
For $r>0$ cover $Y\subset X$ by the traces $Y\cap B(a,r)$, indexed
by $a\in X$. Keep the labels fixed as $r$ decreases. The ordered
$q$-simplices of the nerve are
\[
 N_r^q(Y)=\{(a_0,\ldots,a_q):\ \exists y\in Y,\ d(y,a_j)<r
                         \text{ for every }j\}.
\]
Repeated labels are allowed. The nerve for $P\subset Y$ is a subobject.
Empty cover members contribute no vertices. Cochains have coefficients
in $\F$ and the differential is
\[
 (df)(a_0,\ldots,a_{q+1})
   =\sum_{j=0}^{q+1}(-1)^j
       f(a_0,\ldots,\widehat a_j,\ldots,a_{q+1}).
\]
The sign is harmless over $\F$. We take unreduced cohomology.
The source in degree $-1$ contributes zero.

These covers are cofinal. Given an open cover of the compact subspace
$Y$, let $\lambda>0$ be a Lebesgue number in the ball formulation.
For $r=\lambda/2$, every nonempty trace is contained in a ball in $Y$
of radius $\lambda$ about any one of its points. This also treats
centers outside $Y$. A refinement of the cover of $Y$ restricts to a
refinement over $P$.

\emph{Convention on nerves.} We use the unrestricted ordered complex,
as in the convention of \cite{Conrad,StacksCech}, here with one copy of
$\F$ on each nonempty intersection. For clarity, we recall why this
computes the usual nerve cohomology. Over $\F$ the projection on chains
sends a tuple with a repetition to zero and any other tuple to its
underlying simplex. Call this projection $\pi$. For a tuple with a repetition, a
face can survive projection only when exactly one label occurs
twice and all others occur once. The two surviving terms then cancel.
For distinct labels the boundary formula is immediate. Thus $\pi$
is a chain map. A total order supplies a chain section $s$ by
listing the labels in increasing order.

For clarity, the homotopy from $s\pi$ to the identity can be made
simultaneously on all subnerves. Set $h_{-1}=0$. On a tuple
$\sigma$ of degree $q$, form the chain
\[
 z_\sigma=\sigma-s\pi\sigma-h_{q-1}\partial\sigma .
\]
It is a cycle by the induction identity
$\partial h_{q-1}+h_{q-2}\partial=1-s\pi$ in positive induction
steps. In degree zero it has augmentation zero. It uses only the
labels of $\sigma$. Prepending a fixed one of those labels defines
a cone operator $c$ on the augmented ordered complex on these
labels, with $\partial c+c\partial=1$. Put $h_q\sigma=c z_\sigma$.
Then $\partial h_q\sigma=z_\sigma$. The support condition is preserved
at every step, including when the original tuple has repetitions.
In particular the homotopy preserves the subcomplex over $P$.
Passing to the relative chain quotients and dualizing therefore
gives the cochain comparison for pairs. The projection
commutes with label maps, even when they identify labels. Two choices
of refinement map are homotopic by the same filling argument using
the union of their images of the labels of each simplex. A common
point in the finer intersection witnesses the larger simplex, also
over $P$. Thus the identity maps on labels for decreasing radii compute
the usual direct limit. This comparison of conventions is included
for the reader. The Lean proof works throughout with ordered tuples.

\subsection{A calculation of the direct limit}
Represent a cochain by an arbitrary function $f:X^{q+1}\to\F$.
Every nerve cochain admits this representation by extending it by zero
off the nerve. Values on tuples outside the nerve are immaterial.
Write $V_Y(f)$ if for every $y\in Y$ there is an open neighborhood
$U$ of $y$ in $X$ on whose $(q+1)$-fold product $f$ vanishes. This is
a condition on tuples of \emph{centers}, including centers outside $Y$.
It implies $V_Y(df)$, since deleting an entry leaves all the others
in $U$. By the Lebesgue number argument, for compact $Y$ we have
\[
 V_Y(f)\quad\Longleftrightarrow\quad
 \exists r>0,\quad f|_{N_r^q(Y)}=0 .
\]
For the forward implication cover $Y$ by the ambient neighborhoods
$U$ and choose $r$ so that every ambient ball about a point of $Y$
of radius $r$ lies in one of them. Conversely use the ball about $y$
of the indicated radius.

Define
\begin{align*}
 Z^q(Y,P)&=\{f: V_P(f),\ V_Y(df)\},\\
 B^q(Y,P)&=\{f\in Z^q(Y,P):\
               \exists b,\ V_P(b),\ V_Y(f-db)\},\\
 H^q(Y,P)&=Z^q(Y,P)/B^q(Y,P).
\end{align*}
In degree zero the second condition defining boundaries reduces to
$V_Y(f)$. In the implementation a dummy arity-zero function has no
vanishing constraint and zero differential. The equation $d^2=0$
follows by pairing omitted entries, or recursively from
$(df)(x,t)=f(t)-d(f(x,\cdot))(t)$ in positive degree.

At a fixed radius replace $V$ by vanishing on the indicated nerve.
The resulting quotient is the relative nerve cohomology $H_r^q(Y,P)$.
For $0<s\le r$ there is a map $H_r^q\to H_s^q$ induced by restriction
on tuples. We claim that
\[
             \varinjlim_{r\downarrow0} H_r^q(Y,P)
                   \ \cong\ H^q(Y,P).
\]
Every cycle has a common radius for its two vanishing conditions, by
taking the smaller of the two radii. A class at radius $r$ mapping to
zero has a witness $b$ for the boundary relation. Take a radius no
larger than $r$ on which both conditions on $b$ and $f-db$ hold.
The class is already zero there. For two representatives at different
radii apply this argument to their difference at a common smaller
radius. Consequently any compatible family of linear maps to a vector
space induces a unique linear map from $H^q(Y,P)$ by evaluation on a
representative. This universal property is proved in
\texttt{Cech.directLimit}. We use $H^q$ for $\Hh^q$ below.

\subsection{Maps of pairs and independence of the ambient space}
For a pair $(X,P)$ take $Y=X$ in the preceding construction.
A continuous map $u:(X,P)\to (X',P')$ acts by applying $u$ to
every entry of a tuple before evaluating a cochain. This commutes with
deletion and takes each vanishing condition to the corresponding one
on the source. Hence it induces a linear map on quotients. Identity
and composition hold on cochains.

There is a small point about using this rule for $P\subset Y\subset X$.
The labels in our calculation range over $X$, even at a point of $Y$.
We claim that restriction to labels in $Y$ gives an isomorphism to
the intrinsic calculation for $(Y,P)$ if $Y$ is compact.

First observe that a map on ambient labels carrying one pair into
another need only be continuous at the points of the first member
of the source pair. This suffices for the neighborhood argument above.
Two such maps $u,v$ agreeing there induce the same map. In fact, put
$K=0$ on degree zero and, in degree $q\geq 1$, put
\[
 (Kf)(x_0,\ldots,x_{q-1})=
 \sum_{j=0}^{q-1}(-1)^j
 f(ux_0,\ldots,ux_j,vx_j,\ldots,vx_{q-1}).
\]
The prism identity $v^*f-u^*f=dKf+Kdf$ follows by deleting entries
and cancelling the terms in pairs, leaving the two end faces.
Near a point of agreement all the labels on the right in the sum
can be kept in any prescribed neighborhood of the common image.
Thus $Kf$ satisfies the relative vanishing condition for a relative
cocycle $f$, and $Kdf$ vanishes locally over the first member of
the source pair. This proves the assertion in the quotient.

For nonempty compact $Y$, choose for each $x\in X$ a nearest point
$r(x)\in Y$. For $y\in Y$ we have
$d(r(x),y)\leq 2d(x,y)$, so $r$ fixes $Y$ and is continuous at each
point of $Y$. No continuity off $Y$ is required. The inclusion and
$r$ give inverse maps on cohomology by the preceding argument.
For $Y=\varnothing$ both groups are zero. The isomorphism is induced
by inclusion and commutes with restriction, as is seen by evaluating
on tuples of the smaller subspace.

\subsection{Restrictions, triples and closed covers}
\emph{\ref{c:fun} and \ref{c:les}.}
Restriction keeps the same function on ambient tuples. Its identity
and composition rules hold even for arbitrary ordered pairs of subsets.
For $R\subset P\subset Y$, define
\[
 \delta:H^q(P,R)\longrightarrow H^{q+1}(Y,P),
 \qquad [f]\longmapsto[df].
\]
If $V_P(f-db)$ then $df=d(f-db)$ is a relative boundary on $(Y,P)$.
This verifies well-definedness and naturality follows immediately.
The three exactness checks can be seen directly on representatives.
If $[f]$ on $(Y,P)$ dies on $(Y,R)$ in positive degree, then
$V_R(b)$ and $V_Y(f-db)$ for some $b$. Hence $V_P(db)$ and
$[f]=\delta[b]$. In degree zero the restriction is injective.
If $[f]$ on $(Y,R)$ dies on $(P,R)$, subtract $db$ with
$V_R(b)$ and $V_P(f-db)$ to lift it from $(Y,P)$.
Finally, if $\delta[f]=0$, choose $b$ with $V_P(b)$ and $V_Y(df-db)$.
Then $f-b$ is a lift to $(Y,R)$. In each case the reverse inclusion
follows from the displayed formulas.

\emph{Patching.} Let $A,B$ be closed and $V_{A\cap B}(f)$ hold.
Write $O$ for the open set of all points near which $f$ vanishes
on tuples. The disjoint closed sets $A\setminus O$ and $B$ have
disjoint open neighborhoods $U,W$. Set $g(t)=f(t)$ when the first
entry of $t$ is in $U$ and set $g(t)=0$ otherwise. Then
\[
                       V_B(g),\qquad V_A(f-g).
\]
At points of $A\cap O$ both functions vanish on sufficiently small
tuples. The dummy source imposes no constraint. Applying this construction to
a difference glues any two cochains agreeing near $A\cap B$ into a
single function agreeing with them near $A$ and $B$, respectively.

\emph{\ref{c:exc}.} For $Y=A\cup B$, a cycle on $(A,A\cap B)$
can be patched to vanish near $B$ without changing its germ on $A$.
Its differential then vanishes near $Y$, proving surjectivity of
excision. If a cycle $f$ on $(Y,B)$ dies on $(A,A\cap B)$, there is a
primitive $b$ near $A$ with $V_{A\cap B}(b)$. Patch $b$ to a cochain
vanishing near $B$. Its differential agrees with $f$ near both pieces,
proving injectivity.

\emph{\ref{c:mv}.} Put $I=A\cap B$ and $P\subset Y=A\cup B$.
A relative cycle on $I$ can be represented by $t$ with $V_{P\cap B}(t)$,
using patching along $I$ and $P\cap B$. Since $dt$ vanishes near
$B\cap(A\cup P)$, patch $dt$ to $w$ with
\[
                  V_{A\cup P}(w),\qquad V_B(dt-w).
\]
Then $V_Y(dw)$ and $\Delta[t]=[w]$. Indeed $t$ on
$(I\cup(P\cap B),P\cap B)$ gives the first inverse excision in
\ref{c:mv}, its differential gives the triple boundary on $B$, and
$w$ on $(Y,A\cup P)$ gives the second inverse excision. Forgetting
part of the relative set gives precisely the map of the paper.

Suppose a positive-degree class $[f]$ on $(Y,P)$ dies on both sides.
Choose primitives $a,b$ near $A,B$, respectively, patching each to
vanish near $P$. Then $t=b-a$ and $w=f-da$ satisfy the formula and
give $\Delta[t]=[f]$. Conversely $w$ dies on each side. In degree
zero vanishing on both sides gives vanishing near $Y$ directly.

For exactness at the sum of the side groups, use patching to choose representatives $a,b$ vanishing near $P$ for
matching classes. On $I$ their difference is $dv$ up to a cochain
vanishing near $I$. Patch $v$ to vanish near $P$. Now $a$ and $b+dv$
agree near $I$ and can be glued. The result is a relative cycle on
$Y$ with the required restrictions. Restrictions of a single class
clearly match.

Finally, if $[w]=0$, take $a$ with $V_P(a)$ and $V_Y(w-da)$. The
classes represented by $a$ on $A$ and $a-t$ on $B$ have difference
$[t]$ on $I$. Conversely, for a difference $t=a-b$ of side cycles,
patch both representatives to vanish near $P$. Taking $w=da$ gives
$\Delta[t]=0$. This also explains why the chosen boundary convention
is compatible with the two-cut computation.

\subsection{Continuity and normalization}
\emph{\ref{c:cont}.} Suppose a nonempty downward directed family of
closed pairs has intersection $(Y,P)$. If $V_Y(f)$ holds then the
open set of points near which $f$ vanishes on tuples contains $Y$.
Some first coordinate of the family lies in this open set. Otherwise
the intersections of the first coordinates with its compact complement
would have the finite intersection property and nonempty intersection.
The same argument applies to $P$. Directedness makes any two such
choices simultaneous, below any fixed member if necessary. Apply this
first to the two conditions for being a cycle and then to the two
conditions on a witness for a boundary. This proves both halves of
continuity, for arbitrary directed families.

\emph{\ref{c:zero}.} Evaluation of a degree-zero cycle on $Y$ is locally
constant because $df(x,y)=f(y)-f(x)$ vanishes on small pairs.
A cycle zero on $Y$ thus vanishes near $Y$. Conversely the two fibers
of a locally constant function $Y\to\F$ are disjoint closed subsets
of $X$ when $Y$ is closed. Extend the two values to disjoint open
neighborhoods and assign arbitrary values elsewhere. This gives a
degree-zero cycle inducing the prescribed function. Evaluation commutes
with restriction. At a singleton $\{x\}$ and in positive degree the
primitive of $f$ is $b(t)=f(x,t)$, since $f-db$ vanishes near $x$
by the differential formula above.

\section{The formalization}\label{app:blueprint}

\subsection{What is formalized}
The project uses Lean~4 \texttt{v4.35.0-rc2} and Mathlib
\texttt{0653561}. The public results are in the namespace
\texttt{CircleMidsets}. The model and its applications are in the
subnamespace \texttt{Cech}. The direct construction has its own
subnamespace \texttt{Bing}. This name records the recognition problem
and does not signify an invocation of the theorem.

\emph{Concrete statements.} The theorems of \texttt{Cech/Sphere.lean}
use the equation $d(x,a)=d(x,b)$ for every pair of distinct sites.
They use the Euclidean unit spheres in $\R^2$ and $\R^3$.
For a compact metric space with at least two points and circle midsets,
\begin{itemize}[leftmargin=1.5em]
\item \texttt{Cech.nonvanishing} gives a nonzero element of
\texttt{Cech.H} in degree two for $(X,\varnothing)$.
\item \texttt{Cech.separation} proves that the complement of each
embedded circle fails to be preconnected. The empty complement is
preconnected, so this conclusion excludes it.
\item \texttt{Cech.bing\_premises} assembles connectedness, local
connectedness, separation by circles and nonseparation by pairs.
These three theorems have no cohomology or recognition parameter.
\item \texttt{theoremA} in \texttt{Bing/Round.lean} gives
Theorem~\ref{thm:A} directly. Its expanded form
\texttt{unconditional} assumes only a nontrivial compact metric space
and the displayed condition on every pair of distinct points. The
domain and codomain of the homeomorphism are the original space and
the unit sphere in Euclidean three-space. The statement is tested
separately in \texttt{scripts/Unconditional.lean}.
\item As an alternative, \texttt{Cech.sphere\_of\_bing} gives Theorem~\ref{thm:A} from
\texttt{BingCharacterization} for $X$. The equivalent version
\texttt{Cech.circle\_midset\_sphere} writes out the additional
recognition implication in full. The expression
\texttt{Cech.sphere\_of\_bing bing} supplies the proof of that implication
and recovers the same metric theorem. Both routes are checked against
a common external statement.
\end{itemize}

\emph{The construction.} The definition \texttt{Cech.model} in
\texttt{Cech/Model.lean} supplies the structure
\texttt{CohomologyData} without any geometric hypothesis on the
compact metric space. The direct midset proof on a fixed space uses
restrictions for inclusions. The carrier converse uses pullback along
a homeomorphism.
The files \texttt{Functor.lean}, \texttt{Prism.lean} and
\texttt{Ambient.lean} also give pullbacks along continuous maps of
metric pairs, the prism identity and the isomorphism
\texttt{ambientEquiv} with the intrinsic groups.
The files \texttt{Nerves.lean} and
\texttt{Limit.lean} give the ordered nerve description,
the cofinality lemma \texttt{traces\_cofinal} and the linear universal
property \texttt{directLimit}. The comparison with the alternative
convention of oriented simplices in Appendix~\ref{app:balls} is a
mathematical explanation. It is not used by the Lean derivation.

\emph{The general argument.} The earlier interface remains available.
For any data as in Remark~\ref{rem:leaninterface},
\texttt{theoremB\_of\_interface} and \texttt{reducedB} give the
nonvanishing assertion. The proof supplies \texttt{ku} internally.
The theorem \texttt{reducedSeparation} gives the separation conclusion,
and \texttt{theoremA\_of\_interface} takes Bing's theorem as its final
input.

\emph{Direct recognition.} The theorem \texttt{Bing.criteria} supplies the
two local bounds, separation and connectedness using the concrete
model. The proofs of \texttt{Bing.jordan},
\texttt{Bing.Criteria.test} and \texttt{Bing.mesh} use the topological
criteria directly. The result \texttt{bing\_of\_cut\_laws} requires
both additional local bounds as explicit inputs. The inductive predicate \texttt{Bing.Stage}
records paired regions joined along consistent boundary assignments.
The proof of \texttt{Bing.Stage.limit} constructs a compact graph
with both projections bijective and containing the prescribed graph.
The conversion to a homeomorphism is \texttt{Bing.Match.equiv}.
The extension statement
appears separately as \texttt{Bing.extend}. Both spaces in
\texttt{Bing.uniformize} may be in arbitrary type
universes. The theorem \texttt{Bing.round} verifies \eqref{C} for
the round sphere by the isometry of an orthogonal complement.

\emph{Derived items.} Within \texttt{CohomologyData}, the theorems
\texttt{line}, \texttt{circle}, \texttt{countable} and \texttt{twocut}
prove \ref{c:line}--\ref{c:twocut}, respectively.
The first uses \texttt{exists\_minimal\_carrier} and
\texttt{cut\_injective}. The second uses \texttt{circle\_cover}
and \texttt{endpoints}. The third uses
\texttt{countable\_killed} and \texttt{countable\_absolute}.
The fourth follows Appendix~\ref{app:cochain}. The theorem
\texttt{countable\_normalized} covers the convention in
Remark~\ref{rem:leaninterface}.

\emph{Minimal carriers.} The separate test \texttt{scripts/Kline.lean}
expands the right side of Theorem~\ref{thm:carriercriterion}, including
every restriction to a proper closed subset. The construction
of the homeomorphism from the carrier appears in \texttt{recognize\_carrier}.
The necessity proof uses \texttt{sphere\_carrier} and
\texttt{sphere\_separates}. The verifier checks that the construction
does not use these converses. The theorem
\texttt{kline\_iff\_carrier} states an equivalence under the
Kline hypotheses. Its left side is the implication in
Input~\ref{in:bing}, with $X$ fixed.

{\raggedright \emph{The Kline hypotheses alone.} The statement
\texttt{CircleMidsets.bing} proves \texttt{BingCharacterization X}
itself. An independent formulation in \texttt{ExternalTarget.lean}
imports only Mathlib. The proof of \texttt{Menger.arcs} uses
\texttt{Menger.reciprocal} and \texttt{Menger.reroute}.
The construction of the increasing exterior is
\texttt{Mark.grow\_sequence}. The proofs
\texttt{Mark.Three.replace}, \texttt{Mark.Replacement.move} and
\texttt{Mark.many\_colors} implement the finite steps.
\texttt{Mark.Escape.nonseparating} proves the limiting assertion,
using \texttt{Mark.Pieces.local} and \texttt{Mark.detect\_compact}.
For Theorem~\ref{thm:split-mark}(a), \texttt{Mark.expose} extracts the
circle. The theorem \texttt{Mark.equivSol} identifies splittings with
pairs of chart functions on open sets. The statement with the same
transition on every neighborhood is \texttt{Mark.exposed}.
Part~(b), \texttt{split\_of\_kline}, applies circle separation
to the output of \texttt{Mark.expose}.
In the finite construction \texttt{Gap} and \texttt{Three.connector}
supply the arc information. The record \texttt{Replacement} retains
only the intersection and containment data needed later.
The route to \texttt{cuts\_of\_kline} uses the two arcs of
\texttt{witness\_of\_failure} and \texttt{Witness.persists}.
The cohomology map in \texttt{Witness.obstruction} is needed in
Section~\ref{sec:carrierrecognition} only.
The new branch joins the older subdivision proof in \texttt{kline}.
The theorem \texttt{sides\_of\_kline} is downstream of the homeomorphism.\par}

\emph{Verification.} The scripts print theorem types, inspect the
structure fields, check global axioms and trace project dependencies
in the types and values of declarations. The logical axioms seen are
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The explicit hypotheses above are parameters and therefore do not
appear in that list. The checking scripts also test the literal
statement and exclude a dependency of \texttt{unconditional} on
\texttt{BingCharacterization} or any of the conditional final theorems. The tests in
\texttt{scripts/review} give a further formulation of both
homeomorphism statements using norm-one subtypes. In particular, the
Kline test allows an empty pair complement by requiring only
preconnectedness. For $a\ne b$, connectedness of $X$ supplies a point
at distance $d(a,b)/2$ from $a$, so that complement is nonempty.

The verifier checks the complete multiset of theorem names and compares
two dependency traces. It tests that the obstruction construction
avoids circle separation and that the local bounds under the Kline
hypotheses avoid the cohomological side condition and recognition.
The package records exit codes, input digests and transcripts for a
clean compilation and two Lean kernel replay modes. Inspection of saved
logs does not run Lean. The replay modes use the same Lean kernel.
As an additional check, the accompanying archive records an export via
\href{https://github.com/leanprover/lean4export}{Lean4Export} covering
all distinct project theorem names and their dependencies.
\href{https://github.com/digama0/lean4lean}{Lean4Lean} and
\href{https://github.com/ammkrn/nanoda_lib}{Nanoda} both accepted
the exported terms. This tests the formal derivations. Their
correspondence with the text is a separate mathematical question.

\emph{Correspondence.} The following table is a guide to the main
declarations. A single statement in the text can use several Lean
lemmas and canonical identifications. In particular, circles in the
Lean toolkit are closed subsets of $X$ and open-set groups are usually
written as $\Hh^i(X,X\setminus D)$. For Lemma~\ref{lem:basic}(f) see
also \texttt{abs\_cmp\_sub\_cmp\_le}, \texttt{isClosed\_graph\_wall}
and the three containment lemmas ending in \texttt{\_subset\_of\_near}
in \texttt{Vendor/Basic.lean}.

\begin{center}
\small\raggedright
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{10.2cm}}
\hline
Result & Lean theorems\\
\hline
Lemma~\ref{lem:supports}(a) & \texttt{exact\_ext\_resc}, \texttt{exact\_resc\_$\delta$c}, \texttt{exact\_$\delta$c\_ext}\\
Lemma~\ref{lem:supports}(b) & \texttt{$\Delta$c}, \texttt{exact\_resc\_diff}, \texttt{exact\_$\Delta$c\_resc}, \texttt{exact\_diff\_$\Delta$c}, \texttt{resc\_prod\_injective\_zero}, \texttt{$\Delta$c\_ext}, \texttt{$\Delta$c\_resc}, \texttt{$\Delta$c\_eq\_triad}\\
Lemma~\ref{lem:supports}(c),(d) & \texttt{split\_injective}, \texttt{exists\_split\_all}, \texttt{resc\_prod\_bijective}; \texttt{sum\_onto\_of}\\
\eqref{eq:basechange} & \texttt{resc\_ext}, \texttt{resc\_ext\_eq\_zero}\\
Lemmas~\ref{lem:mvsym}, \ref{lem:taut} & \texttt{bdry\_symm}, \texttt{$\Delta$c\_symm}; \texttt{taut\_vanish}, \texttt{taut\_extend}\\
Lemma~\ref{lem:circle} & \texttt{subsingleton\_of\_proper}, \texttt{subsingleton\_of\_subset\_circle}, \texttt{isF2\_circle}, \texttt{isF2\_Hc\_arc}, \texttt{forget\_bijective}, \texttt{exists\_finset\_sum\_genc}, \texttt{ext\_genc}, \texttt{resc\_genc\_eq\_zero}, \texttt{exists\_finset\_sum\_resc}, \texttt{hc0\_iff}\\
Lemma~\ref{lem:basic} & \texttt{connectedSpace\_and\_locallyConnected}, \texttt{exists\_arc\_of\_isOpen\_isConnected}, \texttt{no\_open\_line}, \texttt{interior\_midset\_eq\_empty}, \texttt{exists\_triod}, \texttt{Triod.not\_injOn}, \texttt{isConnected\_compl\_singleton}, \texttt{isPathConnected\_compl\_singleton}, \texttt{isPathConnected\_T}\\
Lemma~\ref{lem:carrier} & \texttt{exists\_minimal\_carrier}, \texttt{subsingleton\_three}, \texttt{sum\_onto}, \texttt{subsingleton\_two\_of\_ne}\\
Def.~\ref{def:wallclass}, Lemma~\ref{lem:wallbasic} & \texttt{wallClass}, \texttt{wallClass\_ext}, \texttt{signs\_of\_wallClass\_ne\_zero}, \texttt{exists\_finset\_sum\_wallClass}\\
Lemmas~\ref{lem:detect}, \ref{lem:relative} & \texttt{isOpen\_detect\_zero}, \texttt{detect\_locally\_const}, \texttt{dense\_G0}, \texttt{exists\_rect\_of\_mem\_G0}; \texttt{exists\_relative\_class}\\
Lemma~\ref{lem:band} & \texttt{band\_closed}, \texttt{band\_lemma}\\
Lemmas~\ref{lem:plateau}, \ref{lem:flat} & \texttt{plateau\_injOn}, \texttt{flat}\\
Proposition~\ref{prop:sweep} & \texttt{exists\_cuts}, \texttt{sweep\_step}, \texttt{sweep\_exists}\\
Lemmas~\ref{lem:twocut}--\ref{lem:cross} & \texttt{twocut\_walls}, \texttt{exists\_zero\_interval}, \texttt{crossing}, \texttt{crossing\_eq}\\
Corollary~\ref{cor:common} & \texttt{common\_arcs}\\
Proposition~\ref{prop:transport} & \texttt{eventually\_subarc}, \texttt{transport}\\
Prop.~\ref{prop:coherent}, Cor.~\ref{cor:coherent} & \texttt{no\_two\_signs}, \texttt{not\_vanish\_near}, \texttt{coherent\_unique}, \texttt{coherence}, \texttt{coherent\_classes}, \texttt{coherent\_classes\_compat}\\
Lemmas~\ref{lem:splitconst}, \ref{lem:norm} & \texttt{exists\_isSplit}, \texttt{isSplit\_unique}, \texttt{eventually\_isSplit}, \texttt{normalization}\\
Lemma~\ref{lem:lifts}, Def.~\ref{def:index} & \texttt{exists\_$\delta$\_eq}, \texttt{exists\_lifts}, \texttt{index}, \texttt{index\_eq}, \texttt{index\_congr}\\
Lemma~\ref{lem:indexopen} & \texttt{index\_eventually\_eq\_zero}, \texttt{index\_sum\_eventually\_eq\_zero}, \texttt{index\_eventually\_ne\_zero}\\
Lemmas~\ref{lem:boundary}, \ref{lem:index} & \texttt{boundary\_lemma}; \texttt{local\_index\_identity}\\
Section~\ref{sec:exceptional}, Lemma~\ref{lem:grid} & \texttt{exists\_good}, \texttt{Jset\_subset\_wall}, \texttt{isPreconnected\_grid}, \texttt{dense\_observers}, \texttt{grid\_lemma}\\
Lemma~\ref{lem:exchange}, Theorem~\ref{thm:B} & \texttt{exchange}; \texttt{Triod.exists\_swap\_path}, \texttt{theoremB\_of\_interface}\\
Lemma~\ref{lem:after} & \texttt{wallIso}, \texttt{wallClass\_univ\_ne\_zero}, \texttt{wallClass\_ne\_zero}, \texttt{H1\_eq\_zero}\\
Lemmas~\ref{lem:globalcoh}, \ref{lem:gen} & \texttt{global\_coherence}; \texttt{split\_onto}, \texttt{localize}, \texttt{generation}\\
Proposition~\ref{prop:separate} & \texttt{ext\_bijective}, \texttt{separatedByCircles}, \texttt{isConnected\_compl\_pair}\\
Classical route & \texttt{theoremA\_of\_interface}\\
\hline
\end{tabular}
\end{center}

\noindent
The following declarations are in \texttt{CircleMidsets.Bing}
except for \texttt{CircleMidsets.recognize}, \texttt{CircleMidsets.theoremA}
and \texttt{CircleMidsets.unconditional}.
\begin{center}
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{4.6cm}>{\raggedright\arraybackslash}p{9.2cm}}
\hline
Lemma~\ref{lem:marks} & \texttt{component\_injection}, \texttt{difference}, \texttt{mark\_detect}\\
Proposition~\ref{prop:jordan} & \texttt{jordan}, \texttt{Jordan.local\_both}\\
Lemma~\ref{lem:splitJordan} & \texttt{Jordan.access}, \texttt{Tile.visit}, \texttt{Tile.split}\\
Lemmas~\ref{lem:detour}, \ref{lem:tests} & \texttt{Arm.detour}, \texttt{second}, \texttt{Criteria.test}\\
Lemma~\ref{lem:onecut} & \texttt{contact}, \texttt{excursion}, \texttt{opposite}, \texttt{single}\\
Lemma~\ref{lem:mesh} & \texttt{persist}, \texttt{pierce}, \texttt{fixed\_test}, \texttt{mesh}\\
Theorem~\ref{thm:match} & \texttt{Pairing.cut}, \texttt{Tight.join}, \texttt{Stage.limit}, \texttt{uniformize}\\
Theorem~\ref{thm:criteria} & \texttt{criteria}, \texttt{round}, \texttt{CircleMidsets.recognize}\\
Theorem~\ref{thm:A} & \texttt{round}, \texttt{theoremA}, \texttt{unconditional}\\
Lemma~\ref{lem:sidezero} & \texttt{FullCarrier.connecting}, \texttt{FullCarrier.sides}\\
Lemma~\ref{lem:witness} & \texttt{witness\_of\_failure}, \texttt{Witness.obstruction}\\
Proposition~\ref{prop:sideunion} & \texttt{choose\_side}, \texttt{janiszewski}\\
Lemmas~\ref{lem:realline}, \ref{lem:third} & \texttt{global\_line\_of\_tiny}, \texttt{bridge\_circle}, \texttt{global\_two}\\
Proposition~\ref{prop:unioncuts} & \texttt{localize}, \texttt{local\_two}, \texttt{cutLaws\_of\_line}\\
Theorem~\ref{thm:carriercriterion} & \texttt{recognize\_carrier}, \texttt{sphere\_iff\_carrier}\\
\hline
\end{tabular}
\end{center}

\subsection{Reading the final theorem}
Here is the statement from the stand-alone test, with the namespace
written out. The space can be in any type universe. Lean writes the
subtype of a set $S$ as $\uparrow S$ and a homeomorphism as
$\simeq_{\mathrm t}$.
\begin{quote}\small\ttfamily\raggedright
example (X : Type u) [MetricSpace X] [CompactSpace X]\\
\quad [Nontrivial X]\\
\quad (h : $\forall$ a b : X, a $\ne$ b $\to$ Nonempty\\
\qquad ($\uparrow$\{x : X | dist x a = dist x b\} $\simeq_{\mathrm t}$\\
\qquad\quad $\uparrow$(Metric.sphere (0 : EuclideanSpace $\mathbb R$ (Fin 2)) 1))) :\\
\quad Nonempty (X $\simeq_{\mathrm t}$\\
\qquad $\uparrow$(Metric.sphere (0 : EuclideanSpace $\mathbb R$ (Fin 3)) 1)) :=\\
\quad CircleMidsets.unconditional h
\end{quote}

Three checks help distinguish a proof of this type from a conditional
reduction.

\smallskip\noindent
\emph{The source.} No instance of connectedness is requested here.
The equation defines the entire subspace of points equidistant from
the given sites. The hypothesis supplies a homeomorphism for each
pair separately. It makes no choice continuous in the sites.

\smallskip\noindent
\emph{The local bounds.} The type \texttt{Bing.CutLaws} packages
(i) and (ii) of Theorem~\ref{thm:criteria}. The second is expressed
using three points in $U\setminus K$. If the first two lie in
distinct components then the third lies in one of those components.
They are proved for midsets by
\texttt{Bing.criteria} and under the Kline hypotheses by
\texttt{Bing.cuts\_of\_kline}. They are
parameters of the intermediate recognition theorem only.

\smallskip\noindent
\emph{The target.} The proof of \texttt{Bing.round} precedes the
application of the local bounds to the target. It uses only inner
products and an orthonormal basis of a plane. The construction of
the homeomorphism between spaces satisfying the local criteria
uses neither the metric midset theorem nor a planar classification
result. Thus using the round sphere as the second space does not
require an identification of the first space with any surface.

\subsection{Dependencies}
The proof of \ref{c:line} uses \ref{c:fun}--\ref{c:exc},
\ref{c:cont} and \ref{c:zero}. The proof of \ref{c:circle} adds only
elementary topology to these and \ref{c:line}. Countability uses
\ref{c:fun}, \ref{c:les}, \ref{c:mv}, \ref{c:cont} and \ref{c:zero}
independently of both computations. No midset hypothesis enters these
proofs or Appendix~\ref{app:cochain}.

The table records the main dependencies of the mathematical
argument. It omits routine uses of functoriality. Lemma~\ref{lem:basic} and Lemma~\ref{lem:supports} are
used throughout and are omitted from the right column after their first
appearance.

\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{>{\raggedright\arraybackslash}p{4.6cm}>{\raggedright\arraybackslash}p{9.2cm}}
\hline
Result & Uses\\
\hline
Lemma~\ref{lem:supports} (supports) & \ref{c:fun}, \ref{c:les}, \ref{c:exc}, \ref{c:mv}, \eqref{eq:basechange}\\
Lemma~\ref{lem:mvsym} (symmetry) & \ref{c:fun}, \ref{c:les}, \ref{c:exc}, \ref{c:mv}\\
Lemma~\ref{lem:taut} (tautness) & \ref{c:cont}\\
Lemma~\ref{lem:circle} (circles) & \ref{c:fun}--\ref{c:circle}, Lemma~\ref{lem:supports}\\
Lemma~\ref{lem:basic} (topology) & \ref{in:lc}, \ref{in:arc}\\
Lemma~\ref{lem:carrier} (carriers) & \ref{c:les}, \ref{c:exc}, \ref{c:mv}, \ref{c:cont}, \ref{c:zero}, Lemmas~\ref{lem:supports}(a),(d), \ref{lem:circle}(a)\\
Lemma~\ref{lem:wallbasic} (wall classes) & Lemmas~\ref{lem:mvsym}, \ref{lem:circle}(c),(d)\\
Lemma~\ref{lem:detect} (detection) & \ref{c:cont}, Lemma~\ref{lem:circle}(b), \ref{c:count}, \ref{in:baire}, Lemmas~\ref{lem:taut}, \ref{lem:basic}(f)\\
Lemma~\ref{lem:relative} & \ref{c:les}, \ref{c:mv}, Lemmas~\ref{lem:circle}, \ref{lem:detect}\\
Lemma~\ref{lem:band} (band) & \ref{c:mv}, \ref{c:cont}, \ref{c:count}, \ref{in:baire}, Lemmas~\ref{lem:circle}, \ref{lem:wallbasic}, \ref{lem:detect}\\
Lemma~\ref{lem:plateau} (plateaus) & Lemma~\ref{lem:basic}(b)\\
Lemma~\ref{lem:flat} & Lemmas~\ref{lem:wallbasic}, \ref{lem:band}\\
Proposition~\ref{prop:sweep} (sweep) & \ref{c:les}, \ref{in:baire}, \ref{in:ku}, Lemmas~\ref{lem:band}, \ref{lem:carrier}, \ref{lem:relative}, \ref{lem:circle}, \ref{lem:plateau}, \ref{lem:flat}\\
Lemma~\ref{lem:twocut} (two cuts) & \ref{c:twocut}, derived in Appendix~\ref{app:cochain} from \ref{c:fun}--\ref{c:exc} with the boundary convention of \ref{c:mv}\\
Lemmas~\ref{lem:zerointerval}, \ref{lem:cross} (crossing) & Lemma~\ref{lem:twocut}, Lemma~\ref{lem:circle}(c),(d),(f)\\
Corollary~\ref{cor:common} & Lemmas~\ref{lem:zerointerval}, \ref{lem:cross}\\
Proposition~\ref{prop:transport} (transport) & \ref{in:hyp}, Tietze, Lemmas~\ref{lem:basic}(e),(f), \ref{lem:zerointerval}, \ref{lem:cross}\\
Proposition~\ref{prop:coherent} (coherence) & Proposition~\ref{prop:transport}, Lemma~\ref{lem:cross}, Corollary~\ref{cor:common}\\
Corollary~\ref{cor:coherent} & Propositions~\ref{prop:sweep}, \ref{prop:coherent}, Lemma~\ref{lem:wallbasic}(a)\\
Lemmas~\ref{lem:splitconst}, \ref{lem:norm} & \ref{c:mv}, \ref{c:zero}, Lemmas~\ref{lem:taut}, \ref{lem:circle}(b), \ref{lem:basic}(f), \ref{lem:detect}\\
Lemma~\ref{lem:lifts}, Definition~\ref{def:index} & \ref{c:les}, Lemma~\ref{lem:norm}, Corollary~\ref{cor:coherent}\\
Lemma~\ref{lem:indexopen} & Lemmas~\ref{lem:taut}, \ref{lem:basic}(f), \ref{lem:detect}, \ref{lem:lifts}, Definition~\ref{def:index}\\
Lemma~\ref{lem:boundary} & \ref{c:fun}, \ref{c:les}, \ref{c:exc}, \ref{c:mv}\\
Lemma~\ref{lem:index} (local identity) & \ref{c:les}, \ref{c:exc}, \ref{c:mv}, Lemmas~\ref{lem:circle}(c),(d), \ref{lem:wallbasic}(a), \ref{lem:boundary}, \ref{lem:lifts}, Corollary~\ref{cor:coherent}\\
Good parameters & \ref{in:baire}, Lemma~\ref{lem:detect}(c)\\
Lemma~\ref{lem:grid} (grid) & \ref{in:baire}, Lemmas~\ref{lem:basic}(b), \ref{lem:detect}(c), \ref{lem:plateau}, \ref{lem:index}, \ref{lem:indexopen}\\
Lemma~\ref{lem:exchange} & \ref{c:fun}, \ref{c:zero}, \ref{c:line}, Lemma~\ref{lem:supports}(a), \eqref{eq:basechange}, Lemma~\ref{lem:grid}, Corollary~\ref{cor:coherent}\\
Theorem~\ref{thm:B} & Good parameters, Lemmas~\ref{lem:basic}(c), \ref{lem:indexopen}, \ref{lem:exchange}\\
Lemma~\ref{lem:after} & \ref{c:mv}, Theorem~\ref{thm:B}, Lemmas~\ref{lem:circle}(b), \ref{lem:basic}(e), \ref{lem:carrier}(c), \ref{lem:wallbasic}(a), \ref{lem:splitconst}\\
Lemma~\ref{lem:globalcoh} & Proposition~\ref{prop:coherent}, Lemmas~\ref{lem:basic}(e), \ref{lem:after}, \ref{lem:wallbasic}(a)\\
Lemma~\ref{lem:gen} (generation) & \ref{c:les}, \ref{c:exc}, \ref{c:mv}, \ref{c:cont}, \ref{c:zero}, Lemmas~\ref{lem:supports}(d), \ref{lem:circle}(a), \ref{lem:basic}(b), \ref{lem:carrier}(b), \ref{lem:wallbasic}(a),(c), \ref{lem:globalcoh}\\
Proposition~\ref{prop:separate} & \ref{c:les}, \ref{c:circle}, Lemmas~\ref{lem:basic}(e), \ref{lem:circle}(b), \ref{lem:carrier}(c), \ref{lem:after}, \ref{lem:globalcoh}, \ref{lem:gen}\\
Theorem~\ref{thm:A} (classical) & \ref{in:bing}, Lemma~\ref{lem:basic}(a), Proposition~\ref{prop:separate}\\
\hline
\end{tabular}
\end{center}

For the direct proof, Lemma~\ref{lem:marks} uses
Proposition~\ref{prop:separate}(a), exactness and excision.
Corollary~\ref{cor:laws} adds Proposition~\ref{prop:separate}(b)
and the circle computations. The proof of Proposition~\ref{prop:jordan}
uses the stated local bounds. Access and splitting lead to the
separating functions of Lemma~\ref{lem:tests} and the single
crosscut of Lemma~\ref{lem:onecut}. Both enter
Lemma~\ref{lem:mesh}. Theorem~\ref{thm:match} uses these results
in both spaces. The round calculation and Corollary~\ref{cor:laws}
supply the target of the homeomorphism.

For Section~\ref{sec:spokes} the direction of implication is essential.
Theorem~\ref{thm:split-mark}(a) uses
Lemma~\ref{lem:detect-mark}, the disjoint arcs of
Lemma~\ref{lem:many-arcs}, the finite steps through Lemma~\ref{lem:batch} and the compactness
argument above. Part~(b) now uses circle separation.
The two arcs in Lemma~\ref{lem:witness} give the contradiction
to a failed union property. This uses only the discrepancy of the
indicator at the two endpoints. The restriction map in that lemma
is used in Proposition~\ref{prop:sideunion}, on the separate carrier
route. Neither a full carrier nor the vanishing in \eqref{eq:sidezero}
is an input to the proof of Corollary~\ref{cor:bing}.

\section*{AI disclosure}
The research leading to this paper, the writing of the paper and its
formalization used AI systems extensively.
\begin{itemize}[leftmargin=1.5em]
\item OpenAI's ChatGPT and Codex were used for proposing and revising
arguments. The arguments of Sections~\ref{sec:sweep}--\ref{sec:B} were
proposed by AI systems and rewritten with AI assistance.
\item Anthropic's Claude was used for rewriting the argument in its
present form and for adversarial refereeing of the proofs.
\item The original Lean formalization described in Section~\ref{sec:formal} and
Appendix~\ref{app:blueprint} was written by Anthropic's Claude (Opus 5.5)
at the author's request, reusing Lean files from the author's earlier
project \cite{SR}. Claude also revised the proofs of this paper so that
they follow the formalized proofs.
\item OpenAI Codex contributed the exact-sequence proof in
Appendix~\ref{app:cochain}, the direct proofs of
\ref{c:line}--\ref{c:count}, their integration into the Lean project,
the formal proof of \ref{in:ku}, the ball-cover construction of
Appendix~\ref{app:balls} and its implementation in Lean, the direct recognition
argument of Section~\ref{sec:direct}, the carrier criterion in
Section~\ref{sec:carrierrecognition}, the proof of Bing's theorem
in Section~\ref{sec:spokes} including the disjoint-arc argument,
their Lean proofs, verification scripts and revisions to the exposition.
The present revision incorporates a further Codex audit, the proof of
Theorem~\ref{thm:split-mark}(a) without circle separation, and additional
Lean tests of the hypotheses and dependencies.
\end{itemize}
The author understands some parts of the argument and is working to
understand all of it. No human expert has yet checked the proofs, and
AI-based refereeing is not a substitute for such a check. The author has
not yet reviewed all of the Lean code.

The formal proof of Theorem~\ref{thm:A} and the construction
of the ordered nerve model are described in Appendix~\ref{app:blueprint}.
The correspondence between the formal definitions and the mathematical
text still requires human review. The Warsaw circle illustration
and the comparison with oriented nerve cochains are mathematical
arguments outside the Lean development.

\end{document}